\documentclass[11pt]{article}

\usepackage[numbers]{natbib}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{xcolor}
\usepackage{array}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{hyperref}
\usepackage{algorithm}
\usepackage{algpseudocode}
\usepackage{enumitem}\usepackage[margin=1in]{geometry}

\hypersetup{colorlinks=true,citecolor=blue,linkcolor=blue,hypertexnames=false}
\allowdisplaybreaks

\newcommand{\paperTitle}{Deterministic Strongly Polynomial Maximum Flow in Almost-Linear Time}
\newcommand{\paperAuthor}{Zhao Song\thanks{\texttt{magic.linuxkde@gmail.com}. The authors would like to thank Eleanor M. Song for very helpful discussions.} \and Song Yue}

\newcommand{\R}{\mathbb R}

\algdef{SE}[DATASTRUCTURE]{DataStructure}{EndDataStructure}[1]
    {\textbf{data structure} \textsc{#1}}{\textbf{end data structure}}
\algdef{SE}[MEMBERS]{Members}{EndMembers}
    {\textbf{members}}{\textbf{end members}}

\usepackage{tikz}
\usetikzlibrary{arrows.meta}

\definecolor{RoyalBlue}{HTML}{4169E1}
\definecolor{Crimson}{HTML}{DC143C}
\definecolor{SlateGray}{HTML}{708090}
\definecolor{Navy}{HTML}{000080}
\definecolor{Maroon}{HTML}{800000}
\definecolor{DarkSlateGray}{HTML}{2F4F4F}
\definecolor{Silver}{HTML}{C0C0C0}
\definecolor{Teal}{HTML}{008080}

\tikzset{
  mf diagram/.style={x=1cm,y=1cm,line cap=round,line join=round,
    fill opacity=0.30,draw opacity=0.70,text=black,
    every node/.style={inner sep=1.3pt,outer sep=0pt,text opacity=1}},
  mf vertex/.style={circle,draw=SlateGray,fill=SlateGray,line width=.95pt,
    minimum size=6.7mm,inner sep=0pt,outer sep=.5pt},
  mf terminal/.style={mf vertex,draw=Teal,fill=Teal,minimum size=7.5mm},
  mf supply/.style={mf vertex,draw=RoyalBlue,fill=RoyalBlue,minimum size=8.6mm,text=Navy},
  mf sink/.style={mf vertex,draw=Crimson,fill=Crimson,minimum size=8.6mm,text=Maroon},
  mf edge/.style={line width=1.36pt,draw=RoyalBlue,
    -{Stealth[length=2.55mm,width=1.95mm]},shorten >=1pt,shorten <=.8pt},
  mf other/.style={mf edge,draw=Crimson,dash pattern=on 4.1pt off 2.5pt},
  mf guide/.style={draw=SlateGray,line width=.6pt,dash pattern=on 2pt off 2pt},
  mf guide arrow/.style={draw=SlateGray,line width=.75pt,dash pattern=on 2pt off 2.8pt,
    -{Stealth[length=1.95mm,width=1.5mm]},shorten >=2pt,shorten <=2pt},
  mf axis/.style={draw=DarkSlateGray,line width=.65pt,-{Stealth[length=1.85mm,width=1.45mm]}},
  mf rule/.style={draw=Silver,line width=.5pt},
  mf head/.style={font=\bfseries,text=black},
  mf tag/.style={font=\bfseries,text=DarkSlateGray},
  mf blue/.style={text=Navy},
  mf red/.style={text=Maroon}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{definition}

\begin{document}

\date{November 15, 2026}
\title{\paperTitle}
\author{\paperAuthor}
\maketitle

\begin{abstract}
We study the maximum $s$-$t$ flow problem in directed graphs with $n$ vertices, $m$ arcs and nonnegative real capacities.
We give a deterministic strongly polynomial algorithm that computes an exact maximum flow and a minimum cut using $O(n)+m^{1+o(1)}$ arithmetic operations and comparisons in the worst case.
The best prior deterministic algorithm is due to Orlin~\cite{o13} and runs in $O(mn)$ time. The best prior randomized algorithm is due to Song and Yue~\cite{sy26_random} and runs in $O(n)+m^{1+o(1)}$ expected time.

\end{abstract}

\newpage

\section{Introduction}

Let $G=(V,E)$ be a directed network with $n$ vertices, $m$ arcs and nonnegative real arc capacities $u_e$.
Fix a source $s$ and a sink $t$.
A flow $f$ satisfies $0\le f_e\le u_e$ on each arc and has equal inflow and outflow at every vertex other than $s$ and $t$.
The maximum flow problem asks us to maximize the value of $f$, namely the net outflow from $s$.
In a strongly polynomial algorithm, the number of arithmetic operations and comparisons is bounded by a polynomial in $n$ and $m$ alone.
For rational inputs, each intermediate number must also have encoding length polynomial in the input length.

Increasing the value of a flow may require canceling flow on some arcs.
On an arc $e=(v,w)$, we can send up to $u_e-f_e$ more units from $v$ to $w$ or cancel up to $f_e$ units by sending flow in reverse.
These are the forward and reverse residual capacities.
To augment along a residual $s$-$t$ path, we send as much flow as the smallest residual capacity on the path allows.

Even on a fixed graph, the number of augmentations can depend on the capacities.
In a scaled example of Edmonds and Karp~\cite{ek72}, each arc of $s\to v\to t$ and $s\to w\to t$ has capacity one, and $(v,w)$ has capacity $1/k$ for a positive integer $k$.
Starting with zero flow, alternate between $s\to v\to w\to t$ and $s\to w\to v\to t$.
In each pair, we send $1/k$ units first through $(v,w)$, saturating it, and then through its reverse, canceling that flow.
After $i$ pairs, each original path carries $i/k$ units.
We reach the maximum value of two after $2k$ augmentations, even though $n=4$ and $m=5$.
Choosing shortest augmenting paths gives the same flow in two steps.

Edmonds and Karp~\cite{ek72} proved that this rule requires only $O(nm)$ augmentations.
Between successive saturations of a residual arc $(v,w)$, the distance from $s$ to $v$ increases by at least two, so each arc is saturated only $O(n)$ times.
Dinitz~\cite{d70} introduced blocking flows in layered networks to handle all shortest paths at once.
A blocking flow saturates at least one arc on each shortest residual $s$-$t$ path.
Each new reverse arc goes back one layer, so the distance from $s$ to $t$ strictly increases.
Hence at most $n-1$ blocking flows suffice.

Karzanov~\cite{k74} and Malhotra, Kumar and Maheshwari~\cite{mkm78} gave algorithms that find a blocking flow in $O(n^2)$ time and hence a maximum flow in $O(n^3)$ time.
For $m=\Theta(n^2)$, $n^3$ has the same order as $nm$, whereas for $m=\Theta(n)$ it is larger by a factor of $\Theta(n)$.
Cherkassky~\cite{c77}, Shiloach~\cite{s78}, Galil and Naamad~\cite{gn80}, and Galil~\cite{g80} improved the bounds for sparse graphs.
Using dynamic trees, Sleator and Tarjan~\cite{st83} reduced the time per blocking flow to $O(m\log n)$ and the total time to $O(nm\log n)$.

The push--relabel method of Goldberg and Tarjan~\cite{gt88} moves flow one arc at a time.
It maintains a preflow, introduced by Karzanov~\cite{k74}, in which vertices other than $s$ may receive more flow than they send.
A vertex $v\ne s,t$ with excess can push flow along a residual arc $(v,w)$ satisfying $d(v)=d(w)+1$.
If no such arc exists, the algorithm raises the distance label $d(v)$.

The randomized algorithm of Cheriyan and Hagerup~\cite{ch89} runs in $O(nm+n^2\log^2 n)$ expected time.
Alon~\cite{a90} derandomized their approach for dense graphs.
For every fixed $\epsilon>0$, King, Rao and Tarjan~\cite{krt92,krt94} achieved $O(nm)$ time when $m\ge n^{1+\epsilon}$.
For dense graphs, Cheriyan, Hagerup and Mehlhorn~\cite{chm96} reduced the cubic bound to $O(n^3/\log n)$.
Orlin~\cite{o13} settled the sparse case, extending the $O(nm)$ bound to all densities.
His algorithm takes $O(n^2/\log n)$ time when $m=O(n)$.
For integer capacities, Orlin and Gong~\cite{og19} later used excess scaling to achieve $O(nm)$ time when $m\ge n^{1+\epsilon}$.

Song and Yue~\cite{sy26_random} gave a randomized strongly polynomial algorithm for computing a maximum flow and a minimum cut in $O(n)+m^{1+o(1)}$ expected time. This raises the following question.

{\centering
\textit{Can a deterministic strongly polynomial algorithm find a maximum flow and a minimum cut in almost-linear time in $m$?}

}
In this work, we provide a positive answer.

\subsection{Our result}
We state our main result as follows.
\begin{theorem}[Informal version of Theorem~\ref{thm:maximum_flow}]
\label{thm:informal_maximum_flow}
For distinct $s,t$ in a directed graph with $n$ vertices, $m\ge 1$ arcs and nonnegative real capacities, a deterministic strongly polynomial algorithm finds an exact maximum $s$-$t$ flow and a minimum $s$-$t$ cut using
\begin{equation*}
    O(n)+m^{1+o(1)}
\end{equation*}
arithmetic operations and comparisons in the worst case.
\end{theorem}

We derandomize the recent algorithm due to Song and Yue \cite{sy26_random}.

\begin{table}[!ht]
    \centering
    \caption{Strongly polynomial running times for maximum flow on directed networks with $n$ vertices, $m$ arcs and real capacities.
    R denotes a randomized algorithm and D a deterministic algorithm.
    All bounds are independent of the capacity magnitudes.
    In this table logarithms are truncated below at one. The 1994 bound is shown for $m\ge 2n\log n$.
    The constant $\epsilon>0$ is fixed. We ignore the big-Oh for simplicity.}
    \setlength{\tabcolsep}{5pt}
    \begin{tabular}{|l|l|l|l|c|}
        \hline
        {\bf Year} & {\bf Reference} & {\bf Authors} & {\bf Running time} & {\bf R/D} \\
        \hline
        1970 & \cite{d70} & Dinitz & $n^2 m$ & D \\[2pt]
        1972 & \cite{ek72} & Edmonds--Karp & $nm^2$ & D \\[2pt]
        1974 & \cite{k74} & Karzanov & $n^3$ & D \\[2pt]
        1977 & \cite{c77} & Cherkassky & $n^2\sqrt m$ & D \\[2pt]
        1978 & \cite{mkm78} & Malhotra--Kumar--Maheshwari & $n^3$ & D \\[2pt]
        1978/80 & \cite{s78,gn80} & Shiloach, Galil--Naamad & $nm\log^2 n$ & D \\[2pt]
        1980 & \cite{g80} & Galil & $n^{5/3}m^{2/3}$ & D \\[2pt]
        1983 & \cite{st83} & Sleator--Tarjan & $nm\log n$ & D \\[2pt]
        1988 & \cite{gt88} & Goldberg--Tarjan & $nm\log(n^2/m)$ & D \\[2pt]
        1989 & \cite{ch89} & Cheriyan--Hagerup & $nm+n^2\log^2 n$ & R \\[2pt]
        1990 & \cite{a90} & Alon & $nm+n^{8/3}\log n$ & D \\[2pt]
        1992 & \cite{krt92} & King--Rao--Tarjan & $nm+n^{2+\epsilon}$ & D \\[2pt]
        1994 & \cite{krt94} & King--Rao--Tarjan & $nm\log n/\log(m/(n\log n))$ & D \\[2pt]
        1996 & \cite{chm96} & Cheriyan--Hagerup--Mehlhorn & $n^3/\log n$ & D \\[2pt]
        2013 & \cite{o13} & Orlin & $nm$ & D \\[2pt]
        2019 & \cite{og19} & Orlin--Gong & $nm$ & D \\[2pt]
        2026 & \cite{sy26_random} & Song--Yue & $n+m^{1+o(1)}$ & R \\
        2026 & Theorem~\ref{thm:informal_maximum_flow} & This work & $n+m^{1+o(1)}$ & D \\
        \hline
    \end{tabular}
\end{table}

{\bf Organization of this paper.}
Section~\ref{sec:sy26_algorithm} explains how Song and Yue~\cite{sy26_random} isolate one optimum and recover its support by sampling signed edges. Section~\ref{sec:derandomization} describes how we replace the random perturbation, the sampled updates and the randomized routing constructions.

Section~\ref{sec:preliminaries} constructs a linear routing map. We use four data structures. Section~\ref{sec:decremental_paths} maintains paths under deletions and vertex splits. Section~\ref{sec:dynamic_terminal_graph} uses these paths to maintain a smaller graph on the terminals. Section~\ref{sec:dynamic_circulation} preserves circulation costs, and Section~\ref{sec:dynamic_routing} routes the residual demand on the terminal graph. Section~\ref{sec:recover_support} combines the circulation and routing queries to recover the optimal support.

Section~\ref{sec:maximum_flow} proves Theorem~\ref{thm:maximum_flow}. We reduce maximum flow to transshipment and use binary costs to restrict the support to a forest. To compute each restriction deterministically, we apply an entire direction in each update. We maintain the paths needed for these updates by storing walks between representatives in two successive refinements of the incidence lists. Leaf elimination recovers the flow and a residual search gives a minimum cut.

\subsection{The randomized algorithm of Song and Yue}
\label{sec:sy26_algorithm}

Song and Yue~\cite{sy26_random} recover an exact flow by first answering a discrete question. Which arcs carry positive flow in an optimal transshipment? For a unique optimum, these arcs form a forest. The demand at a leaf fixes the flow on its incident arc. Removing the leaf and adjusting the demand of its neighbor determines the remaining flows in turn. Randomness enters both in making the optimum unique and in finding its support.

\paragraph{Isolating one optimum.}
For each arc $a=(v,w)$ of capacity $u_a$, introduce a vertex $q_a$ and two arcs $v\to q_a$ and $w\to q_a$. Their flows are $u_a-f_a$ and $f_a$. Set $b_{q_a}=-u_a$ and $b_v=\sum_{a\text{ out of }v}u_a$ at each original vertex. Let $B$ denote the incidence matrix. With the convention that $Bx$ measures net outflow, an additional arc $s\to t$ then carries the value of the original flow. Giving this arc cost $-1$ and all others cost zero yields the problem
\begin{equation*}
    \min\{c_0^\top x:Bx=b,\ x\ge0\}.
\end{equation*}
The capacities enter only through $b$. After removing self-loops and omitting isolated vertices other than $s,t$, the new graph $G'=(V',E')$ has size $N:=64+|V'|+|E'|=O(m+1)$.

Let $R$ be the least power of two at least $16N$. Song and Yue independently choose each $d_e$ uniformly from $\{1,\ldots,R\}$ and use $c=2NRc_0+d$. A simple residual cycle that improves the original objective has signed $c_0$-cost at most $-1$ per unit. Its perturbation has magnitude at most $NR$, so the improvement survives even if the cycle admits very little flow. Every minimizer for $c$ is therefore optimal for $c_0$. The minimizer for $c$ is unique with probability at least $15/16$~\cite[Lemma~8.4]{sy26_random}. On an undirected cycle of positive arcs we could perturb this minimizer in either direction. Optimality would force the cycle to have zero signed cost, contradicting uniqueness.

\paragraph{Recognizing positive arcs.}
Write $x^*$ for the isolated optimum. In Figure~\ref{fig:support_gap}, the two paths from $a$ to $w$ have original cost zero. The sampled perturbations give the upper path cost $5$ and the lower path cost $6$. Thus the unit destined for $w$ goes through $v$, while $(a,u)$ carries only $\varepsilon$. This flow can be arbitrarily small, yet the reduced costs of $(a,u)$ and $(u,w)$ differ by one. More generally, the analysis uses vertex potentials $y$ for which $r=c-B^\top y$ vanishes on the support of $x^*$ and satisfies $r_e\ge 1/N$ elsewhere. The algorithm has access to neither $x^*$ nor $y$.

It maintains a positive vector $z$ that need not satisfy $Bz=b$. Initially $z_e=\delta$, where $\delta=\widehat N^{-3}$ and $\widehat N$ is the least power of two at least $N$. For $z_e\ge\delta$ the contribution of arc $e$ to the potential, up to a constant, is
\begin{equation*}
    r_e z_e-\ln(z_e/\delta).
\end{equation*}
Below $\delta$ the logarithmic term is replaced by $\delta/z_e-1$. On a support arc this contribution decreases as $z_e$ grows. Off the support it becomes large by the time $z_e$ reaches the contraction threshold $M=\Theta(N^2\log N)$. The algorithm records and contracts arcs reaching $M$, adding the endpoint demands and adjusting the surviving costs. If the optimum is unique and all recorded arcs belong to its support, the projected support remains a forest. Once the aggregate demand at every contracted vertex is zero, a forest can carry only the zero flow. The recorded arcs then give the entire support.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line join=round,line cap=round,
    every node/.style={inner sep=1.2pt,outer sep=0pt},
    vertex/.style={circle,draw=SlateGray!95!black,fill=SlateGray!10,
        line width=.85pt,minimum size=6.7mm,inner sep=0pt},
    terminal/.style={vertex,draw=Teal!88!black,fill=Teal!11},
    arrow/.style={line width=1.28pt,draw=RoyalBlue!86!black,
        -{Stealth[length=2.35mm,width=1.77mm]},shorten <=1pt,shorten >=1pt},
    positive/.style={arrow,draw=RoyalBlue!87!black},
    negative/.style={arrow,draw=Crimson!90!black,dash pattern=on 4.25pt off 2pt},
    faint/.style={arrow,draw=SlateGray!64,line width=.92pt},
    guide/.style={draw=SlateGray!54,line width=.56pt},
    action/.style={draw=DarkSlateGray!87,line width=1.04pt,
        -{Stealth[length=2.4mm,width=1.85mm]}},
    heading/.style={font=\bfseries},
    note/.style={text=DarkSlateGray},
    blue ink/.style={text=Navy},
    neg/.style={text=Maroon},
    result/.style={text=Teal!70!black}]
  \path[use as bounding box] (0,0) rectangle (12.2,-3.90);
  \node[heading] at (2.93,-.33) {1. Draw perturbations};
  \node[heading] at (9.27,-.33) {2. Recover the tree};
  \draw[action] (5.50,-2.25) -- (6.70,-2.25);
  \begin{scope}[shift={(2.93,-2.25)}]
    \node[vertex] (a) at (-2.01,0) {$a$};
    \node[vertex] (v) at (0,1.19) {$v$};
    \node[vertex] (u) at (0,-1.19) {$u$};
    \node[vertex] (w) at (2.01,0) {$w$};
    \draw[positive] (a) -- node[above left=2pt,blue ink] {$2$} (v);
    \draw[positive] (v) -- node[above right=2pt,blue ink] {$3$} (w);
    \draw[positive] (a) -- node[below left=2pt,blue ink] {$4$} (u);
    \draw[positive] (u) -- node[below right=2pt,blue ink] {$2$} (w);
    \node[blue ink] at (0,0) {Cost};
  \end{scope}
  \begin{scope}[shift={(9.27,-2.25)}]
    \node[vertex] (a) at (-2.01,0) {$a$};
    \node[vertex] (v) at (0,1.19) {$v$};
    \node[vertex] (u) at (0,-1.19) {$u$};
    \node[vertex] (w) at (2.01,0) {$w$};
    \draw[arrow,draw=Teal] (a) -- node[above left=2pt,result] {$1$} (v);
    \draw[arrow,draw=Teal] (v) -- node[above right=2pt,result] {$1$} (w);
    \draw[arrow,draw=Teal] (a) -- node[below left=2pt,result] {$\varepsilon$} (u);
    \draw[draw=SlateGray!77,dash pattern=on 3pt off 2.25pt,line width=.9pt,shorten <=1pt,shorten >=1pt] (u) -- node[below right=2pt,note] {$0$} (w);
    \node[result] at (0,0) {Flow};
  \end{scope}
\end{tikzpicture}
\caption{Randomized isolation. The demands at $a,v,u,w$ are $1+\varepsilon,0,-\varepsilon,-1$, where $\varepsilon>0$. All original costs are zero.
Draw each $d_e$ independently and uniformly from $\{1,\ldots,R\}$ and use $c=2NRc_0+d$. For the draw on the left, $c^\top x=5+4\varepsilon+\lambda$, where $\lambda:=x_{(u,w)}$. The unique optimum has $\lambda=0$ and gives the tree on the right. With potentials $y=(5,3,1,0)$, the only nonzero reduced cost is $r_{(u,w)}=1$.}
\label{fig:support_gap}
\end{figure}

\paragraph{Finding a direction without the reduced costs.}
On the contracted graph let $B',b',c'$ denote the incidence matrix, demands and costs, and let $x$ be the projection of $x^*$. As long as the contractions are correct, $c'-r$ is a vector of potential differences on the surviving arcs. Let $l_e$ be the rounded value of $w(z_e):=\max\{1/z_e,\delta/z_e^2\}$ and set
\begin{equation*}
    L(f):=\sum_e l_e|f_e|,\qquad g:=c'-l.
\end{equation*}
The vector $r-l$ approximates the gradient of the potential. On every circulation $h$ we have $(r-l)^\top h=g^\top h$, so the algorithm can evaluate the relevant inner product using $g$.

Let $A\ge8$ and $K\ge1$ be the routing and circulation factors and put $\tau=2/A$. While $b'\ne0$, the algorithm first queries \textsc{DynamicCirculation}. One possible answer is a signed sample from a circulation $h$ with positive mass $D\ge L(h)$ with $g^\top h\le-\tau D/K$. In this case take $f=h$. The other answer certifies that $|g^\top h|\le\tau L(h)$ for every circulation $h$. The algorithm then queries \textsc{DynamicRouting} for a sample from a signed routing $p$ with $B'p=b'$ and $L(p)\le D\le(A/8)L(x)$. Why does this give a descent direction? The difference $p-x$ is a circulation and $r^\top x=0$. Hence
\begin{align*}
    (r-l)^\top p&=-L(x)+g^\top(p-x)\\
    &\le -L(x)+\tau(L(p)+L(x))\le -4D/A.
\end{align*}
Taking $f=h$ in the first case and $f=p$ in the second gives $(r-l)^\top f\le-2D/(AK)$ in both cases.

\paragraph{Paying for one coordinate.}
The direction $f$ may use every arc. The query returns just one outcome $X$, either a signed arc or $\bot$. For each arc the law satisfies
\begin{equation*}
    \Pr[X=(e,+1)]-\Pr[X=(e,-1)]=l_e f_e/D.
\end{equation*}
On $(e,\sigma)$ the algorithm adds $\sigma\eta/l_e$ to $z_e$, where $\eta=1/(AK)$. On $\bot$ it does nothing. Conditional on the current state and direction, the increment before rounding satisfies
\begin{equation*}
    \mathbb E[\Delta z]=\eta f/D.
\end{equation*}
In Figure~\ref{fig:signed_walk}, the walk traverses the middle edge backward. The highlighted outcome subtracts $\eta/2$ from $z_{e_2}$ with probability $2/5$, so its expected increment is $-\eta/5$. The two outer coordinates each gain $\eta/5$ in expectation. Thus the first-order decrease is at least $2\eta^2$ in expectation, leaving enough for the quadratic error and rounding~\cite[Lemma~7.22]{sy26_random}.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line join=round,line cap=round,
    every node/.style={inner sep=1.2pt,outer sep=0pt},
    vertex/.style={circle,draw=SlateGray!95!black,fill=SlateGray!10,
        line width=.85pt,minimum size=6.7mm,inner sep=0pt},
    terminal/.style={vertex,draw=Teal!88!black,fill=Teal!11},
    arrow/.style={line width=1.28pt,draw=RoyalBlue!86!black,
        -{Stealth[length=2.35mm,width=1.77mm]},shorten <=1pt,shorten >=1pt},
    positive/.style={arrow,draw=RoyalBlue!87!black},
    negative/.style={arrow,draw=Crimson!90!black,dash pattern=on 4.25pt off 2pt},
    faint/.style={arrow,draw=SlateGray!64,line width=.92pt},
    guide/.style={draw=SlateGray!54,line width=.56pt},
    action/.style={draw=DarkSlateGray!87,line width=1.04pt,
        -{Stealth[length=2.4mm,width=1.85mm]}},
    heading/.style={font=\bfseries},
    note/.style={text=DarkSlateGray},
    blue ink/.style={text=Navy},
    neg/.style={text=Maroon},
    result/.style={text=Teal!70!black}]
  \path[use as bounding box] (0,0) rectangle (12.2,-4.30);
  \node[note,anchor=west] at (.03,-.42) {Outcome};
  \node[note,anchor=west] at (.03,-1.16) {Probability};
  \node[note,anchor=west] at (.03,-1.90) {Increment};
  \fill[RoyalBlue!4] (2.56,-.81) rectangle (4.47,-1.51);
  \node[note] at (3.515,-.42) {$(e_1,+1)$};
  \node[note] at (3.515,-1.16) {$1/5$};
  \node[note] at (3.515,-1.90) {$+\eta$};
  \fill[Crimson!16] (4.47,-.81) rectangle (8.29,-1.51);
  \node[neg] at (6.380,-.42) {$(e_2,-1)$};
  \node[neg] at (6.380,-1.16) {$2/5$};
  \node[neg] at (6.380,-1.90) {$-\eta/2$};
  \fill[RoyalBlue!4] (8.29,-.81) rectangle (10.2,-1.51);
  \node[note] at (9.245,-.42) {$(e_3,+1)$};
  \node[note] at (9.245,-1.16) {$1/5$};
  \node[note] at (9.245,-1.90) {$+\eta$};
  \fill[SlateGray!4] (10.2,-.81) rectangle (12.11,-1.51);
  \node[note] at (11.155,-.42) {$\bot$};
  \node[note] at (11.155,-1.16) {$1/5$};
  \node[note] at (11.155,-1.90) {$0$};
  \draw[guide] (2.56,-.81) rectangle (12.11,-1.51);
  \foreach \x in {4.47,8.29,10.20}
    \draw[guide] (\x,-.81) -- (\x,-1.51);
  \draw[draw=Crimson!85!black,line width=.96pt,rounded corners=2.6pt]
    (4.50,-.06) rectangle (8.26,-2.24);
  \draw[action] (6.10,-2.34) -- (6.10,-2.99);
  \begin{scope}[shift={(0,-3.64)}]
    \node[terminal] (s) at (.63,0) {$s$};
    \node[vertex] (v) at (4.06,0) {$v$};
    \node[vertex] (w) at (8.14,0) {$w$};
    \node[terminal] (t) at (11.57,0) {$t$};
    \draw[faint] (s) -- node[above=3pt,note] {$e_1$}
      node[below=4pt,note] {$0$} (v);
    \draw[negative,line width=1.56pt] (w) -- node[above=3pt,neg] {$e_2$}
      node[below=4pt,neg] {$-\eta/2$} (v);
    \draw[faint] (w) -- node[above=3pt,note] {$e_3$}
      node[below=4pt,note] {$0$} (t);
  \end{scope}
\end{tikzpicture}
\caption{Sampling one signed coordinate. The walk $s\to v\to w\to t$ has edge lengths $1,2,1$ and traverses $e_2$ backward. With $D=5$, the unused unit gives $\bot$ with probability $1/5$. The highlighted draw $(e_2,-1)$ gives $\Delta z=(0,-\eta/2,0)$.}
\label{fig:signed_walk}
\end{figure}

\paragraph{Obtaining the sample recursively.}
A child instance routes the residual demand $b'-B'q$ left on the terminals by a partial routing $q$. A child edge $a$ of length $l_a$ can represent a long walk in its parent. Given a sample of $a$, select each occurrence of $e$ with probability $l_e/l_a$ and use its traversal sign. This cancels the factor $l_a$ in the signed sampling law for $a$. Unused length gives $\bot$. Figure~\ref{fig:terminal_residual} shows how to obtain the sample in Figure~\ref{fig:signed_walk} by following one traversal per level. The routing map and the maintenance of short walks under deletions and vertex splits also use randomness~\cite[Sections~2--4]{sy26_random}.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line join=round,line cap=round,
    every node/.style={inner sep=1.2pt,outer sep=0pt},
    vertex/.style={circle,draw=SlateGray!95!black,fill=SlateGray!10,
        line width=.85pt,minimum size=6.7mm,inner sep=0pt},
    terminal/.style={vertex,draw=Teal!88!black,fill=Teal!11},
    arrow/.style={line width=1.28pt,draw=RoyalBlue!86!black,
        -{Stealth[length=2.35mm,width=1.77mm]},shorten <=1pt,shorten >=1pt},
    positive/.style={arrow,draw=RoyalBlue!87!black},
    negative/.style={arrow,draw=Crimson!90!black,dash pattern=on 4.25pt off 2pt},
    faint/.style={arrow,draw=SlateGray!64,line width=.92pt},
    guide/.style={draw=SlateGray!54,line width=.56pt},
    action/.style={draw=DarkSlateGray!87,line width=1.04pt,
        -{Stealth[length=2.4mm,width=1.85mm]}},
    heading/.style={font=\bfseries},
    note/.style={text=DarkSlateGray},
    blue ink/.style={text=Navy},
    neg/.style={text=Maroon},
    result/.style={text=Teal!70!black}]
  \path[use as bounding box] (0,0) rectangle (12.2,-5.08);
  \node[terminal] (cs) at (.63,-.81) {$s'$};
  \node[terminal] (ct) at (11.57,-.81) {$t'$};
  \draw[arrow,draw=Teal,line width=1.48pt] (cs) --
    node[above=4pt,heading] {Child edge $a$ of length $5$} (ct);
  \node[terminal] (s) at (.63,-4.42) {$s$};
  \node[vertex] (v) at (4.06,-4.42) {$v$};
  \node[vertex] (w) at (8.14,-4.42) {$w$};
  \node[terminal] (t) at (11.57,-4.42) {$t$};
  \foreach \from/\to in {cs/s,ct/t}
    \draw[guide,dash pattern=on 2.8pt off 2.7pt,-{Stealth[length=2mm,width=1.5mm]},
      shorten <=3pt,shorten >=3pt] (\from) -- (\to);
  \draw[faint] (s) -- node[above=3pt,note] {$l_{1}=1$} (v);
  \draw[negative] (w) -- node[above=3pt,neg] {$l_{2}=2$}
    node[below=4pt,neg] {$(e_2,-1)$} (v);
  \draw[faint] (w) -- node[above=3pt,note] {$l_{3}=1$} (t);
  \node at (6.10,-1.42) {Given $(a,+1)$, draw one of five equal slots};
  \foreach \x/\event/\tone/\ink in {
      2.46/{+e_1}/RoyalBlue/Navy,
      4.28/{-e_2}/Crimson/Maroon,
      6.10/{-e_2}/Crimson/Maroon,
      7.92/{+e_3}/RoyalBlue/Navy,
      9.74/{\bot}/SlateGray/DarkSlateGray}{
    \path[fill=\tone!9,draw=SlateGray!68,line width=.55pt]
      (\x-.91,-1.98) rectangle (\x+.91,-2.87);
    \node[text=\ink] at (\x,-2.425) {$\event$};
  }
  \draw[draw=Crimson!87!black,fill=Crimson!18,line width=1.2pt]
    (5.19,-1.98) rectangle (7.01,-2.87);
  \node[neg] at (6.10,-2.425) {$-e_2$};
  \draw[action] (6.10,-3.01) -- (6.10,-3.70);
\end{tikzpicture}
\caption{Lifting a sample. The child routes one unit from $s'$ to $t'$. Given $(a,+1)$, two of the five equally likely slots select the backward traversal of $e_2$, so its probability is $l_2/l_a=2/5$. The unused fifth slot returns $\bot$.}
\label{fig:terminal_residual}
\end{figure}

With $A,K=N^{o(1)}$, the iteration budget $J=O(NA^2K^2\log N)$ is almost linear. The data structures spend $N^{o(1)}$ amortized expected work per edit or query. Given uniqueness, the ideal support procedure succeeds with probability at least $3/4$~\cite[Theorem~7.1]{sy26_random}. Each trial reconstructs a candidate from a returned forest and checks feasibility and the absence of a residual $s$-$t$ path. Failed checks and trials exceeding the work budget lead to a restart. This gives the Las Vegas bound of $O(n)+m^{1+o(1)}$ expected operations.

\newpage
\subsection{Derandomizing isolation and support recovery}
\label{sec:derandomization}

We reverse the order of isolation and support recovery. We find every arc used by at least one optimum, then break ties among the optima using binary costs. Within each recovery call we apply the mean update $\eta f/D$ deterministically. The challenge is to do this efficiently even when $f$ is dense.

\paragraph{Finding all optimal arcs before choosing a forest.}
Return to the original zero costs in Figure~\ref{fig:support_gap}. We may split the unit destined for $w$ arbitrarily between the two paths. As Figure~\ref{fig:binary_restrictions} shows, the union of the optimal supports contains all four arcs and hence an undirected cycle. We first recover this union. Assigning cost one to $(u,w)$ alone then selects the upper path and leaves the flow $\varepsilon$ on $(a,u)$.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line join=round,line cap=round,
    every node/.style={inner sep=1.2pt,outer sep=0pt},
    vertex/.style={circle,draw=SlateGray!95!black,fill=SlateGray!10,
        line width=.85pt,minimum size=6.7mm,inner sep=0pt},
    terminal/.style={vertex,draw=Teal!88!black,fill=Teal!11},
    arrow/.style={line width=1.28pt,draw=RoyalBlue!86!black,
        -{Stealth[length=2.35mm,width=1.77mm]},shorten <=1pt,shorten >=1pt},
    positive/.style={arrow,draw=RoyalBlue!87!black},
    negative/.style={arrow,draw=Crimson!90!black,dash pattern=on 4.25pt off 2pt},
    faint/.style={arrow,draw=SlateGray!64,line width=.92pt},
    guide/.style={draw=SlateGray!54,line width=.56pt},
    action/.style={draw=DarkSlateGray!87,line width=1.04pt,
        -{Stealth[length=2.4mm,width=1.85mm]}},
    heading/.style={font=\bfseries},
    note/.style={text=DarkSlateGray},
    blue ink/.style={text=Navy},
    neg/.style={text=Maroon},
    result/.style={text=Teal!70!black}]
  \path[use as bounding box] (0,0) rectangle (12.2,-3.90);
  \node[heading] at (2.93,-.33) {1. Recover all optimal arcs};
  \node[heading] at (9.27,-.33) {2. Use a binary cost};
  \draw[action] (5.50,-2.25) -- (6.70,-2.25);
  \begin{scope}[shift={(2.93,-2.25)}]
    \node[vertex] (a) at (-2.01,0) {$a$};
    \node[vertex] (v) at (0,1.19) {$v$};
    \node[vertex] (u) at (0,-1.19) {$u$};
    \node[vertex] (w) at (2.01,0) {$w$};
    \draw[arrow,draw=Teal] (a) -- node[above left=2pt,result] {$1-\lambda$} (v);
    \draw[arrow,draw=Teal] (v) -- node[above right=2pt,result] {$1-\lambda$} (w);
    \draw[arrow,draw=Teal] (a) -- node[below left=2pt,result] {$\varepsilon+\lambda$} (u);
    \draw[arrow,draw=Teal] (u) -- node[below right=2pt,result] {$\lambda$} (w);
    \node[result] at (0,0) {Flow};
  \end{scope}
  \begin{scope}[shift={(9.27,-2.25)}]
    \node[vertex] (a) at (-2.01,0) {$a$};
    \node[vertex] (v) at (0,1.19) {$v$};
    \node[vertex] (u) at (0,-1.19) {$u$};
    \node[vertex] (w) at (2.01,0) {$w$};
    \draw[positive] (a) -- node[above left=2pt,blue ink] {$0$} (v);
    \draw[positive] (v) -- node[above right=2pt,blue ink] {$0$} (w);
    \draw[positive] (a) -- node[below left=2pt,blue ink] {$0$} (u);
    \draw[arrow,draw=Crimson!90!black,line width=1.48pt] (u) -- node[below right=2pt,neg] {$1$} (w);
    \node[blue ink] at (0,0) {Cost};
  \end{scope}
\end{tikzpicture}
\caption{Deterministic isolation. With the original costs and demands of Figure~\ref{fig:support_gap}, every split $0\le\lambda\le 1$ is optimal. The optimal supports together contain all four arcs.
With cost one on $(u,w)$ and zero elsewhere, minimizing $\lambda=x_{(u,w)}$ gives the same tree at $\lambda=0$.}
\label{fig:binary_restrictions}
\end{figure}

For costs $c$ on a set $U$ of allowed arcs, let $S(U,c)$ be the union of the optimal supports. A restriction replaces $U$ by $S(U,c)$ and keeps the demands fixed. We can choose one optimum $x^*$ positive on all of $S(U,c)$ by averaging a witness for each of its arcs. Lemma~\ref{lem:reduced_costs} gives potentials $y$ for which $c-B^\top y$ vanishes on $S(U,c)$ and is at least $1/N$ elsewhere in $U$. Every feasible flow supported on $S(U,c)$ therefore has cost $y^\top b$. After restricting to $S(E',c_0)$, all further restrictions preserve optimality for $c_0$.

The recorded forest can miss optimal arcs on cycles. Even when $b'=0$, we continue looking for an improving circulation. Once we also obtain the circulation certificate, the projection $x$ of $x^*$ satisfies
\begin{equation*}
    B'x=0,\qquad g^\top x=-L(x),\qquad |g^\top x|\le\tau L(x).
\end{equation*}
Thus $x=0$ since $\tau<1$. Every optimal arc is internal to a contracted component. Compute offsets $h_v$ satisfying $h_v-h_w=c_e$ on the recorded forest. An internal arc $e=(v,w)$ belongs to $S(U,c)$ exactly when it satisfies this equality, so one scan recovers the full set (Lemma~\ref{lem:recover_certificate}).

\paragraph{Eliminating cycles with binary costs.}
Suppose an undirected cycle survives a restriction. At an optimum positive on the cycle we can perturb the flow in either direction around it. Hence the signed cost of the cycle under this restriction is zero. To eliminate many cycles at once, prune leaves and compress degree-two chains in an auxiliary graph. Number the chains and mark one arc per chain for the phase. Put $a=32\lceil\log N\rceil$. For each $0\le k<a$ and $0\le j\le a\lceil\log N\rceil$, restrict with bit $j$ of $i^k$ on the marked arc of chain $i$ and zero elsewhere.

If a cycle with $t\le a$ distinct chain indices $i_1,\ldots,i_t$ survived the phase, combining the bit equalities would give
\begin{equation*}
    \sum_{j=1}^t \sigma_j i_j^k=0\qquad (0\le k<t),
\end{equation*}
where $\sigma_j\in\{-1,1\}$ is the traversal sign. This contradicts nonsingularity of the Vandermonde matrix. For cycle rank $q$ the compressed graph has at most $3q$ edges. If more than half the rank survived, we could prune long chains and use breadth-first search to find a cycle of at most $a$ edges (Lemma~\ref{lem:deterministic_refinement}). Thus $O(\log N)$ phases of $O(\log^3 N)$ restrictions each suffice.

\paragraph{Applying the mean direction.}
For the walk in Figure~\ref{fig:signed_walk}, we apply all three mean increments $(\eta/5,-\eta/5,\eta/5)$ in one step (Figure~\ref{fig:mean_update}). In general we take the direction $f$ and mass $D$ from Section~\ref{sec:sy26_algorithm} and set
\begin{equation*}
    z^+=z+\eta f/D,\qquad \sum_e l_e|z_e^+-z_e|=\eta L(f)/D\le\eta.
\end{equation*}
The linear term is at most $-2\eta^2$ since $(r-l)^\top f\le-2\eta D$. The movement bound controls both the quadratic error and the cost of maintaining the lengths.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line join=round,line cap=round,
    every node/.style={inner sep=1.2pt,outer sep=0pt},
    vertex/.style={circle,draw=SlateGray!95!black,fill=SlateGray!10,
        line width=.85pt,minimum size=6.7mm,inner sep=0pt},
    terminal/.style={vertex,draw=Teal!88!black,fill=Teal!11},
    arrow/.style={line width=1.28pt,draw=RoyalBlue!86!black,
        -{Stealth[length=2.35mm,width=1.77mm]},shorten <=1pt,shorten >=1pt},
    positive/.style={arrow,draw=RoyalBlue!87!black},
    negative/.style={arrow,draw=Crimson!90!black,dash pattern=on 4.25pt off 2pt},
    faint/.style={arrow,draw=SlateGray!64,line width=.92pt},
    guide/.style={draw=SlateGray!54,line width=.56pt},
    action/.style={draw=DarkSlateGray!87,line width=1.04pt,
        -{Stealth[length=2.4mm,width=1.85mm]}},
    heading/.style={font=\bfseries},
    note/.style={text=DarkSlateGray},
    blue ink/.style={text=Navy},
    neg/.style={text=Maroon},
    result/.style={text=Teal!70!black}]
  \path[use as bounding box] (0,0) rectangle (12.2,-4.30);
  \node[note,anchor=west] at (.03,-.42) {Outcome};
  \node[note,anchor=west] at (.03,-1.16) {Weight};
  \node[note,anchor=west] at (.03,-1.90) {Increment};
  \fill[RoyalBlue!16] (2.56,-.81) rectangle (4.47,-1.51);
  \node[blue ink] at (3.515,-.42) {$(e_1,+1)$};
  \node[blue ink] at (3.515,-1.16) {$1/5$};
  \node[blue ink] at (3.515,-1.90) {$+\eta$};
  \fill[Crimson!16] (4.47,-.81) rectangle (8.29,-1.51);
  \node[neg] at (6.380,-.42) {$(e_2,-1)$};
  \node[neg] at (6.380,-1.16) {$2/5$};
  \node[neg] at (6.380,-1.90) {$-\eta/2$};
  \fill[RoyalBlue!16] (8.29,-.81) rectangle (10.2,-1.51);
  \node[blue ink] at (9.245,-.42) {$(e_3,+1)$};
  \node[blue ink] at (9.245,-1.16) {$1/5$};
  \node[blue ink] at (9.245,-1.90) {$+\eta$};
  \fill[SlateGray!4] (10.2,-.81) rectangle (12.11,-1.51);
  \node[note] at (11.155,-.42) {$\bot$};
  \node[note] at (11.155,-1.16) {$1/5$};
  \node[note] at (11.155,-1.90) {$0$};
  \draw[guide] (2.56,-.81) rectangle (12.11,-1.51);
  \foreach \x in {4.47,8.29,10.20}
    \draw[guide] (\x,-.81) -- (\x,-1.51);
  \draw[draw=Teal!94!black,line width=.96pt,rounded corners=2.6pt]
    (2.56,-.06) rectangle (10.20,-2.24);
  \draw[action] (6.10,-2.34) -- (6.10,-2.99);
  \begin{scope}[shift={(0,-3.64)}]
    \node[terminal] (s) at (.63,0) {$s$};
    \node[vertex] (v) at (4.06,0) {$v$};
    \node[vertex] (w) at (8.14,0) {$w$};
    \node[terminal] (t) at (11.57,0) {$t$};
    \draw[positive,line width=1.56pt] (s) -- node[above=3pt,blue ink] {$e_1$}
      node[below=4pt,blue ink] {$+\eta/5$} (v);
    \draw[negative,line width=1.56pt] (w) -- node[above=3pt,neg] {$e_2$}
      node[below=4pt,neg] {$-\eta/5$} (v);
    \draw[positive,line width=1.56pt] (w) -- node[above=3pt,blue ink] {$e_3$}
      node[below=4pt,blue ink] {$+\eta/5$} (t);
  \end{scope}
\end{tikzpicture}
\caption{Applying the mean direction. For the walk in Figure~\ref{fig:signed_walk}, $f=(1,-1,1)$ and $D=5$. The algorithm applies $\Delta z=\eta f/D=(\eta/5,-\eta/5,\eta/5)$ in one step. The mean increment on the middle edge is $(2/5)(-\eta/2)=-\eta/5$. The weighted movement is $4\eta/5$.}
\label{fig:mean_update}
\end{figure}

Let $\bar z_e$ be the value at the last refresh of $l_e$. Keeping $l_e|z_e-\bar z_e|\le\epsilon:=\eta/128$ suffices for every step to decrease the potential by at least $3\eta^2/4$ (Lemma~\ref{lem:deterministic_decrease}). The potential required for an incorrect contraction exceeds its initial value. Thus we finish in fewer than $J$ steps with total weighted movement at most $J\eta$. Charging each refresh to $\Omega(\epsilon)$ movement gives $O(J)$ refreshes.

\paragraph{Constructing the routing map deterministically.}
Song and Yue~\cite[Section~2]{sy26_random} use randomly shifted centers to form partitions and random choices to limit branching among routes. We replace both choices.

At a fixed scale $R$, give extra weight to vertices whose radius-$R$ balls still need to be covered. Grow a ball until its weight increases by at most a factor of $5/4$ over two increments of $R$. Take the middle ball as a part. Charge a cut neighborhood to the first removal meeting a shortest path witnessing the cut. Its center lies in the annulus between the inner and outer balls. Since the inner balls are disjoint, the weights in Lemma~\ref{lem:fixed_radius_partitions} ensure each partition covers at least half the remaining vertices.

For each input, divide the unit interval into consecutive pieces whose lengths are its probabilities of using the different parts. At a routing position we select one cell of a uniform grid, using the same index for all inputs. An input can branch when the cell straddles a boundary or when the index splits its mass between scales. For each input the fraction of indices causing a branch is at most $\alpha=L_1^{-11}$ (Lemmas~\ref{lem:weight_splitting} and~\ref{lem:routing_construction_cost}). Give an input with $b$ branches in $a$ processed positions weight $2^b/(1+\alpha)^a$. Choose the index minimizing the weight that branches. By averaging, at most an $\alpha$ fraction of the weight branches. Doubling those weights and dividing all weights at the position by $1+\alpha$ cannot increase their sum. Thus no input can branch often enough to generate more than polylogarithmically many routes. We apply the resulting fractions directly to the demands.

\paragraph{Preserving costs on a smaller graph.}
We keep the partial routing $q$ and recurse on its residual demand $b'-B'q$. In place of the randomized covers used to lift samples, we maintain explicit paths. Pairing routes from the endpoints of each edge gives a connection between their stopping points. Group these pairs by comparable length budgets. In each group represent each pair $a$ by a short oriented walk $P_a$ on a sparse subset. This preserves endpoints but may change the cost.

Write $d_a=c_a-c(P_a)$ for the cost error and choose $a_*$ maximizing $|d_a|$. If every error is zero we use the walks directly. Otherwise, identifying each walk with its signed traversal vector, we represent $a$ by
\begin{equation*}
    P_a+\frac{d_a}{d_{a_*}}(a_*-P_{a_*}).
\end{equation*}
The correction has zero divergence and cost $d_a$. Its coefficient has magnitude at most one, so the comparable budgets also control its length (Lemma~\ref{lem:bucket_cost_correction}). One closed walk corrects every cost in the group.

In each bucket keep two refinements of the incidence lists. In the finer graph $H_i$ represent each edge by a vertex adjacent to its two ends. Lemma~\ref{lem:decremental_cover} covers these vertices by clusters after setting aside a small set of edges, which we select directly. At each node choose a remaining incident edge as its representative, if there is one. For each cluster place the nodes whose representatives it contains in a balanced tree. Store a path between each parent and child and select all edges of these paths.

For an unselected edge the representatives at its ends lie in a common cluster. Following the tree between their records concatenates $O(\ell)$ stored paths. Lemma~\ref{lem:representative_paths} uses these paths in the coarser graph $B_i$. Splitting a heavily used internal node of $H_i$ preserves the path in $B_i$. Similarly, we save the answer in the original graph $B$, so a later split in $B_i$ alone preserves the answer. We keep every selected edge until its deletion.

These two observations let us count the changes separately. In $H_i$ we charge a split to the paths using its node. The resulting changes of representatives create only a bounded fraction of the paths needed to cause these splits. In $B_i$ we count all uses, including the endpoints. When an input edit invalidates an answer, we send its request to the next level, where the threshold for splitting a node is halved. Lemma~\ref{lem:path_repair_work} bounds both the number of selected edges and the work of maintaining the explicit walks.

\paragraph{Applying a direction without expanding every path.}
For each child edge, a counter stores the signed amount due along its path in the parent. Updates can accumulate or cancel. The child edge in Figure~\ref{fig:terminal_residual} has length budget $5$. In Figure~\ref{fig:counter_lift}, the compressed edge stores the exact length $4$ of the same parent path. Passing the counter along this path reverses its sign on $e_2$.

For partial routings we store rates on tree intervals and use the sum of the multipliers $\eta/D$ as a common clock. We pass a counter to the parent when its weighted magnitude reaches a threshold $\theta$. Before a path changes, we pass any pending value along the old path. The recorded values and pending contributions together represent the exact iterate.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line join=round,line cap=round,
    every node/.style={inner sep=1.2pt,outer sep=0pt},
    vertex/.style={circle,draw=SlateGray!95!black,fill=SlateGray!10,
        line width=.85pt,minimum size=6.7mm,inner sep=0pt},
    terminal/.style={vertex,draw=Teal!88!black,fill=Teal!11},
    arrow/.style={line width=1.28pt,draw=RoyalBlue!86!black,
        -{Stealth[length=2.35mm,width=1.77mm]},shorten <=1pt,shorten >=1pt},
    positive/.style={arrow,draw=RoyalBlue!87!black},
    negative/.style={arrow,draw=Crimson!90!black,dash pattern=on 4.25pt off 2pt},
    faint/.style={arrow,draw=SlateGray!64,line width=.92pt},
    guide/.style={draw=SlateGray!54,line width=.56pt},
    action/.style={draw=DarkSlateGray!87,line width=1.04pt,
        -{Stealth[length=2.4mm,width=1.85mm]}},
    heading/.style={font=\bfseries},
    note/.style={text=DarkSlateGray},
    blue ink/.style={text=Navy},
    neg/.style={text=Maroon},
    result/.style={text=Teal!70!black}]
  \path[use as bounding box] (0,0) rectangle (12.2,-5.08);
  \node[terminal] (cs) at (.63,-.81) {$s'$};
  \node[terminal] (ct) at (11.57,-.81) {$t'$};
  \draw[arrow,draw=Teal,line width=1.48pt] (cs) --
    node[above=4pt,heading] {Child edge $a$ of length $4$} (ct);
  \node[terminal] (s) at (.63,-4.42) {$s$};
  \node[vertex] (v) at (4.06,-4.42) {$v$};
  \node[vertex] (w) at (8.14,-4.42) {$w$};
  \node[terminal] (t) at (11.57,-4.42) {$t$};
  \foreach \from/\to in {cs/s,ct/t}
    \draw[guide,dash pattern=on 2.8pt off 2.7pt,-{Stealth[length=2mm,width=1.5mm]},
      shorten <=3pt,shorten >=3pt] (\from) -- (\to);
  \draw[positive] (s) -- node[above=3pt,blue ink] {$l_{1}=1$}
    node[below=4pt,blue ink] {$+4\rho$} (v);
  \draw[negative] (w) -- node[above=3pt,neg] {$l_{2}=2$}
    node[below=4pt,neg] {$-4\rho$} (v);
  \draw[positive] (w) -- node[above=3pt,blue ink] {$l_{3}=1$}
    node[below=4pt,blue ink] {$+4\rho$} (t);
  \node at (6.10,-1.42) {Accumulate signed increments in $C$};
  \foreach \name/\x/\val in {n0/1.71/0,n1/3.89/{3\rho},n2/6.07/{2\rho},n4/10.49/0}{
    \node[circle,draw=SlateGray,fill=SlateGray!8,line width=.85pt,
       minimum size=8.15mm,inner sep=.3pt] (\name) at (\x,-2.425) {$\val$};
  }
  \node[circle,draw=Teal,fill=Teal!12,line width=1.14pt,minimum size=8.15mm,
     inner sep=.3pt,result] (n3) at (8.25,-2.425) {$4\rho$};
  \draw[action] (n0) -- node[above=2pt,blue ink] {$+3\rho$} (n1);
  \draw[action] (n1) -- node[above=2pt,neg] {$-\rho$} (n2);
  \draw[action] (n2) -- node[above=2pt,blue ink] {$+2\rho$} (n3);
  \draw[action,dashed] (n3) -- node[above=2pt,note] {Reset} (n4);
  \draw[action,draw=Teal] (n3.south) -- (8.25,-3.22)
      -- (6.1,-3.22) -- (6.1,-3.70);
\end{tikzpicture}
\caption{Edge $a$ stores the exact path length $4$ from Figure~\ref{fig:terminal_residual}. Pass $C$ along the parent path when $4|C|\ge\theta$.
Set $\rho:=\theta/16$. The counter reaches $C=4\rho$, so $4|C|=\theta$. Add $(4\rho,-4\rho,4\rho)$ to the parent counters and reset $C$. If the path changes first, pass the pending value along the old path.}
\label{fig:counter_lift}
\end{figure}

Each edge occurs in polylogarithmically many compressed paths. We set thresholds so the discrepancy at a root edge $e$ is at most $\epsilon/(4l_e)$. When its recorded coordinate differs from $\bar z_e$ by at least $\epsilon/(2l_e)$, we collect pending amounts and refresh using the exact value. Each report accounts for at least $\epsilon/4$ of weighted movement. Tree intervals let us add an amount along a path without scanning its edges.

\paragraph{Running time.}
Define $\ell:=\lceil\log N\rceil$ and $a:=\lceil\log\ell\rceil$. Use $r_0=\lfloor(\ell/a)^{1/3}\rfloor$, $r=2r_0$ and $p=2^{\lceil\ell/r_0\rceil}$ as in Definition~\ref{def:path_and_flow_parameters}. A cluster walk has length $\ell^{O(r_0)}$. At one flow level we concatenate only $O(\ell)$ such walks, so the length remains $\ell^{O(r_0)}$. Over at most $r$ flow levels the product of the losses is $\ell^{O(r_0^2)}=p^{O(1)}$.

At size $s>p$ we rebuild after $\lceil s/p\rceil$ graph edits. A block with $e$ edits gives a child of size at most $Ws/p$ with at most $W(s/p+1+e)$ edits, where $W=\ell^{O(r_0)}$. Over $v$ edits the sum of child sizes and edit counts is $O(W)(s/p+v)$. Only these quantities pass to the next level. Summing the local work over all instances costs $(s+pv)p^{O(1)}$, since $W^r=p^{O(1)}$.

Lemma~\ref{lem:deterministic_restriction} gives $Np^{O(1)}$ work per restriction. The polylogarithmic number of restrictions, leaf elimination and a final residual search give an exact maximum flow and a minimum cut in
\begin{equation*}
    O(n)+m2^{O((\log(m+2))^{2/3}(\log\log(m+4))^{1/3})}=O(n)+m^{1+o(1)}
\end{equation*}
arithmetic operations and comparisons, independently of the capacity magnitudes.

\newpage
\section{Preliminaries}
\label{sec:preliminaries}

Lemmas~\ref{lem:length_grid}, \ref{lem:contraction_work}, \ref{lem:potential_derivative}, \ref{lem:scalar_remainder}, \ref{lem:transshipment_encoding}, \ref{lem:preprocess} and~\ref{lem:cut_verification} of this paper are based on Lemmas~2.4, 7.9, 7.14, 7.18, 8.2, 8.3 and~8.5 of~\cite{sy26_random}, respectively. We include their full proofs for completeness.

Fix a reference orientation for each edge of $G=(V,E)$, using the given orientation if $G$ is directed.
Let $B\in\R^{V\times E}$ be the incidence matrix with $+1$ at the tail, $-1$ at the head and a zero column for each loop.
For $l\in\R_{>0}^E$ and $f\in\R^E$, define $L(f):=\sum_{e\in E}l_e|f_e|$.
We call $f$ a circulation if $Bf=0$.

Throughout the paper, $\log$ denotes the logarithm to base two.

Next, we define three scale parameters that we will use to bound the recursion depth and the work at each level.

\begin{definition}[Scale parameters]
\label{def:scale_parameters}
For a size parameter $N\ge 2$, define
\begin{align*}
    L_1:=2\lceil\log N\rceil,\qquad
    L_2:=\lceil\log L_1\rceil,\qquad
    L_3:=\lceil\sqrt{L_1L_2}\rceil.
\end{align*}
We keep these parameters fixed throughout the recursion.
\end{definition}

We measure the size of a graph by its number of vertex slots and live edges together. A demand vector is balanced if it sums to zero on each connected component of the underlying undirected graph. A signed routing of $b$ is a vector $f$ with $Bf=b$. We fix the input order of vertices and edges, give new objects consecutive identifiers and use these orders to break ties unless a different order is specified.

We design several data structures and present them in the format used by Cohen, Lee, and Song~\cite{cls19} and Song~\cite{son19,s26a,s26b}.

\subsection{Length scales}

We first specify the range of edge lengths at each depth and bound the number of bits needed to store them.

\begin{lemma}[{\cite[Lemma~2.4]{sy26_random}}]
\label{lem:length_grid}
Let $N$ be an upper bound on the total number of vertex slots and live edges at the root.
Define $\widehat N:=2^{\lceil\log N\rceil}$, $\Lambda:=\lceil L_1/L_3\rceil$ and $\overline d:=\Lambda$.
We plan for at most $\overline d$ reductions. Define $R_0:=\widehat N^{-3}$ and $U_i:=\widehat N^{6+2i}$ for $0\le i\le\overline d$. At depth $i$, use an undirected graph $G$ with a reference orientation and lengths satisfying
\begin{align*}
    R_0\le l_e\le U_i,\qquad
    \widehat N^3 l_e\in\mathbb Z.
\end{align*}
Then $U_i/R_0=N^{O(1+\Lambda)}$, the lengths have $O(L_1(1+\Lambda))$ bits and $\overline d=\Theta(\sqrt{L_1/L_2})$.
\end{lemma}
\begin{proof}
Since $N\le\widehat N<2N$ and $i\le\Lambda$, we have
\begin{equation*}
    \frac{U_i}{R_0}=\widehat N^{9+2i}=N^{O(1+\Lambda)}.
\end{equation*}
The common denominator $\widehat N^3$ uses $O(L_1)$ bits. The integer $\widehat N^3 l_e$ is at most $\widehat N^{9+2i}$, so it uses $O(L_1(1+i))$ bits.

Since $L_3=\lceil\sqrt{L_1L_2}\rceil$, we have $\overline d=\lceil L_1/L_3\rceil=\Theta(\sqrt{L_1/L_2})$.
\end{proof}

\subsection{Construction of the linear routing map}

To construct the routing map, we first show how to assign nearby vertices similar weights on parts at a single scale.

\begin{lemma}
\label{lem:fixed_radius_partitions}
At any radius $R>0$ on a fixed undirected graph with positive edge lengths and size $s\le N^{O(1)}$, one can
deterministically construct $O(\log N)$ partitions in $s\log^{O(1)}N$ work.
For each vertex some part contains its closed ball of radius $R$.
Every part has a rooted tree inside it of radius at most $C R\log N$.
Each vertex $v$ has a nonnegative vector $a(v)$ of unit sum supported on parts in which $v$ has distance greater than $R/2$ to the complement,
with
\begin{align*}
 \|a(v)-a(w)\|_1\le C(\log N)\operatorname{dist}(v,w)/R
\end{align*}
in each connected component, for a constant $C$ depending only on the fixed exponent in the size bound.
\end{lemma}
\begin{proof}
Let $U$ consist of the vertices whose closed balls of radius $R$ have not yet been contained in a part of any partition.
Initially $U$ contains every vertex. While $U\ne\emptyset$, construct one partition as follows.
Define $W:=\sum_v(1+\deg(v))$ and $p(v):=1+\deg(v)+(W/|U|){\bf 1}_{v\in U}$.
Thus $p(V)=2W$. Keep these weights fixed throughout the construction of the partition.

In the graph induced by the remaining vertices choose the first vertex $x$ and let $B_i$ be its closed ball of radius $iR$ in this graph.
Choose the least integer $j\ge 0$ with $p(B_{2j+2})\le (5/4)p(B_{2j})$.
Since $p(B_0)\ge1$ and $p(V)=2W$, we have $j=O(\log N)$.
Use $B_{2j+1}$ as one part, keep its shortest path tree rooted at $x$ and remove the part. Continue until no vertex remains.

Consider $v\in U$ whose ball is not contained in its part.
Choose a shortest path of length at most $R$ from $v$ to a vertex in another part.
At the first removal meeting the path, the entire path is still present and some vertex of the path is outside the part being removed.
Thus $v\in B_{2j+2}\setminus B_{2j}$ at this removal, by the triangle inequality.
The weight of this difference is at most $p(B_{2j})/4$.
The inner balls are disjoint, so the total weight of such vertices is at most $p(V)/4=W/2$.
Since each vertex in $U$ has weight at least $W/|U|$, at most half of $U$ remains uncovered.
This gives $O(\log N)$ partitions and every vertex has distance greater than $R$ to the complement of some part.

Run Dijkstra's algorithm from $x$, continuing the same search up to each successive test radius.
Use a heap and clear only the entries touched by the search.
The number of incidences scanned and vertices settled is at most $p(B_{2j+2})\le (5/4)p(B_{2j})$.
Thus the searches take $O(W\log N)$ work per partition.
Compute distances to the complement within each part by a shortest path search initialized at its boundary vertices with the lengths of their shortest outgoing edges.
These distances determine the new set $U$.
For each part take the positive part of twice the distance to the complement minus $R$, clipped above at $R$ and zero outside.
Use $R$ for an infinite distance. Normalize the vector of these values at $v$ by their sum, which is at least $R$.
Write $d(v)$ for the vector before normalization and $t$ for the number of partitions.
We have
\begin{equation*}
    \|d(v)-d(w)\|_1\le 2t\cdot 2\operatorname{dist}(v,w)
    \le (C/2)(\log N)\operatorname{dist}(v,w),
\end{equation*}
where the first step follows because at most two entries per partition contribute and each is $2$-Lipschitz.
The second step follows from $t=O(\log N)$ by taking $C$ sufficiently large.

Define $s_v:=\|d(v)\|_1$ and $s_w:=\|d(w)\|_1$.
We have
\begin{equation*}
    \begin{aligned}
        \|a(v)-a(w)\|_1 &\le \frac{\|d(v)-d(w)\|_1+|s_v-s_w|}{s_v} \le \frac{2\|d(v)-d(w)\|_1}{s_v}\\
        &\le \frac{2\|d(v)-d(w)\|_1}{R} \le \frac{C\log N}{R}\operatorname{dist}(v,w),
    \end{aligned}
\end{equation*}
where the first step follows from the triangle inequality with intermediate vector $d(w)/s_v$.
The second step follows from the reverse triangle inequality, the third step follows from $s_v\ge R$, and the last step follows from the bound on $\|d(v)-d(w)\|_1$.
\end{proof}

We next show how to split a weight across scales so that each piece varies continuously with the weight and at most two pieces are positive.

\begin{lemma}
\label{lem:weight_splitting}
Let $L_1,L_2$ be as in Definition~\ref{def:scale_parameters}.
Define
\begin{align*}
    M:=2^{16L_2},\qquad D_*:=2^{30L_2},\qquad Q_0:=2^{200L_2}.
\end{align*}
Fix $2\le b\le L_1^3+1$.
For each $0\le j<M$ there are functions $f_a$ for $0\le a<b$ of $w\in[0,1]$ with the following properties.
\begin{enumerate}[label=(\alph*)]
    \item Each $f_a$ is nonnegative and $4M$-Lipschitz, and $\sum_{a=0}^{b-1} f_a(w)=w$.
    For every $a$ we have $f_a(w)\le 2D_* Q_0^{a+1-b}$.
    If $a\ge1$ and $f_a(w)>0$, then $w\ge D_* Q_0^{a-b}$.
    \item For any fixed $w$, at most two entries are positive. At most one index $j$ gives two positive entries.
\end{enumerate}
One evaluation uses $L_1^{O(1)}$ arithmetic operations and comparisons, with piecewise affine functions whose coefficients are dyadic numbers of $L_1^{O(1)}$ bits.
\end{lemma}
\begin{proof}
{\bf Proof of Part (a).}
Define $F_0(w):=w$ and $F_b(w):=0$.
For $0<a<b$, define $t_a:=D_* Q_0^{a-b}$ and $j_a:=M+j$.
Define $F_a(w):=0$ for $w\le j_a t_a/M$ and $F_a(w):=w$ for $w\ge(j_a+1)t_a/M$. Interpolate linearly on the remaining interval.
Its slope there is $j_a+1\le2M$.
The intervals $[t_a,2t_a]$ are disjoint and in increasing order.
Define $f_a:=F_a-F_{a+1}$. Since $F_a(w)\ge F_{a+1}(w)$, each $f_a$ is nonnegative.
Each $f_a$ is $4M$-Lipschitz since both terms are $2M$-Lipschitz.
We have
\begin{equation*}
    \sum_{a=0}^{b-1}f_a(w)=F_0(w)-F_b(w)=w,
\end{equation*}
where the first step follows by telescoping and the second step follows from the definitions of $F_0$ and $F_b$.

For $a<b-1$ a positive difference requires $w<2t_{a+1}$ and for $a=b-1$ the upper bound follows from $w\le1$.
The lower bound on $w$ follows from $F_a(w)>0$ for $a\ge1$.

{\bf Proof of Part (b).}
For any $w$ at most one $F_a(w)$ can be strictly between zero and $w$.
The intervals $[t_a,2t_a]$ are disjoint. Inside the unique such interval containing $w$, at most one of its $M$ equal subintervals contains $w$ in its interior.
Only the two adjacent differences can then be positive.
The bounds on evaluation follow from the explicit slopes, $b\le L_1^3+1$ and $\log Q_0=200L_2$.
\end{proof}

We now use the splitting rule of Lemma~\ref{lem:weight_splitting} to combine the partitions of Lemma~\ref{lem:fixed_radius_partitions} into a forest.
The starting position of a route determines its entire path through the forest.

\begin{lemma}
\label{lem:routing_construction_cost}
Let $M,D_*,Q_0$ be defined in Lemma~\ref{lem:weight_splitting}.
Let $\overline d,R_0,U_i$ be defined in Lemma~\ref{lem:length_grid} and fix a depth $0\le i\le\overline d$.
Let $G$ be an undirected graph of size $s\le N$ with lengths on the grid at depth $i$.
Define $R_a:=R_0Q_0^a$ for $a\ge1$ up to the first index $h$ for which $R_h>NU_i$.
Define $R_{h+1}:=Q_0R_h$.
There is a forest of positions in layers $1,\ldots,h+1$ with one final root in layer $h+1$ per component.
Each other position is a part of a partition at its layer together with a particular parent position at a higher layer.
Identical parts with different parents give distinct positions.
Each vertex $v$ assigns nonnegative weights of total one to routes. Each route enters one position and then follows its parents.
Write $w_\sigma(v)$ for the total weight of the routes from $v$ that visit $\sigma$.
The following hold for sufficiently large $L_1$.
\begin{enumerate}[label=(\alph*)]
    \item Each part at layer $a$ has a tree of radius $CL_1R_a$ about its root.
    If a route from $v$ visits this part then the part contains $v$ and the root of the preceding position, if any.
    Before copying there are $O(L_1)$ trees per edge per layer.
    \item Each input has at most $L_1^{O(1)}$ routes.
    Each part has at most $L_1^{O(1)}$ positions over all inputs.
    \item For a position $\sigma$ at layer $a$ with parent at layer $b$ and vertices $v,x$ of the same component,
    \begin{align}
        \label{eq:interval_tail}
        |w_\sigma(v)-w_\sigma(x)|\le L_1^{O(1)}\operatorname{dist}(v,x)/R_b .
    \end{align}
\end{enumerate}
The forest and the route weights can be constructed deterministically in $sL_1^{O(1)}$ work.
The route weights have $L_1^{O(1)}$ bits.
\end{lemma}
\begin{proof}
We have
\begin{equation*}
    h\le 1+\frac{\log(NU_i/R_0)}{\log Q_0}
    =O(L_1(1+\Lambda)/L_2)\le L_1^3,
\end{equation*}
where the first step follows from $R_{h-1}\le NU_i$.
The second step follows from the ratio bound in Lemma~\ref{lem:length_grid} with $\log Q_0=200L_2$, and the last step follows from $\Lambda\le L_1$ for sufficiently large $L_1$.

For $1\le a\le h$ fix the partitions of Lemma~\ref{lem:fixed_radius_partitions} at radius $R_a$.
At a layer $a$ order the $k_a=O(L_1)$ partitions.
For each vertex $v$ divide $[0,1)$ into consecutive intervals with lengths given by the weights of its parts in these partitions, in order.
Parts of different partitions have distinct names, even when they are equal as sets.

For the analysis allow all possible finite sequences of parts in strictly increasing layers ending at the component root.
A position is such a sequence and its parent drops the first part.
Use the following construction from the component root downwards, beginning with mass one there for each input in its component.
At every position $\pi$ of layer $b$ choose a common index $0\le j<M$ for all inputs as in Part (b) below. Use the functions of Lemma~\ref{lem:weight_splitting} for this index when $b>1$.
For $b=1$, define $f_0(w):=w$.
For an input $v$, define $w:=w_\pi(v)$.
The mass $f_0(w)$ selects the route beginning at $\pi$.
For every $1\le a<b$ use the subinterval $[j/M,(j+1)/M)$ of $[0,1)$.
For a part $A$ at layer $a$ write $c_{\pi,a,A}(v)$ for $M$ times the length of the intersection of this subinterval with the interval of $A$ at $v$, using zero when $v\notin A$.
For the child $\sigma$ obtained by prepending $A$, define its mass by
\begin{align}
    \label{eq:child_mass}
    w_\sigma(v):=f_a(w_\pi(v))c_{\pi,a,A}(v).
\end{align}
Only positive masses need be stored.
For each $\pi,a,v$ these coefficients sum to one over $A$.
Consequently the weights of the starting positions sum to one and the weight passing through each position equals its prescribed mass.

{\bf Proof of Part (a).}
Every part with positive mass contains the radius-$R_a/2$ ball about its input by Lemma~\ref{lem:fixed_radius_partitions}.
An earlier selected root is at distance at most $CL_1R_{a-1}$ from the same input by the tree radius bound.
This is less than $R_a/2$ since $Q_0>2CL_1$.
At the final layer use one shortest path tree per component. Its radius is at most $NU_i<R_h$.
The trees in each partition are disjoint.

{\bf Proof of Part (b).}
Process all positive positions from higher to lower layers, breaking ties by their names. At a position $\pi$ all its input masses are already known.
For an input $v$ of positive mass, count a branch if at least two continuations are positive, counting a route starting here as a leaf.
By Lemma~\ref{lem:weight_splitting}(b), at most one index $j$ gives two positive scale masses.
At any layer $a<b$, at most $k_a-1$ indices place an interval boundary in the interior of the selected subinterval.
Thus for each such $v$ the fraction of indices giving a branch is at most
\begin{align*}
    \frac{1+\sum_{a=1}^{b-1} k_a}{M}\le L_1^{-11}=:p,
\end{align*}
where the bound follows from $b\le L_1^3+1$, $k_a=O(L_1)$ and $M\ge L_1^{16}$ for sufficiently large $N$.

For each input $v$ let $a_v$ and $b_v$ count its processed positive positions and its branches, respectively, both initially zero.
Define $p_v:=2^{b_v}/(1+p)^{a_v}$. Choose the least index minimizing the sum of $p_v$ over the inputs that branch at $\pi$.
By averaging over the $M$ indices this sum is at most $p$ times the weight of all inputs of positive mass at $\pi$.
After incrementing the counts, their new total weight is their old weight plus the weight of the branching inputs, all divided by $1+p$.
Other weights are unchanged. Thus $\sum_v p_v$ never exceeds the number of inputs, which is at most $N$.

Up to and including the first time some $a_v$ reaches $L_1^{10}$, we have $2^{b_v}\le N(1+p)^{L_1^{10}}\le 2N$ for every input.
Each branch creates at most $O(L_1)$ continuations, and the depth is at most $L_1^3+2$.
Hence the positive positions for this input form a tree of width at most $1+O(L_1)b_v=O(L_1^2)$, with at most $O(L_1^5)$ processed positions, a contradiction.
Thus each input has $O(L_1^5)$ positive positions and $O(L_1^2)$ route leaves.
To choose an index, enumerate all $M$ choices using only the list of inputs at $\pi$. The counts, weights and sums have $L_1^{O(1)}$ bits, since the denominators of the weights divide $(L_1^{11}+1)^{L_1^{10}}$.

To bound the number of positions at a part we first prove a uniform continuity estimate for every choice of the indices.
Define $d:=\operatorname{dist}(v,x)$. By Lemma~\ref{lem:fixed_radius_partitions}, the interval endpoints at layer $a$ change by at most $CL_1 d/R_a$.
We have
\begin{equation*}
    |c_{\pi,a,A}(v)-c_{\pi,a,A}(x)|\le C_1ML_1 d/R_a,
\end{equation*}
since the intersection length changes by at most the sum of the two endpoint displacements, and $c_{\pi,a,A}$ scales this length by $M$.
If only one vertex belongs to $A$, use the bound on its weight in the coordinate of $A$ in Lemma~\ref{lem:fixed_radius_partitions}.

We prove $|w_\sigma(v)-w_\sigma(x)|\le L_1^{21}d/R_a$ by downward induction on the layer $a$.
At the final root both masses are one.
For a parent $\pi$ at layer $b>a$, define $c_y:=c_{\pi,a,A}(y)$ and $f_y:=f_a(w_\pi(y))$ for $y\in\{v,x\}$.
We have
\begin{equation*}
    |w_\sigma(v)-w_\sigma(x)| =|f_vc_v-f_xc_x|\le |f_v-f_x|c_v+f_x|c_v-c_x| \le 4M|w_\pi(v)-w_\pi(x)|+f_x|c_v-c_x|,
\end{equation*}
where the first step follows from Eq.~\eqref{eq:child_mass} and the second step follows from the triangle inequality with intermediate term $f_xc_v$.
The last step follows from the $4M$-Lipschitz bound in Lemma~\ref{lem:weight_splitting}(a) since $c_v\le1$.

Using $f_x\le1$, we obtain
\begin{equation*}
    |w_\sigma(v)-w_\sigma(x)|\le \frac{4ML_1^{21}d}{R_b}+|c_v-c_x|\le \frac{4ML_1^{21}d}{R_b}+\frac{C_1ML_1d}{R_a}\le (\frac{4ML_1^{21}}{Q_0}+C_1ML_1)\frac{d}{R_a}\le \frac{L_1^{21}d}{R_a},
\end{equation*}
where the first step follows from the induction hypothesis at $\pi$, the second step follows from the bound on $|c_v-c_x|$, and the third step follows from $R_b/R_a\ge Q_0$.
The last step follows from $M=O(L_1^{16})$ and $Q_0\ge L_1^{200}$ for sufficiently large $L_1$.
This includes zero masses.

Fix a part $A$ at layer $a$ with root $x$.
Whenever some input $v$ uses a position with first part $A$ and parent $\pi$ at layer $b$, the parent mass at $v$ is at least $D_* R_a/R_b$ by Lemma~\ref{lem:weight_splitting}.
We have
\begin{equation*}
    w_\pi(x)\ge w_\pi(v)-L_1^{21}d/R_b \ge D_*R_a/R_b-L_1^{21}d/R_b \ge (D_*-CL_1^{22})R_a/R_b>0,
\end{equation*}
where the first step follows from the continuity estimate at $\pi$ and the second step follows from the lower bound on $w_\pi(v)$.
The third step follows from $d\le CL_1R_a$ by Part (a), and the last step follows from $D_*\ge L_1^{30}$ for sufficiently large $L_1$.
Every possible parent therefore occurs among the positive positions of this one input $x$.
Each determines at most one position beginning at $A$, proving Part (b).

{\bf Proof of Part (c).}
Keep the factor $f_x$ in the estimate from Part (b).
We have
\begin{equation*}
    \begin{aligned}
        |w_\sigma(v)-w_\sigma(x)| &\le \frac{4ML_1^{21}d}{R_b}+\frac{f_x C_1ML_1d}{R_a}\le \frac{4ML_1^{21}d}{R_b}+\frac{2D_*Q_0R_a}{R_b}\,\frac{C_1ML_1d}{R_a}\\
        &=\frac{(4ML_1^{21}+2D_*Q_0C_1ML_1)d}{R_b}\le \frac{L_1^{O(1)}d}{R_b},
    \end{aligned}
\end{equation*}
where the first step follows from the two continuity bounds in Part (b) applied to Eq.~\eqref{eq:child_mass}.
The second step follows from $f_x\le2D_*Q_0^{a+1-b}$ in Lemma~\ref{lem:weight_splitting}(a) since $Q_0^{a-b}=R_a/R_b$.
The third step follows from simple algebra, and the last step follows because $M,D_*,Q_0$ are polynomial in $L_1$.
This proves Eq.~\eqref{eq:interval_tail} even across arbitrarily many skipped layers.

Each part identifier and each interval endpoint has $L_1^{O(1)}$ bits. Indeed, at a fixed vertex and layer the unnormalized weights in Lemma~\ref{lem:fixed_radius_partitions} are multiples of $R_0$ bounded by $R_a$. Each endpoint is a partial sum divided by the sum of all these weights, so the bound follows from Lemma~\ref{lem:length_grid} and $R_h\le Q_0NU_i$.
In a single descent each new weight is obtained by applying an affine map and multiplying by a fixed interval coefficient.
The sum of the bit lengths of these coefficients over the descent is $L_1^{O(1)}$, bounding the bit lengths of the resulting weights.
The number of positive positions per input and the work per position and input are both $L_1^{O(1)}$, giving the claimed work bound.
\end{proof}

We next turn the forest of Lemma~\ref{lem:routing_construction_cost} into a linear routing map.
When two routes meet, we add their signed demands and send only the net amount along their common path.

\begin{lemma}
\label{lem:linear_routing_map}
A position is a vertex of a particular layer together with its location in the graph. Several positions may have the same location.
Each initial position receives the demand at its vertex.
A transfer sends a fixed fraction of the signed amount at its starting position along a tree path to a position in a strictly later layer.
We call an upper bound on the path length its budget.
The charge of a transfer is its budget times the absolute value of the amount sent.
At an intermediate position we sum all incoming signed amounts before distributing the sum.
A full route is a sequence of transfers with positive fractions from one initial position to the last layer.

Let $\overline d$ be defined in Lemma~\ref{lem:length_grid}.
Consider a graph of size $s\le N$ at depth $0\le i\le\overline d$.
There is a factor $F=L_1^{O(1)}$ and a deterministic layered linear routing construction of build cost $Fs$ with the following properties.
An input or intermediate position has at most $F$ reachable later positions, counting all outgoing transfers there.
Each transfer follows a tree path with a known budget. Each physical edge occurs in at most $F$ distinct trees.
For a unit transfer between the endpoints of an edge of length $d$, the sum of absolute transferred amounts times budgets is at most $Fd$.
The initial transfer fractions at each input are nonnegative and sum to one. Each route then follows unique parents to a single final position per component.
The transfer fractions have $L_1^{O(1)}$ bits.
\end{lemma}
\begin{proof}
Let the positions and route weights be defined in Lemma~\ref{lem:routing_construction_cost}.
At the input $v$ distribute its demand among the starting positions in proportion to their weights.
At every nonfinal position send the total incoming signed amount to its parent.
Use the tree of the destination position, and for a destination in layer $b$ use budget $CL_1R_b$ for a sufficiently large fixed integer $C$.
Use a separate copy of a part's tree per position beginning there.
All starts are in the indicated trees by Lemma~\ref{lem:routing_construction_cost}(a).
Its Part (b) bounds the multiplicities, the number of transfers reachable per input and the total construction time.
Each transfer needs just a pointer to its tree and a starting vertex.

For a unit pair at $v,x$ of edge length $d$, the signed amount on the transfer from $\sigma$ to its parent is $w_\sigma(v)-w_\sigma(x)$.
This follows by summing the starting masses below $\sigma$, including starts at $\sigma$.
By Eq.~\eqref{eq:interval_tail} its budget times the absolute amount is at most $L_1^{O(1)}d$, since the denominator there uses the parent's radius.
For an initial transfer to layer $b>1$, the starting weight is $f_0(w)$ at the destination of mass $w$.
For its charge we have
\begin{equation*}
    CL_1R_b f_0(w)\le CL_1R_b\cdot 2D_*Q_0^{1-b} =2CL_1D_*Q_0R_0 \le 2CL_1D_*Q_0d\le L_1^{O(1)}d,
\end{equation*}
where the first step follows from Lemma~\ref{lem:weight_splitting}(a) and the second step follows from $R_b=R_0Q_0^b$.
The third step follows from $R_0\le d$ in Lemma~\ref{lem:length_grid}, and the last step follows from the polynomial bounds on $D_*$ and $Q_0$.

For $b=1$ use the budget $CL_1R_1$ itself.
There are only $L_1^{O(1)}$ nonzero transfers for the two inputs, proving the claim.
\end{proof}

Finally, we show that the new edge lengths computed from the transfer budgets satisfy the bounds of Lemma~\ref{lem:length_grid} at the next depth.

\begin{lemma}
\label{lem:pair_budgets_and_route_counts}
Let $N,\widehat N,\overline d$ be defined in Lemma~\ref{lem:length_grid} and assume that $N$ is sufficiently large.
For a pair $a$ of routes from the endpoints of an edge of length $d$, let $b_a$ be $d$ plus the sum of their transfer budgets up to their first common position.
At depth $i<\overline d$, each pair budget $b_a$, its dyadic bucket top $D$ with $D/2<b_a\le D$, and every unchanged edge length satisfy the grid and size bounds at depth $i+1$.
The ratio of lengths is at most $N^{O(1+\Lambda)}$.
Let the routing factor $F$ be defined in Lemma~\ref{lem:linear_routing_map}.
There are $O(L_1\Lambda/L_2)$ layers.
For a sufficiently large fixed integer $C_3$, both $1+F$ and the square of the number of routes from any vertex are at most $L_1^{C_3}$.
\end{lemma}
\begin{proof}
Fix a depth $i$. Each component has diameter at most $NU_i$.
Let $h$ and the radii $R_1,\ldots,R_{h+1}$ be defined in Lemma~\ref{lem:routing_construction_cost}.
The first radius $R_h$ exceeding $NU_i$ is at most $Q_0NU_i$.
Let $B_{\rm route}$ be the budget of one route.
We have
\begin{equation*}
    B_{\rm route}\le CL_1\sum_{a=1}^{h+1}R_a
    \le 2CL_1R_{h+1}\le C'L_1Q_0^2NU_i,
\end{equation*}
where the first step follows because a route visits each layer at most once and pays the budget of Lemma~\ref{lem:linear_routing_map}.
The second step follows by summing the geometric series with ratio $1/Q_0\le1/2$.
Define $C':=2C$. The last step follows from $R_{h+1}=Q_0R_h\le Q_0^2NU_i$.

For a pair $a$ on an edge of length $d$, the two route budgets give
\begin{equation*}
    R_0\le d\le b_a\le d+2C'L_1Q_0^2NU_i\le (1+2C'L_1Q_0^2N)U_i.
\end{equation*}
The bucket condition $b_a\in(D/2,D]$ gives $b_a\le D<2b_a$. It follows that
\begin{equation*}
    b_a\le D<2b_a\le 2(1+2C'L_1Q_0^2N)U_i=o(\widehat N^2U_i),
\end{equation*}
where the last step follows from $L_1Q_0^2=2^{O(L_2)}=(\log N)^{O(1)}$ and $N\le\widehat N$.
Thus $D$ and $b_a$ lie in $[R_0,U_{i+1}]$ since $U_{i+1}=\widehat N^2U_i$. A direct edge retains its old length.

Both $R_0$ and $D$ are powers of two, so $D\ge R_0$ implies that $D$ is an integer multiple of $R_0$.
Each radius $R_a=Q_0^aR_0$ and each transfer budget $CL_1R_a$ is also an integer multiple of $R_0$.
Since all input lengths lie on the grid $R_0\mathbb Z$, so do all path sums and pair budgets.
These numbers and the distances used for the partitions have $O(L_1(1+\Lambda))$ bits by Lemma~\ref{lem:length_grid}.

For $i\le\overline d$ we have $\log(NU_i/R_0)=O(L_1(1+\Lambda))$.
Dividing by $\log Q_0=200L_2$ gives $O(L_1\Lambda/L_2)$ layers.
By Lemma~\ref{lem:routing_construction_cost} the number of full choices per vertex and the number of tree copies per part are both polynomial in $L_1$.
After its initial choice a route follows unique parents.
By Lemma~\ref{lem:linear_routing_map}, $F$ is polynomial in $L_1$. A sufficiently large fixed integer $C_3$ therefore gives a common bound $L_1^{C_3}$ on $1+F$ and the squared route count.
\end{proof}

\section{Decremental path data structure}
\label{sec:decremental_paths}

\subsection{Main result}

\begin{theorem}[DecrementalPaths]
\label{thm:decremental_paths}
There is a deterministic data structure (\textnormal{\textsc{DecrementalPaths}} in Algorithm~\ref{alg:decremental_paths}) that maintains a set $A\subseteq E_B$ of selected edges in an unweighted multigraph $B=(V_B,E_B)$.
For each live edge $a\in E_B$, it maintains an oriented walk $P_a$ on $A$ that joins the endpoints of $a$ and uses at most $D:=4\ell Z_r$ edges.
Here $N$ is sufficiently large and $\ell,p,r,Z_r$ are as in Definition~\ref{def:path_and_flow_parameters}.
Both the space in $O(\log N)$-bit words and the total work for initialization, updates and reports are at most $sp^{O(1)}$.
It supports the following procedures.
\begin{enumerate}[label=(\alph*)]
    \item \textnormal{\textsc{Init}}$(B=(V_B,E_B),N\in\mathbb N_{\ge2},s\in\{p+1,\ldots,N\})$.
    This procedure takes as inputs $N$, $s$ and an unweighted multigraph $B$ with ordered incidences satisfying the input conditions of Definition~\ref{def:paths_under_vertex_splits}.
    It constructs and reports $A$ and the walks $P_a$ for all $a\in E_B$.
    \item \textnormal{\textsc{Update}}$(\Delta\colon\text{batch of edge deletions and interval splits})$.
    This procedure applies the edits in $\Delta$ in order.
    After each edit, it reports all changes to $A$ and the new list of signed edge identifiers for each changed walk.
    \item \textnormal{\textsc{Query}}$(a\in E_B)$.
    This procedure takes the record of a live edge $a$ as input and returns a handle to $P_a$ in $O(1)$ time.
    The handle is valid until the next edit.
    Listing the $t$ edges of $P_a$ takes $O(1+t)$ work.
\end{enumerate}
For every sequence of updates allowed by Definition~\ref{def:paths_under_vertex_splits}, the total number of insertions into and removals from $A$, including the initial selections, is at most $(s/p)Z_r^{O(1)}$.
\end{theorem}
\begin{proof}
Lemmas~\ref{lem:paths_init}, \ref{lem:paths_update} and~\ref{lem:paths_query} prove the three operations. Lemma~\ref{lem:path_repair_work} gives the bounds on the selections and work. The construction uses the cover of Lemma~\ref{lem:decremental_cover} and the two refinements in Definition~\ref{def:two_refinements}. Charge each stored word to the operation that writes it. All indices, counts and weights are polynomially bounded in $N$. A query reads the stored walk without copying it.
\end{proof}

\begin{algorithm}[!ht]
\caption{\textsc{DecrementalPaths} data structure}
\label{alg:decremental_paths}
\begin{algorithmic}[1]
\DataStructure{DecrementalPaths} \Comment{Theorem~\ref{thm:decremental_paths}}
    \Members
        \State $B=(V_B,E_B)$ with ordered incidence trees \Comment{Unweighted multigraph}
        \State $N\in\mathbb N_{\ge2}$, $s\in\{p+1,\ldots,N\}$, $p=2^{\lceil\ell/r_0\rceil}$, $D=4\ell Z_r$ \Comment{Definition~\ref{def:path_and_flow_parameters}}
        \State $A\subseteq E_B$, $i_a\in\{0,\ldots,\log p\}$ for $a\in E_B$ \Comment{Selected edges and levels}
        \State $P_a$ an oriented walk on $A$ for $a\in E_B$ \Comment{$0\le |P_a|\le D$}
        \State Graphs $H_i,B_i$ for $0\le i<\log p$ \Comment{Definition~\ref{def:two_refinements}}
        \State Covers, representatives and stored paths \Comment{Lemma~\ref{lem:representative_paths}}
        \State Node counts in $\mathbb Z_{\ge0}$, request lists and a queue of pending repairs
    \EndMembers
    \Procedure{Init}{$B=(V_B,E_B),\,N\in\mathbb N_{\ge2},\,s\in\{p+1,\ldots,N\}$} \Comment{Lemma~\ref{lem:paths_init}}
        \State Set $D\gets4\ell Z_r$. Build the incidence trees. Set $A\gets\emptyset$ and all counts to zero.
        \State Initialize all $B_i,H_i$ with every edge. Build the covers and store the paths.
        \For{each still unselected edge $a$ in order}
            \State \Call{Repair}{$a,0$}
        \EndFor
        \State Report $A$ and the walks.
    \EndProcedure
    \Procedure{Update}{$\Delta\colon$ batch of deletions and interval splits} \Comment{Lemma~\ref{lem:paths_update}}
        \For{each edit in $\Delta$}
            \State Flag affected requests using the lists. Cancel the request of a deleted edge.
            \State Apply the edit at every level. Restore the paths of Lemma~\ref{lem:representative_paths}.
            \For{each flagged live edge $a$ still unselected, once}
                \State \Call{Repair}{$a,i_a+1$}
            \EndFor
            \State Report the changes to $A$ and to the walks.
        \EndFor
    \EndProcedure
    \Procedure{Repair}{$a\in E_B,\,i\in\{0,\ldots,\log p\}$} \Comment{Lemma~\ref{lem:path_repair_work}}
        \State $i_a\gets i$. If $i=\log p$, select $a$, set $P_a\gets(a)$ and \Return.
        \State Find the path of Lemma~\ref{lem:representative_paths} in $B_i$. Save its signed list as $P_a$.
        \State Record all its nodes, including the node of an empty path, and increment their counts.
        \State Split each node reaching $p/2^i$ uses. Keep its list and restore the stored paths.
    \EndProcedure
    \Procedure{Query}{$a\in E_B$} \Comment{Lemma~\ref{lem:paths_query}}
        \State \Return the handle to $P_a$.
    \EndProcedure
\EndDataStructure
\end{algorithmic}
\end{algorithm}

\begin{definition}[Parameters for the path and flow data structures]
\label{def:path_and_flow_parameters}
Use the input order on vertices, edges and incidences. Give new records successive identifiers in creation order. Unless specified otherwise, process simultaneous changes and break ties in these orders.
Define $\ell:=\lceil\log N\rceil$ and $a:=\lceil\log\ell\rceil$. For sufficiently large $N$ define
\begin{equation*}
    r_0:=\lfloor(\ell/a)^{1/3}\rfloor,\qquad r:=2r_0,\qquad
    p:=2^{\lceil\ell/r_0\rceil},\qquad Z_r:=\ell^{cr}.
\end{equation*}
Here $c$ is a sufficiently large absolute integer chosen so that $4\ell Z_r$ bounds the length in Lemma~\ref{lem:representative_paths}. Use blocks of $\lceil s/p\rceil$ graph edits at size $s>p$ and stop at size at most $p$. We have
\begin{equation*}
    p^{r_0}\ge N,\qquad r_0^2\log\ell\le\ell/r_0,\qquad
    \log p=O(\ell^{2/3}(\log\ell)^{1/3}).
\end{equation*}
The first bound follows from the definition of $p$. The second follows from $r_0^3a\le\ell$ and $\log\ell\le a$. The last follows from $r_0=\Theta((\ell/\log\ell)^{1/3})$. In particular
\begin{equation*}
    Z_r^{O(1)}=p^{o(1)},\qquad
    Z_r^{O(r)}=\ell^{O(r_0^2)}=p^{O(1)}=N^{o(1)}.
\end{equation*}
Indeed $r_0\log\ell=o(\ell/r_0)$, and the second bound above controls the product over $r$ levels. A reduction by a factor of at least $\sqrt p$ has depth at most $r\le\overline d$ for sufficiently large $N$, by Lemma~\ref{lem:length_grid}. Compute $r_0$ as the largest integer with $r_0^3a\le\ell$.
\end{definition}

\begin{definition}[Paths under vertex splits]
\label{def:paths_under_vertex_splits}
Let $p<s\le N$ and let $\ell,p$ be as in Definition~\ref{def:path_and_flow_parameters}. Consider an unweighted multigraph with $s\ell^{O(1)}$ edges and initially $(s/p)\ell^{O(1)}$ vertices.
There are at most $(s/p)\ell^{O(1)}$ edge deletions and vertex splits. Fix an order of the incidences at each initial vertex. A split separates those incidences of the current vertex lying in a specified interval of the original order from the remaining ones. The two ends of a loop may separate. Moving an incidence preserves its edge identifier.
\end{definition}

\subsection{Initialization}

\begin{lemma}
\label{lem:paths_init}
After \textnormal{\textsc{Init}}, each request has a walk of at most $D$ edges on the selected subset.
\end{lemma}
\begin{proof}
Start the two refinements in Definition~\ref{def:two_refinements} on the original roots at each level. A selected edge represents itself. For each remaining edge, Lemma~\ref{lem:representative_paths} gives a path of at most $D$ selected edges in $B_0$. Identifying its nodes with their original vertices gives the required walk in $B$. A later split within a vertex preserves the saved list, and a first selection replaces it by a one-edge walk.
\end{proof}

\subsection{Updates}

\begin{lemma}
\label{lem:paths_update}
After \textnormal{\textsc{Update}}, every surviving request has a valid walk. A request undergoes at most $1+\log p$ calls to \textnormal{\textsc{Repair}}, including initialization.
\end{lemma}
\begin{proof}
A deletion cancels the request of the deleted edge and removes the edge from $A$ if present. A surviving walk can fail only by using a deleted edge or by losing a join or an endpoint at a split. Lemma~\ref{lem:path_repair_work} detects all these changes, including the separation of the ends of an empty walk. Each surviving unselected request so detected advances one level. Lemma~\ref{lem:representative_paths} applies again at its new level if this level is below $\log p$. At level $\log p$ the edge is selected directly. Each selected edge represents itself until deletion.
\end{proof}

\subsection{Queries}

\begin{lemma}
\label{lem:paths_query}
\textnormal{\textsc{Query}} returns a current walk with the access and listing costs of Theorem~\ref{thm:decremental_paths}.
\end{lemma}
\begin{proof}
Store a pointer from each live edge to its latest list of oriented identifiers. These identifiers survive incidence moves. Lemmas~\ref{lem:paths_init} and~\ref{lem:paths_update} give validity. Following the pointer and reading the list gives the two bounds. A handle is used before the next edit.
\end{proof}

\subsection{Short paths after edge deletions}

\begin{definition}[Parameters for the matchings]
\label{def:match_params}
Use $\ell,r,p$ of Definition~\ref{def:path_and_flow_parameters}. Define
\begin{equation*}
 L:=2\ell+2,\quad \beta:=1/(128r),\quad \alpha:=\beta/128,\quad R:=\lceil64L/\beta\rceil,\quad T:=\lceil16RL/\alpha\rceil.
\end{equation*}
A matching across a cut has one end of each edge on each side. We allow unmatched vertices.
\end{definition}

\begin{lemma}[Number of matchings]
\label{lem:matching_rounds}
Use $\alpha,\beta,R$ of Definition~\ref{def:match_params}. Start with the empty graph on $1\le q\le N^2$ vertices. In each round take a cut with at most $\alpha q$ crossing edges and add a matching of at least $\beta q/2$ edges across it. There are fewer than $R$ rounds.
\end{lemma}
\begin{proof}
Start with the identity matrix of order $q$. For each matched pair replace its two rows by their average. The matrix stays doubly stochastic. For any fixed cut, sum in each row the mass on columns on the opposite side and add these sums. Initially this quantity is zero. An averaging within one side preserves it and a crossing averaging increases it by at most one. Applying this to the cut of the current round throughout all previous rounds gives a sum of at most $\alpha q$.

At most $4\alpha q$ rows have more than $1/4$ of their mass across this cut. Thus at least $\beta q/4$ matched pairs have their two probabilities of lying on the first side differing by at least $1/2$. For probabilities $x,y$ the increase in the sum of the two row entropies is at least $2H((x+y)/2)-H(x)-H(y)\ge(x-y)^2$, where $H$ is binary entropy. The first inequality follows by conditioning on the side and using concavity of entropy within each side. The second follows from $H''(x)\le-4$ on $(0,1)$ and continuity. All other gains are nonnegative. Each round therefore increases the sum by at least $\beta q/16$, and the sum is at most $q\log q$. The matrix is used only in the proof.
\end{proof}

\begin{lemma}[Finding paths for a matching]
\label{lem:matching_search}
In an unweighted graph of size $s$ let two disjoint sets of possible endpoints be given. Repeatedly take a shortest path of length at most $D$ between the sets, removing its two ends from eligibility. Allow further edge and vertex deletions. The total work until no such path remains is $s(D+1)\ell^{O(1)}$.
\end{lemma}
\begin{proof}
Keep distances from the first set truncated at $D+1$. For each positive label at most $D$ keep the incident edges to vertices one unit closer. Keep a list of eligible targets of label at most $D$. Each gives a path by following these edges. To obtain a shortest path keep the targets ordered by label. Matched endpoints may still be used for transit.

When a source leaves the first set or a nonsource below the truncation loses its last predecessor, raise its label by one and update the incident lists. Recheck support before each raise. A truncated label needs no predecessor. Continue until every label below the truncation is supported. Each raise preserves the two distance inequalities on each edge. The predecessor paths then certify equality up to the truncation. Every label rises at most $D+1$ times. Scanning incident edges at each raise and listing at most $s$ paths gives the bound.
\end{proof}

\begin{lemma}[A cut or a set with short paths]
\label{lem:cut_or_short_paths}
Let $H$ be an undirected multigraph of maximum degree at most $R$ on $q\le\min\{N^2,p^j\}$ vertices, where $q$ is a power of two and $0\le j\le r$. There is a deterministic algorithm that returns one of the following.
\begin{enumerate}[label=(\alph*)]
    \item A cut with at least $\beta q$ vertices on each side and at most $\alpha q$ crossing edges.
    \item A set of at least $(1-16j\beta)q$ active vertices. Under edge deletions the set only shrinks. After $f$ deletions at most $fp\ell^{O(j+1)}$ vertices have been lost from the initial set. Any two active vertices can be joined in the surviving graph in $\ell^{O(j+1)}$ work by a walk of length $\ell^{O(j+1)}$.
\end{enumerate}
Construction and maintenance, including reporting all losses, take $qp^2\ell^{O(j+1)}$ work in total, excluding walk queries.
\end{lemma}
\begin{proof}
For $q=1$ retain the vertex. Otherwise define $b:=\min\{p,q\}$, $w:=q/b$, $D:=2T$ and $C:=\lceil64DR/\alpha\rceil$. We construct groups of $w$ vertices and then join the groups. During construction keep an excluded set $X$, initially empty. In the first phase remove an edge from further searches after $C$ uses. In the second phase start fresh counters with allowance $pC$. Keep $X$ in both phases. Exclusions and saturation affect subsequent searches only. All paths already found are still walks in $H$.

Use Lemma~\ref{lem:matching_search} with cutoff $D$ outside $X$ and without saturated edges. Within a matching, remove matched endpoints from eligibility but allow them for transit. When two nonempty sets of available unmatched endpoints are farther than $D$ apart, their radius-$T$ balls in the search graph are disjoint. Choose the smaller ball. Growing from its endpoint set, some ball $U$ of radius below $T$ has at most $\alpha|U|/4$ outgoing edges in the search graph. Otherwise the size grows by a factor greater than $1+\alpha/(4R)$ at each step, exceeding $2^L$ by the choice of $T$. Add $U$ to $X$. It contains all the chosen endpoints and at most half the remaining vertices. As soon as $|X|\ge\beta q$, return its cut. The other side has size at least $(1-\beta)q/2$. Each crossing edge was either saturated or counted when its first endpoint entered $X$.

For $q>p$, take $w$ unused vertices outside $X$ and start with the empty graph on them. Apply this lemma at height $j-1$ to that graph. If it gives Part~(b), keep the group and its structure. Otherwise try to add a matching of $\lceil\beta w/2\rceil$ edges across the returned cut by the searches in $H$. Each group edge stores its path in $H$. On success repeat the recursive call on the enlarged graph. Lemma~\ref{lem:matching_rounds} bounds the number of successful rounds by $R$ and hence bounds the degree by $R$.

On failure there are more than $\beta w/2$ unmatched vertices on either side, including excluded vertices. If fewer than $\beta w/4$ members of this group are in $X$, the available unmatched sets each have at least $\beta w/4$ vertices. Apply the ball removal above. In either case discard the attempt and return its members outside $X$ to the unused pool. Each failed attempt accounts for at least $\beta w/4$ distinct vertices of $X$, since later attempts avoid $X$. There are fewer than $4b$ failures before a possible final failure returning a cut, hence at most $5b$ attempts in total. Stop when fewer than $w$ unused vertices remain outside $X$. For $q\le p$ take singleton groups directly.

In the second phase consider every unordered pair of retained groups. Match $\lceil w/4\rceil$ pairs of their initial active vertices by paths in $H$. Each initial active set has size at least $7w/8$ by induction. On failure discard a group of this pair having at least $w/8$ members in $X$. If neither qualifies, each available unmatched set has size at least $w/8$. First apply the ball removal, then discard the qualifying group. Skip discarded groups in all later searches. Store the paths between surviving groups as links.

The two phases use at most $5qR$ and $b^2w\le pq$ paths, respectively, including unsuccessful attempts. Thus at most $5qRD/C+pqD/(pC)\le\alpha q/2$ edges saturate. Together with the edges counted at removals this proves Part~(a) whenever a cut is returned. Otherwise fewer than $\beta q$ vertices were excluded while unused, fewer than $w\le\beta q$ were left over when $q>p$, and at most $8\beta q$ vertices were in discarded groups of the second phase. Here $1/p\le\beta$ for large $N$. Taking the union of the remaining initial active sets loses at most $(16(j-1)\beta+10\beta)q$ vertices.

For maintenance, an edge deletion disables the group edges and links using it. Process the group deletions recursively. A lost active vertex becomes unavailable for all incident links. Drop a group when it has lost at least $w/16$ of its initial active vertices. After processing these losses, if two remaining groups have no surviving link with both ends active, drop both groups. Report every lost active vertex. Walks within a retained group may use inactive vertices for transit.

Let $M_j f$ bound the number lost after $f$ deletions and take $M_0=0$. At most $Cf$ group edges and $pCf$ links fail directly. Losses in the children and individual drops cost at most $17CM_{j-1}f$ vertices. At a paired drop fewer than $w/8$ of the links of that pair could have lost an endpoint, since the links form a matching. At least $w/8$ links thus failed directly. This pair is charged only once, so we may take
\begin{equation*}
    M_j:=17CM_{j-1}+16pC\le p\ell^{O(j+1)}.
\end{equation*}
The first phase uses a common counter per edge over all attempts. Thus the factor $p$ occurs only in the additive term.

Within a group use the child walk. Between groups concatenate two child walks and a surviving link. Each group edge expands into at most $D$ edges of $H$, giving a length bound $Y_0=0$, $Y_j=D(2Y_{j-1}+1)=\ell^{O(j+1)}$. Keep the live links of each group pair in a list, together with their lists by endpoint and by edge occurrence. The query work satisfies the same bound up to polynomial factors in $\ell$. Each incidence is removed at most once. Maintain queues of lost vertices and newly empty lists, processing losses before paired drops.

There are at most $5b(R+1)+b^2$ searches or checks outside the recursive calls, each costing $q\ell^{O(1)}$ including the ball searches. With $T_j(q)$ denoting the work including all later deletions, we have
\begin{equation*}
    T_j(q)\le 5b(R+1)T_{j-1}(w)+qp^2\ell^{O(1)}.
\end{equation*}
Since $bw=q$, induction proves the work bound.
\end{proof}

\subsection{A cover under deletions and splits}

\begin{definition}[Incidences of the pairs]
\label{def:match_incidence}
In an unweighted multigraph make a regular vertex for each edge and a special vertex for each endpoint vertex. For a bucket of Definition~\ref{def:class_graph}, these are its pairs and its classes before identifying labels, respectively. Join each regular vertex to its two ends by unit edges, keeping both incidences of a loop. A restriction to a set of regular vertices keeps all their incidences and omits isolated special vertices. A ball counts only regular vertices, with distances measured in the incidence graph. At a split move the smaller incidence list by the original counts, including deleted positions.
\end{definition}

\begin{lemma}[A cover of the surviving pairs]
\label{lem:decremental_cover}
In the incidence graph of Definition~\ref{def:match_incidence}, let $m_0\le N^2$ be the initial number of regular vertices. Omit empty incidence lists and ignore splits with an empty side on the live incidences. Under deletions of pairs and splits of classes one can set aside at most $m_0/p$ exceptional pairs over the entire block. On the remaining graph maintain clusters of regular vertices with the following properties.
\begin{enumerate}[label=(\alph*)]
    \item Every ball of radius four about a regular vertex is contained in one cluster. Each regular vertex enters $O(\ell^2)$ clusters in total. Every entry and departure is reported.
    \item Any two regular vertices of a cluster admit a walk in its current restriction of length and query time at most $Y=\ell^{O(r_0)}$.
    \item Construction, maintenance and all membership reports take $m_0p^{O(1)}$ deterministic work, excluding walk queries.
\end{enumerate}
\end{lemma}
\begin{proof}
Define $d_0:=4$, $a_0:=16L^3$ and $H_0:=2d_0a_0$. We first give a procedure on a cluster of $m$ regular vertices. It either maintains the walks, finds two regular vertices farther than $2H_0$ apart, or sets aside a small set so that every remaining ball of radius $H_0$ in this restriction has at most $m/p$ regular vertices.

For $m>p^{16}$ start with $F=\emptyset$. In the restriction without $F$ construct the partitions of Lemma~\ref{lem:fixed_radius_partitions} at radius $H_0$. Fix a common integer bound $D_0=O(LH_0)$ on part diameters, twice the rounded upper bound on the tree radii in that lemma. If every part has at most $m/p$ regular vertices, set aside $F$ permanently and delete it throughout the cover. Padding gives the stated ball bound. Otherwise take $q$ regular vertices in a larger part, with $q$ the largest power of two at most $m/p$. Their mutual distances are at most $D_0$.

Start with the empty graph on these $q$ vertices. Apply Lemma~\ref{lem:cut_or_short_paths} at height $r$, since $q\le N^2\le p^r$. For each returned cut try to add $\lceil\beta q/2\rceil$ matching edges across it by Lemma~\ref{lem:matching_search} in the restriction without $F$ at cutoff $D_0$. In this round remove a regular vertex after $p^8$ paths have used it, counting endpoints. Special vertices have no such limit. On success store the paths of the new edges, restore the removed vertices for the next round and repeat. Lemma~\ref{lem:matching_rounds} gives fewer than $R$ successful rounds. Stop on obtaining an active set or on a failed matching.

On failure let $Z$ be the regular vertices saturated in the failed round. Then $|Z|\le q(D_0+1)/p^8\le\beta q/4$ for large $N$. At least $\beta q/4$ unmatched vertices on each side remain outside $Z$. Every opposite pair among them was within distance $D_0$ before the round and is now farther than $D_0$, since only saturated vertices were forbidden for transit. Add $Z$ to $F$ and restart with new partitions. The number of regular pairs at distance at most $D_0$ never increases in this construction and drops by at least $(\beta q/4)^2$ per failure. Since $q\ge m/(2p)$, there are at most $64p^2/\beta^2\le p^3$ failures and
\begin{equation*}
    |F|\le p^3m(D_0+1)/p^8\le m/p^4.
\end{equation*}
All attempts together take $mp^{O(1)}$ work, using $\ell^{O(r+1)}=p^{o(1)}$. If an active set is obtained, $F$ was ignored only in constructing these paths.

Keep the stored paths of the successful construction. A moved incidence deletes its old copy and creates a new one. Disable each edge of the graph on the $q$ vertices as soon as one of its stored incidences disappears. One incidence deletion disables at most $Rp^8$ such edges by the limit on its regular endpoint. On deleting a regular vertex also remove it from the active sources if present. A deleted terminal cannot be used for transit on a surviving nonempty walk since all incident edges were disabled.

Count a removed vertex and its removed incidences separately. The loss bound of Lemma~\ref{lem:cut_or_short_paths} is at most $p^2$ per failed edge in aggregate. During $\lfloor m/p^{14}\rfloor$ elementary changes the loss of sources is at most
\begin{equation*}
    (p^2Rp^8+1)m/p^{14}=o(m/p)=o(q).
\end{equation*}
Before the budget is exhausted, at least $q/2$ sources remain since at least $7q/8$ were active initially. No query is answered in the middle of a batch.

In the full restriction keep distances through $2H_0$ from the decreasing set of sources. A regular vertex beyond that distance and any active source give a far pair. Otherwise join the two source paths by the walk of Lemma~\ref{lem:cut_or_short_paths}, expanding each edge on its stored path of length at most $D_0$. This takes $\ell^{O(r_0)}$ work. With $Y_j$ as in Lemma~\ref{lem:cut_or_short_paths}, we may bound the length by $Y:=4H_0+D_0Y_r$. If $m\le p^{16}$ keep the truncated distances from every regular vertex instead, discarding a search when its source disappears. A far pair gives the same test and otherwise we use a shortest path.

Use the labels of Lemma~\ref{lem:matching_search}. At a split give the new special vertex the old label and transfer the moved incidences before raising labels. The edge inequalities are preserved. Maintain predecessor lists at both ends, deleting the old incidences before testing support. Each incidence during its lifetime is scanned at most $2(2H_0+1)+O(1)$ times per search. Keep the out-of-range regular vertices in lists. This also implements the far pair test without scanning the cluster at every edit. Keep a list of the nonempty such lists for the searches in a small cluster. For a split send the moved incidences to the restrictions containing their regular endpoints and finish the whole move before testing the labels. If the whole local list moves, we may simply rename the special vertex, retaining its old local incidence identifiers. If a batch exhausts the budget, discard the old searches and construct on the resulting restriction before the next query.

It remains to maintain the clusters. Start with one cluster and assign each regular center to it. After a far pair is found, one of its two disjoint radius-$H_0$ balls has at most half the current regular vertices. After setting aside $F$ at size $m$, continue splitting the retained cluster until its size is at most $m/2$, then start a new construction on it. Until then every radius-$H_0$ ball there has size at most $m/p$, hence at most half the current size. Indeed, identifying split vertices maps a later walk to an earlier one. Empty clusters are discarded.

Give each regular vertex a shared weight $w_v$, initially one. For nonempty clusters define
\begin{equation*}
    c(C):=1+\lceil\log |C|\rceil,\qquad w(C):=\sum_{v\in C}w_v,\qquad \Psi:=\sum_C c(C)w(C).
\end{equation*}
Initially $\Psi\le 2Lm_0$. From a center with a ball of size at most $|C|/2$ grow balls in the restriction of $C$ in steps of $2d_0$. For some inner ball $U$ and its next annulus $Z$ we have
\begin{equation*}
    |U\cup Z|\le |C|/2,\qquad |Z|\le |U|/L,\qquad w(Z)\le w(U)/L^2.
\end{equation*}
Indeed at most $(L+1)\ln m_0$ steps fail the size growth test and at most $(L^2+1)\ln(2Lm_0)$ fail the weight test, using the potential bound verified below. Their sum is less than $a_0$. For a far pair interleave the two searches one operation at a time and stop upon the first valid step. Regular distances are even, so the search need not scan beyond the last regular layer. Each scanned incidence has its regular endpoint in the ball. The work is $|U\cup Z|\ell^{O(1)}$.

Retain $C\setminus U$, create $U\cup Z$ and double the shared weights on $Z$. If $U$ has radius $i$, move the centers assigned to $C$ at distance at most $i+d_0$ to the new cluster. The other assigned centers stay. The triangle inequality preserves the assignments. Every required path of a moved center stays within radius $i+2d_0$, and no required path of a remaining center meets $U$. Indeed every regular vertex of a shortest path in such a ball was in $C$ by the previous assignment, so the path was present in its restriction. Deletions and splits alone cannot enlarge a ball.

The coefficient of each vertex of $U$ drops by at least one. A vertex $v\in Z$ has at most $1+\log w_v$ previous copies, since every duplication doubled its weight. Also $w_v\le w(C)/L^2\le2m_0/L\le 2^{L-4}$ for large $N$. Thus the increase on $Z$ is at most
\begin{equation*}
    ((L-3)(L+1)+2L)w(Z)\le w(U).
\end{equation*}
This proves that $\Psi$ never increases. Each vertex duplicates $O(L)$ times. Along each line of descent, entering a new cluster at least halves the size. Thus a vertex enters $O(L^2)$ clusters in total.

The sum of cluster sizes at creation is $O(m_0L^2)$. Forward changes to current copies only. An incidence moves $O(\ell)$ times by the smaller list rule. At a cluster split update the retained restriction by deletions and initialize the new one. Keep the searches on the retained side until a restart. A separator starts the halving rule even when $F$ is empty. Remove an exception from all restrictions before answering another query. Thus the number of local changes, including departures from retained clusters, is $m_0\ell^{O(1)}$. On an identifier that reaches the halving threshold, the cost of its next construction is charged to its previous size by a geometric sum. The sum of the sizes at restarts due to the edit budget is at most $2p^{14}$ times this count. After a set $F$ is set aside, the next such event on that retained identifier has at most half the former size. Hence at most $O(m_0L^2/p^4)\le m_0/p$ pairs are set aside. Each split creates a nonempty cluster and every nonempty set of exceptions permanently removes regular vertices. Process all affected clusters before the next query. The cumulative membership bound and the restart counts give termination. All constructions, searches and membership reports together take $m_0p^{O(1)}$ work.
\end{proof}

\subsection{Maintaining explicit paths in two refinements}

\begin{definition}[Two refinements of the incidences]
\label{def:two_refinements}
For each nonempty initial incidence list of $B$ fix a balanced binary tree with the incidences as leaves in order. The two ends of a loop have distinct leaves. Keep the positions of deleted incidences. A partition consists of disjoint rooted subtrees covering all the leaves. We identify each subtree with its root. Splitting a node replaces it by its two children.

Define $b:=\log p$. For each $0\le i<b$ use two partitions, initially consisting of the original roots. They give graphs $B_i$ and $H_i$ with the same live edge identifiers as $B$. The partition of $H_i$ refines that of $B_i$, and each node of $B_i$ lies in one current vertex of $B$. Thus we have maps
\begin{equation*}
    H_i\longrightarrow B_i\longrightarrow B
\end{equation*}
which identify vertices and keep the orientations of the edges. When a node of $B_i$ splits, split it in $H_i$ if it is still present there. Otherwise its descendants already lie on the two sides. We also split nodes of $H_i$ separately.

The set $A$ is common to all levels. Select an edge the first time it is used in a stored path in Lemma~\ref{lem:representative_paths}, set aside in any cover, or requested at level $b$. Keep it until deletion. On selection cancel its outstanding request, if any, and set its walk to the edge itself. A selected edge stays in both graphs at every level. An exception leaves only the cover that declared it.
\end{definition}

\begin{lemma}[Paths between representatives]
\label{lem:representative_paths}
Fix $i<b$. Let $M$ be the initial number of edges and let $V_i$ be one plus the initial number of nonempty roots and the numbers of deletions and binary splits in $B_i$. For any live edge we can give a simple path in $B_i$ on selected edges joining its endpoints, of length at most $D=4\ell Z_r$, in $Z_r^{O(1)}$ work. Equal endpoints give the empty path. The number of selections charged to this construction is at most $(V_i+M/p)Z_r^{O(1)}$. The work apart from requests is at most $Mp^{O(1)}+(V_i+M/p)Z_r^{O(1)}$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:decremental_cover} to $H_i$. Here $M\le s\ell^{O(1)}\le N^2$ for sufficiently large $N$. Let $P=O(\ell^2)$ bound the cumulative number of memberships of a regular vertex and let $Y$ be the integer walk bound in that lemma. At every node $u$ of $H_i$ incident to a live nonexceptional edge, choose one such edge $e_u$ as its representative. Keep it until it is deleted, becomes exceptional or $u$ splits. At a split retire the old choice and choose anew at the two children.

For each cluster keep a balanced binary search tree of the records $(u,e_u)$ for which $e_u$ belongs to the cluster, ordered by the identifier of $u$. Each regular vertex represents at most two nodes. For each parent and child in the tree, with records $(u,e_u)$ and $(v,e_v)$, obtain a walk in the cluster from $e_u$ to $e_v$. Prepend the incidence from $u$ and append the incidence to $v$. At each regular vertex traverse its edge if the entering and leaving special vertices differ, and otherwise omit this step. This gives a walk from $u$ to $v$ in $H_i$ of at most $Y+1$ edges. When $e_u=e_v$ even a walk of zero incidences between representatives can give one edge.

Erase cycles in $H_i$ and store the resulting simple path as a list of signed edge identifiers. Select its edges. We use this list as a walk in $B_i$. Retire it when the two records cease to be parent and child or either record is removed. If a change to $B_i$ invalidates the walk, replace it using the current cover. A split at an internal node of the path in $H_i$ alone preserves the walk in $B_i$, since both children still project to the same node. A split at an endpoint in $H_i$ retires its record.

Consider an unselected edge $a$ with ends $u,v$ in $H_i$. Both representatives are at distance at most two from the regular vertex of $a$. Thus a cluster covering its radius-four ball contains both. Find such a common cluster by intersecting their membership lists. Follow the tree path between the two records and concatenate the stored lists, reversing the order and signs on a backward traversal. The lists meet at the current projections of the intervening records. The tree has height $O(\ell)$, so the walk has at most $O(\ell)(Y+1)\le4\ell Z_r$ edges by the choice of $c$ in Definition~\ref{def:path_and_flow_parameters}. Locate the current nodes by following incidence ancestors and erase cycles in $B_i$. This costs $Z_r^{O(1)}$ work. A selected edge can be used directly for distinct endpoints. For equal projected endpoints use the empty path in this lemma.

We next bound the number of times we store a path between two records. Record one use at each internal node of its simple path in $H_i$ at the time of storage. Keep the lists and counts even after a path is retired or the node is split. Give every new path its own identifier so that an obsolete entry can be skipped. Split each node reaching $C$ uses before storing another path, where $C$ is fixed below. A node with one incidence cannot be internal to a simple path.

When a node $x$ of $B_i$ splits, inspect the lists at $x$ and its ancestors. If two consecutive incidences separate, the node at which they met when recorded contains both leaves. It is $x$ or an ancestor of $x$, since a proper descendant is on just one side. At a surviving endpoint the original record is still present, so the end of the list and the representative follow the same projection. If that record is removed, its incident paths are retired.

Before deleting an edge inspect the ancestor lists of both its incidence leaves. These find every use of the edge at an internal node. Also inspect the tree edges incident to the current records at its two ends in $H_i$. A surviving endpoint record has never been split since the path was stored. Each such record occurs in at most $P$ trees and has degree at most three in each. This check includes paths consisting of one edge, which have no internal use. We may invalidate every current list found in these scans. Thus each change in $B_i$ causes at most $O(C\ell+P)$ such invalidations.

Let $I$ count the paths stored, including replacements, and let $S$ count the additional splits of $H_i$ due to the threshold $C$. There are $O(V_i+M/p+S)$ choices of representatives, since an exception can remove a representative at at most two ends. During one choice its record enters and leaves at most $P$ trees. Changing one record changes $O(\ell)$ tree edges, including rotations. For some fixed polynomial $Q=Q(\ell)\ge1$ independent of $C$ we therefore have
\begin{equation*}
    I\le Q(V_i+M/p+S)+QV_iC,\qquad S\le (Y+1)I/C.
\end{equation*}
The first inequality counts the new tree edges and the invalidations just bounded. The second follows since each additional split requires $C$ uses and each stored path contributes at most $Y+1$ uses. We may take $Q$ to be a sufficiently large constant times $\ell^4$. Choose $C:=\lceil4Q(Y+1)\rceil$. Then
\begin{equation*}
    I\le Q(V_i+M/p+V_iC)+I/4,\qquad
    (Y+1)I+M/p\le (V_i+M/p)Z_r^{O(1)}.
\end{equation*}
The first bound follows by substitution. The second follows by moving $I/4$ to the left and using $C,Y,Q\le Z_r^{O(1)}$. It counts all the edges of all stored paths and all exceptions, even if an edge is counted repeatedly.

Process the changes to the cover, the retirements and the invalidations before filling missing tree edges. On removing an item from the queue, check that the two records are still adjacent and still need a path. The bounds on $I$ and $S$ hold for every finite prefix, so the queue terminates. Maintain the lists of eligible incidences at a node by moving the smaller side at a split. Each incidence moves $O(\ell)$ times. Reading membership changes and updating the representative trees takes polynomial work in $\ell$ per report or tree change. Lemma~\ref{lem:decremental_cover} pays for the cover, and the counts above pay for the scans, list operations and path queries. This proves the work bound.
\end{proof}

\begin{lemma}[Work of the path repairs]
\label{lem:path_repair_work}
For $p<s\le N$ with $p$ as in Definition~\ref{def:path_and_flow_parameters}, Algorithm~\ref{alg:decremental_paths} maintains walks of length at most $4\ell Z_r$ for the input of Definition~\ref{def:paths_under_vertex_splits}. There are at most $(s/p)Z_r^{O(1)}$ selections and removals. The total deterministic work, including all reports, is $sp^{O(1)}$.
\end{lemma}
\begin{proof}
Initialize Lemma~\ref{lem:representative_paths} at all levels before processing the first request. For an unselected edge $a$ at level $i<b$, save the signed list of its simple path in $B_i$ and the nodes of that path at this time. The list now gives $P_a$ in $B$. It uses no pointers to the trees of representatives. Count one use of every path node, including the two endpoints, or just the one node of an empty path. Keep all past uses. Split each node reaching $C_i:=p/2^i$ uses. An internal node needs two incidences. At an endpoint the requested edge is unselected and the path edge is selected, so their incidences are distinct. An empty path also has two end incidences. Thus no singleton needs to split.

Keep every boundary introduced by an interval split of $B$. Each interval between successive boundaries belongs to a single current vertex, even if several intervals belong to the same vertex. At either new boundary inspect the lists at all nodes spanning it, including former nodes. They are among the ancestors of an adjacent leaf. A lost join, or a separation of an end of $a$ from its path, must occur at such a recorded node. This also detects an empty path whose ends separate. Split down to each boundary in every $B_i$, using $O(\ell)$ binary splits per level. On a deletion cancel the deleted request and inspect the ancestors of its two incidences in each level. Every path using the edge is recorded on these lists. Delete the edge in every copy.

Flag current requests before making the changes. Complete the changes in both refinements and restore all paths between representatives. Send each flagged surviving unselected edge once to the next level. On answering a request, save its list and all its uses before processing any resulting splits. Skip a pending request if its edge has meanwhile been selected at any level. Each first selection replaces the old walk by the edge itself, including a first selection during a repair. Use the current identifier to discard any stale entry in a use list or in the queue. All other changes of the auxiliary graphs alone preserve the lists already reported in $B$.

Let $V_{\rm in}$ be one plus $\lceil s/p\rceil$, the initial vertex count and the number of deletions and splits in $B$. Write $n_i$ for the number of requests reaching level $i$. For $0\le i<b$ we have
\begin{equation*}
    n_0\le M,\qquad n_{i+1}\le O(V_{\rm in}\ell C_i),\qquad
    V_i\le O(V_{\rm in}\ell)+(D+1)n_i/C_i.
\end{equation*}
The first bound counts the initial edges. The second follows since a change scans $O(\ell)$ lists per level and each contains at most $C_i$ uses. For the third bound the first term counts the roots, forced splits and deletions. Each other split requires $C_i$ uses, and one request contributes at most $D+1$ uses.

Since $C_0=p$ and $C_{i-1}=2C_i$ for $1\le i<b$, we obtain
\begin{equation*}
    V_i=O((D+1)(V_{\rm in}\ell+M/p))
    \le (s/p)Z_r^{O(1)},\qquad n_b=O(V_{\rm in}\ell).
\end{equation*}
Indeed $n_0/C_0\le M/p$, whereas $n_i/C_i=O(V_{\rm in}\ell C_{i-1}/C_i)=O(V_{\rm in}\ell)$ for $1\le i<b$. Now use Definition~\ref{def:paths_under_vertex_splits} and $D=4\ell Z_r$. The last bound uses $C_{b-1}=2$.

Sum Lemma~\ref{lem:representative_paths} over $b\le\ell$ levels and add the direct selections at level $b$. Each selected edge is removed at most once. This gives the claimed bound on changes of $A$. The scans in $B$ cost $O(V_{\rm in}\ell\sum_{i<b}C_i)=O(V_{\rm in}\ell p)$. There are at most $(b+1)M$ requests since a request never returns to a level. Each request and each list report costs $Z_r^{O(1)}$ apart from the maintenance already counted. Including all the covers gives $sp^{O(1)}$ work. The bounds hold for every sequence of legal changes, including choices depending on the previous answers.
\end{proof}

\section{Dynamic terminal graph data structure}
\label{sec:dynamic_terminal_graph}

\subsection{Main result}

\begin{theorem}[DynamicTerminalGraph]
\label{thm:dynamic_terminal_graph}
There is a deterministic data structure for terminal distances (\textnormal{\textsc{DynamicTerminalGraph}} in Algorithm~\ref{alg:dynamic_terminal_graph}) that maintains a terminal graph $J=(V_J,E_J)$ for an undirected graph $G=(V,E)$ of size $|V|+|E|\le s$ and a set $Q\subseteq V$ of terminals.
It maintains $Q\subseteq V_J$ and a map $\phi:V_J\to V$ that fixes $Q$.
Here $N$ is sufficiently large and $\ell,p,r,Z_r$ are as in Definition~\ref{def:path_and_flow_parameters}.
Write $\mathcal G_j:=[R_0,U_j]\cap R_0\mathbb Z$ for the length grid at depth $j$ in Lemma~\ref{lem:length_grid}.
Both the space in $O(\log N)$-bit words and the total work for initialization, updates and reports are at most $sp^{O(1)}$.
It supports the following procedures.
\begin{enumerate}[label=(\alph*)]
    \item \textnormal{\textsc{Init}}$(G,l\in\mathcal G_i^E,Q\subseteq V,N\in\mathbb N_{\ge2},s\in\{p+1,\ldots,N\},i\in\{0,\ldots,r-1\})$.
    This procedure takes as inputs a graph $G$ with reference orientations, its lengths $l$, the initial terminals $Q$ and the parameters $N,s,i$.
    It returns $J$, its lengths $l_J\in\mathcal G_{i+1}^{E_J}$, its size budget $s_J$ and the map $\phi$.
    For all $x,y\in Q$ connected in $G$,
    \begin{equation*}
        \operatorname{dist}_G(x,y)\le\operatorname{dist}_J(x,y)
        \le Z_r^{O(1)}\operatorname{dist}_G(x,y).
    \end{equation*}
    \item \textnormal{\textsc{Update}}$(\Delta\colon\text{batch of edge insertions and deletions},\Delta Q\subseteq V\setminus Q)$.
    This procedure applies $\Delta$ to $G$, adds $\Delta Q$ to $Q$ and reports the edits to $J$ while preserving the guarantees in Part~(a).
    Old lifts remain available until the corresponding deletions are processed.
    \item \textnormal{\textsc{Query}}$(a\colon\text{oriented edge of }J)$.
    This procedure takes $a=(x,y)$ as input and returns a description of a walk in $G$ from $\phi(x)$ to $\phi(y)$ of length at most $l_{J,a}$ in $\ell^{O(1)}$ work.
    The walk is empty, a single oriented edge or an ancestor path.
    Each edge of $G$ occurs at most $\ell^{O(1)}$ times across all current lifts, counting multiplicities.
\end{enumerate}
A block allows at most $\lceil s/p\rceil$ edge insertions and deletions in total and $(1+s/p)\ell^{O(1)}$ terminal additions, including the initial terminals.
A replacement counts as two edits.
The total number of vertices, edges and edits of $J$, including initialization, is at most $(s/p)Z_r^{O(1)}$.
\end{theorem}
\begin{proof}
Lemmas~\ref{lem:terminal_init}, \ref{lem:terminal_update} and~\ref{lem:terminal_query} prove the three parts. They apply Theorem~\ref{thm:decremental_paths} separately in each dyadic bucket.
The space bound follows by charging each stored word to its construction or update. The length and route data use $\ell^{O(1)}$ bits per entry by Lemmas~\ref{lem:length_grid} and~\ref{lem:routing_construction_cost}, and a query reads a stored lift without expanding it.
\end{proof}

\begin{algorithm}[!ht]
\caption{\textsc{DynamicTerminalGraph} data structure}
\label{alg:dynamic_terminal_graph}
\begin{algorithmic}[1]
\DataStructure{DynamicTerminalGraph} \Comment{Theorem~\ref{thm:dynamic_terminal_graph}}
    \Members
        \State $G=(V,E)$, $|V|+|E|\le s$ \Comment{Undirected graph with reference orientations}
        \State $N\in\mathbb N_{\ge2}$, $s\in\{p+1,\ldots,N\}$, $i\in\{0,\ldots,r-1\}$ \Comment{Definition~\ref{def:path_and_flow_parameters}}
        \State $J=(V_J,E_J)$, $Q\subseteq V\cap V_J$, $\phi:V_J\to V$, $\phi|_Q=\mathrm{id}_Q$ \Comment{Terminal graph}
        \State $\mathcal G_j\gets[R_0,U_j]\cap R_0\mathbb Z$ for $j\in\{i,i+1\}$ \Comment{Lemma~\ref{lem:length_grid}}
        \State $l\in\mathcal G_i^E$, $l_J\in\mathcal G_{i+1}^{E_J}$, $|V_J|+|E_J|\le s_J\le N$ \Comment{Lengths and child budget}
        \State Transfer trees, marks, suffix forest and ordered class incidences
        \State $E(B_d)\gets\{a:d/2<b_a\le d\}$, $d\in\{2^j:j\in\mathbb Z\}$ \Comment{Definition~\ref{def:class_graph}}
        \State \textsc{DecrementalPaths} $\mathcal H_d$ for each nonempty initial bucket $B_d$ \Comment{Algorithm~\ref{alg:decremental_paths}}
        \State Selected starts, compressed paths, root attachments and direct edge copies
    \EndMembers
    \Procedure{Init}{$G,\,l\in\mathcal G_i^E,\,Q\subseteq V,\,N\in\mathbb N_{\ge2},\,p<s\le N,\,0\le i<r$} \Comment{Lemma~\ref{lem:terminal_init}}
        \State Construct the routing map, pair the endpoint routes and form the suffix forest.
        \State Mark the inputs of $Q$, close the marks and form the initial classes.
        \For{each dyadic bucket $B_d$ of class edges}
            \State $\mathcal H_d.\Call{Init}{B_d,N,s}$ \Comment{Algorithm~\ref{alg:decremental_paths}}
            \State Index the route starts of the pairs selected by $\mathcal H_d$.
        \EndFor
        \State Build the compressed forest and attach its active roots. Include $Q$ in $J$.
        \State \Return $J$ with its lengths $l_J$, size budget $s_J$ and vertex map $\phi$.
    \EndProcedure
    \Procedure{Update}{$\Delta\colon$ batch of edge edits, $\Delta Q\subseteq V\setminus Q$} \Comment{Lemma~\ref{lem:terminal_update}}
        \State Update $G$ and $Q$. Mark edited endpoints, new terminals and affected destinations.
        \State Close marks and cut the forest. Batch pair deletions and class splits by bucket in $\Delta_d$.
        \For{each affected bucket $B_d$}
            \State $\mathcal H_d.\Call{Update}{\Delta_d}$ on its deletions and interval splits. \Comment{Algorithm~\ref{alg:decremental_paths}}
            \State Update the selected starts from the changes of the subset.
        \EndFor
        \State Update compressed paths, attachments, direct edges and terminal slots.
        \State \Return the child edits, with old lifts available until their deletions are processed.
    \EndProcedure
    \Procedure{Query}{$a\colon$ oriented edge of $J$} \Comment{Lemma~\ref{lem:terminal_query}}
        \State If $a$ is an attachment or has an empty lift, \Return the empty walk.
        \State If $a$ copies a parent edge, \Return that oriented edge.
        \State \Return the two forest endpoints and the orientation of the compressed path.
    \EndProcedure
\EndDataStructure
\end{algorithmic}
\end{algorithm}

\subsection{Initialization}

\begin{lemma}
\label{lem:terminal_init}
\textnormal{\textsc{Init}} gives the distance guarantee in Theorem~\ref{thm:dynamic_terminal_graph}.
\end{lemma}
\begin{proof}
Apply Lemmas~\ref{lem:linear_routing_map} and~\ref{lem:route_pairing} and stop the routes at marks as in Definitions~\ref{def:marks}--\ref{def:route_classes}. There are $(1+s/p)\ell^{O(1)}$ classes by reachability. In each bucket of Definition~\ref{def:class_graph} initialize Algorithm~\ref{alg:decremental_paths} before identifying physical labels. A pair $a$ has a connecting walk with at most $4\ell Z_r$ edges of budget at most $2b_a$ each.

Compress the selected pairs by Lemma~\ref{lem:compressed_forest}. On the path from Lemma~\ref{lem:terminal_distances} replace each class edge by its connecting walk and then by the selected traversals, omitting class loops. Each traversal costs at most its budget times $\ell^{O(1)}$, including the attachments. Thus the total loss is at most $F_*(1+8\ell Z_r)\ell^{O(1)}=Z_r^{O(1)}$. The reverse inequality follows by lifting the path to $G$.
\end{proof}

\subsection{Updates}

\begin{lemma}
\label{lem:terminal_update}
\textnormal{\textsc{Update}} preserves the distance bounds and satisfies the edit and work bounds in Theorem~\ref{thm:dynamic_terminal_graph}.
\end{lemma}
\begin{proof}
Original pairs disappear only when their underlying edges are deleted. Carry later insertions directly and remove them on deletion. By Lemmas~\ref{lem:class_updates} and~\ref{lem:pair_budgets_and_route_counts}, each initial bucket has $s\ell^{O(1)}$ pairs and undergoes $(1+s/p)\ell^{O(1)}$ splits and deletions. At a cut, the starts below its lower endpoint form an interval in the original order intersected with the current class. Thus every call to \textsc{Update} of Algorithm~\ref{alg:decremental_paths} satisfies its input requirements. There are $\ell^{O(1)}$ buckets, since the logarithm of the range of budgets is $O(L_1(1+\Lambda))$.

Only changes to the selected subset, cuts, terminal additions and changes of direct edges require edits in $J$. The auxiliary graphs $H_i,B_i$ of Definition~\ref{def:two_refinements} are local to a bucket. Changing a stored path while keeping the same selected set creates no new child edge. By Theorem~\ref{thm:decremental_paths} and Lemma~\ref{lem:compressed_forest}, their total, including the initial load, is $(s/p)Z_r^{O(1)}$. Choose $s_J$ by rounding up this bound, reserving fixed slots for all vertices that can appear and space for all live edges. Counting the construction, list operations, path reports and compression gives $sp^{O(1)}$ work. The proof of Lemma~\ref{lem:terminal_init} applies after each batch, with inserted edges represented exactly.
\end{proof}

\subsection{Queries}

\begin{lemma}
\label{lem:terminal_query}
The lift returned by \textnormal{\textsc{Query}} satisfies Part~(c) of Theorem~\ref{thm:dynamic_terminal_graph}.
\end{lemma}
\begin{proof}
Read the edge type and the endpoints from the representation in Lemma~\ref{lem:compressed_forest}. A path uses the stored orientation or its reverse. The description needs no expansion. The disjointness of the compressed forest segments and the occurrence bound of that lemma give the multiplicity bound.
\end{proof}

\subsection{Terminal distances under vertex splits}
\label{sec:terminal_distances}

\begin{definition}[Routes in a block]
\label{def:routes}
Fix the map of Lemma~\ref{lem:linear_routing_map} at the start of a block. At input $v$ each positive initial transfer specifies a route $i$ of weight $\mu_v(i)$ equal to the transfer fraction. The rest of the route follows the unique parents. In particular $\sum_i\mu_v(i)=1$.
Let $b_a$ and $C_3$ be defined in Lemma~\ref{lem:pair_budgets_and_route_counts} and define $F_*:=L_1^{C_3}$.
\end{definition}

\begin{lemma}[Pairing the routes of an edge]
\label{lem:route_pairing}
For every original edge $e=(v,x)$ of length $d$, one can assign nonnegative weights $\lambda_{ea}$ to pairs $a=(i,j)$ of routes from $v$ and $x$ so that
\begin{align*}
    \sum_j\lambda_{e,(i,j)}=\mu_v(i),\qquad
    \sum_i\lambda_{e,(i,j)}=\mu_x(j),\qquad
    \sum_a\lambda_{ea} b_a\le F_*d.
\end{align*}

Listing all positive pairs takes $sL_1^{O(1)}$ total work.
\end{lemma}
\begin{proof}
The map in Definition~\ref{def:routes} has at most $L_1^{O(1)}$ routes per input by Lemma~\ref{lem:pair_budgets_and_route_counts}.
For an edge $(v,x)$, consider the common rooted tree of positions in its component.
Attach a separate leaf to each possible starting position for each of the two inputs, with its starting weight as mass.
Give the leaves of $v$ positive sign and the leaves of $x$ negative sign.
At a position, pair opposite amounts by repeatedly subtracting the smaller absolute amount from both lists, recording the pair and the amount.
Pass only the unmatched masses up to its parent.
This processes the tree from its leaves toward its root, skipping positions not used by either input.
At the final root the unmatched total is zero.
Use the recorded amounts as $\lambda_{ea}$. Each leaf contributes its full mass, giving the prescribed row and column sums.
A pair is recorded exactly where its two routes first meet, since all previously unmatched leaves in one child have the same sign.
Thereafter both routes follow the unique parents.
For a loop, pair each route with itself and use its initial weight. The two routes meet at their input, so the budget is $d$.

For distinct inputs each initial transfer contributes its starting mass times its budget.
Let $w_\sigma(y)$ be the total weight of the routes from $y$ visiting position $\sigma$.
The unmatched mass sent to its parent is $|w_\sigma(v)-w_\sigma(x)|$, the absolute amount on that transfer for a unit demand from $v$ to $x$.
Thus the weighted sum of the transfer budgets up to the meeting equals the total charge in Lemma~\ref{lem:linear_routing_map}.
Adding the edge length gives
\begin{equation*}
    \sum_a\lambda_{ea}b_a\le d+Fd\le F_*d,
\end{equation*}
where the first step follows from adding the edge length $d$ to the weighted sum of the transfer budgets, which is at most $Fd$ by Lemma~\ref{lem:linear_routing_map}.
The second step follows from $1+F\le L_1^{C_3}=F_*$ by Lemma~\ref{lem:pair_budgets_and_route_counts} and Definition~\ref{def:routes}.

By the reachability bound in Lemma~\ref{lem:linear_routing_map}, the lists of leaves and their ancestors have $L_1^{O(1)}$ entries.
Each initial mass has $L_1^{O(1)}$ bits by the same lemma, so the product of the denominators has $L_1^{O(1)}$ bits.
All pairing operations use differences of sums of these masses.
Enumeration therefore takes $L_1^{O(1)}$ work per edge and $sL_1^{O(1)}$ work in total.
\end{proof}

We now mark the positions where an edit or a terminal can interrupt a route.

\begin{definition}[Marks]
\label{def:marks}
Mark the inputs of all terminals and both endpoints of each inserted or deleted edge.
For each transfer tree containing a deleted edge, mark its destination position.
Retain marks throughout the block and close them under reachability in the transfer graph.
\end{definition}

We next specify where a route stops when it encounters a mark or a deleted tree edge.

\begin{definition}[Stopping rule]
\label{def:stopping_rule}
A route of Definition~\ref{def:routes} stops at its first mark of Definition~\ref{def:marks} or just before its first deleted tree edge, whichever comes first.
If neither occurs, it reaches the final position.
\end{definition}

To maintain these stopping points, we first represent the common suffixes of routes by a forest.

\begin{definition}[Suffix forest]
\label{def:suffix_forest}
Make one node per position and full continuation.
Root a copy of each incoming transfer tree at its destination node.
Link each predecessor node to its starting vertex in that copy and all final nodes to one artificial root.
These links have length zero.
\end{definition}

We now use cuts in the forest to group routes according to the roots they reach.

\begin{definition}[Route classes]
\label{def:route_classes}
In Definition~\ref{def:suffix_forest}, cut the outgoing links at marks and all copies of deleted tree edges.
Group route incidences by the root of their remaining piece.
The artificial root gives one inactive class.
Each other root gives a distinct class labeled by its physical vertex.
\end{definition}

We next count the class splits caused by a single edit and bound the work of maintaining the lists throughout a block.

\begin{lemma}[Class updates]
\label{lem:class_updates}
Each edit or terminal addition causes $L_1^{O(1)}$ class splits or label changes.
In a block of size $s$ with $u$ edits and terminal additions, building and maintaining the lists takes $(s+u)L_1^{O(1)}$ work.
\end{lemma}
\begin{proof}
Each node of the suffix forest in Definition~\ref{def:suffix_forest} has a unique next step toward the artificial root, except for the root itself.
By Lemma~\ref{lem:routing_construction_cost}(b) and the construction in Lemma~\ref{lem:linear_routing_map}, each transfer tree has $L_1^{O(1)}$ copies, so the forest has size $sL_1^{O(1)}$.
Store each route incidence at its starting suffix node.
After the cuts of Definition~\ref{def:route_classes}, the root reached by an active route is its stopping vertex in Definition~\ref{def:stopping_rule}.

By Lemma~\ref{lem:linear_routing_map}, a physical edge occurs in at most $F=L_1^{O(1)}$ transfer trees.
After a transfer the remaining route is fixed by its destination, so each of these trees has a unique continuation.
Each new mark reaches at most $F$ later positions, each with $L_1^{O(1)}$ suffixes.
Thus each edit or terminal addition requires at most $L_1^{O(1)}$ cuts.
Each cut splits at most one class or changes its root, giving at most $L_1^{O(1)}$ class splits or label changes.
Within any original component containing a mark or tree cut, the final position is marked by Definition~\ref{def:marks}.
Thus the inactive class never occurs at just one end of a pair.

An Euler tour tree stores incidence counts and lists for the pieces.
For each bucket one may keep a separate copy of this index with only
the appropriate incidences counted. Compare classes by roots in this forest before identifying physical labels in the output graph.
On splitting an incidence class, move the smaller incidence list, retaining the data structure identifier
on the other side. Each incidence moves logarithmically many times. A balanced sequence
of the nonempty incidence lists in Euler order allows enumeration of
only the smaller list, even for a piece with many empty nodes.

Retain the list positions of deleted pairs as inactive entries. Thus the lists used for counting moves only split, and deleting a pair removes it from the current graph without changing the incidence order.
Update the label of a piece whenever its root changes, even if all its surviving incidences stay together.

All tests involving two routes are made after completing the marks, cuts and splits of the update.
With $O(\log N)$ time per cut and per moved incidence up to dictionary costs, construction and maintenance take $(s+u)L_1^{O(1)}$ work in total.
\end{proof}

We now turn each surviving route pair into an edge between its two current classes.

\begin{definition}[Class graph]
\label{def:class_graph}
For each pair $a$ of Lemma~\ref{lem:route_pairing} whose original edge survives, join its current classes by an edge of fixed length $b_a$.
A bucket contains all pairs with $D/2<b_a\le D$ for a fixed power of two $D$. Before identifying labels, order incidences at each initial class by the depth-first order of their starts in the suffix forest, breaking ties by identifier.
For distances only, form $G_Q$ by identifying equal physical labels, discarding inactive loops and adding all terminals and surviving inserted edges with their current lengths.
\end{definition}

\begin{lemma}[Class edge lifting]
\label{lem:class_lift}
Each class edge $a$ lifts to a current walk of length at most $b_a$.
\end{lemma}
\begin{proof}
Consider an oriented class edge of Definition~\ref{def:class_graph} before identifying labels.
When the two classes differ, the routes must stop at or before their meeting.
Indeed, if one route stops before the meeting, its stopping position or the destination of its interrupted transfer is marked.
By Definition~\ref{def:marks}, the meeting is then marked as well.
If neither route stops before the meeting, the common suffix gives the same class.
The first surviving prefix in reverse, the original edge and the second surviving prefix therefore connect the labels within budget $b_a$ by Lemma~\ref{lem:pair_budgets_and_route_counts}.
Use this walk even for distinct classes with equal labels.
For distances, a pair within one class uses the empty walk.
Reversing the orientation reverses the walk.

All executed prefixes are ancestor paths in the static suffix forest of Definition~\ref{def:suffix_forest} to current piece roots.
Omit the zero-length classification links from the physical walk.
Precompute length sums on ancestor segments of power-of-two edge counts.
Split each prefix into $O(\log N)$ such segments.
\end{proof}

We next use a shortest path to bound terminal distances in the class graph.

\begin{lemma}[Terminal distances]
\label{lem:terminal_distances}
For any terminals $x,y$ connected in $G$, the graph of Definition~\ref{def:class_graph} satisfies $\operatorname{dist}_{G_Q}(x,y)\le F_*\operatorname{dist}_G(x,y)$.
\end{lemma}
\begin{proof}
For $x=y$ both distances are zero. Otherwise fix a current shortest path from $x$ to $y$.
Every original component along this path contains a terminal or an endpoint of an inserted edge.
By Definition~\ref{def:marks}, each such component has a marked final position, so all routes along the path are active.
For each vertex $v$, sum the route weights of Definition~\ref{def:routes} by the physical label of the stopped class. Denote the resulting mass vector of total one by $m_v$.
For every surviving original edge of length $d$, Lemma~\ref{lem:route_pairing} assigns $\lambda_{ea}$ units to each corresponding class edge. This transports the masses from the tail to the head in $G_Q$ at cost at most $F_*d$.
The terminals and both endpoints of each new edge are marked inputs, so all their mass stays at the corresponding vertex.
Transport across a new edge of length $d$ costs $d\le F_*d$.

Summing the transports cancels the mass vector $m_v$ at every interior vertex and gives a unit signed routing from $x$ to $y$ of cost at most $F_*\operatorname{dist}_G(x,y)$.
Decomposing it into paths and cycles gives $\operatorname{dist}_{G_Q}(x,y)\le F_*\operatorname{dist}_G(x,y)$, where $F_*=N^{o(1)}$ by Definition~\ref{def:routes}.
\end{proof}

\subsection{Compressing the selected routes}

\begin{lemma}[Compressed forest]
\label{lem:compressed_forest}
Fix a suffix forest at a depth $i<\overline d$. Given a subset of the surviving pairs, one can represent their traversals using a number of child vertices and edges linear in the number of selected pairs, terminals and live direct insertions. The length of each represented traversal is at most $b_a\ell^{O(1)}$. The lift of each child edge has the properties of Theorem~\ref{thm:dynamic_terminal_graph}(c). If the parent has signed costs, every traversal preserves its signed cost. Each cut, insertion or removal of a selected pair, terminal addition or direct edge edit changes only $O(1)$ child edges and takes $\ell^{O(1)}$ work after preprocessing the forest.
\end{lemma}
\begin{proof}
Use the original orientation of each copied edge. Give an edge with an empty lift cost zero. Carry each direct insertion with its own endpoints and length. For a pair use the first stopped prefix in reverse, its edge forward and the second stopped prefix forward.

Use a single copy of the suffix forest for all selected pairs, omitting the artificial links from final positions. In each remaining piece with selected incidences keep its root, the starts of their routes and the branching vertices of the union of the paths from these starts to the root. Keep a single edge for each maximal path between successive kept vertices, with length equal to the sum of physical lengths on that path and cost equal to its signed sum of physical costs. If this sum of lengths is zero, use length $R_0$ and cost zero.
Use separate vertices for these kept nodes, mapped to their physical locations. Attach an active root to its physical label by an edge of length $R_0$ and cost zero. Include all terminals.
For each selected pair insert its original edge between the two route starts with its original length and cost. These edges, the compressed paths and the attachments have the claimed lifts. Each forest occurrence belongs to at most one compressed path, and the number of occurrences and of pairs per physical edge is polynomial in $\log N$ by Lemmas~\ref{lem:linear_routing_map} and~\ref{lem:pair_budgets_and_route_counts}.

A selected pair between distinct classes uses the two paths to the roots, its original edge and the attachments. For a pair in one class, let $z$ be the lowest common ancestor of the two starts in the suffix forest. It is a start or a branching vertex, so we keep it. The two paths may merge within a transfer tree before reaching their first common position. Cancel the common path from $z$ to the root. Its two traversals have opposite signs, so this preserves the signed cost and does not increase the length.
An inactive loop uses only the tree of its original component and needs no artificial link. Its traversal is a circulation.
The true length before adding positive lengths to empty paths is at most $b_a$. Apart from at most two attachments, each empty path uses at least one zero link and a route has only $\log^{O(1)}N$ such links, one per transfer up to a constant factor. Since $b_a\ge R_0$, the length increases by at most a polylogarithmic factor. Each compressed edge satisfies the next depth bounds of Lemma~\ref{lem:length_grid} since there are at most $s\log^{O(1)}N$ physical occurrences in the forest.

The number of kept nodes is linear in the number of selected incidences. Adding one start joins its path to the previous union at one point, subdividing at most one compressed edge. Removing it reverses this operation.
A forest cut separates a descendant subtree. If the cut meets the union, the lower piece acquires a root and the upper piece loses one branch, suppressing at most one branching vertex. Remove root attachments of empty pieces and add the new ones when necessary.
A change of label affects only the attachment. Thus even a split moving many selected incidences requires only constantly many graph edits per forest cut in addition to changes of the selected subset.
One implementation stores the starts in depth-first order in each piece. A cut extracts an interval. The deepest common ancestor of a new start with the old starts is attained by its predecessor or successor, since descendants form intervals. Every branching node is the lowest common ancestor of two consecutive starts.
Keep the roots separately and maintain multiplicities. Changes of intervals affect only their boundary pairs. For a kept node its nearest proper kept ancestor is found by searching for the last preceding kept subtree containing it, storing maximum subtree endpoints in a balanced tree. Static ancestor tables give the path sums.
Charge preprocessing of the ancestor tables and the order to the $s\ell^{O(1)}$ construction work. Each changed segment is reported as a deletion and an insertion when its endpoints, lift, cost or length change. An unchanged compressed segment retains its lift, even if another segment of the same route changes. These operations give the stated work bound.
\end{proof}

\subsection{Total work over the recursive blocks}

\begin{definition}[Child updates]
\label{def:child_updates}
Let $p<s\le N$ with $p$ as in Definition~\ref{def:path_and_flow_parameters}. A block allows at most $\lceil s/p\rceil$ graph edits and any number of point changes of demands. For routing use two copies of the transfer trees of Lemma~\ref{lem:linear_routing_map}.
In the first copy, mark the endpoints of edited edges and the destinations of cut trees and close the marks under reachability. In the second copy, expose the physical vertices of marked positions and the cut endpoints as terminals. Send the edits of the terminal graph and changes in the amounts stopped at the terminals to the child.

At the start of a block reserve isolated vertex slots in the child. Assign each vertex of $J$ a distinct slot when it first appears and retain the assignment until the block ends.
\end{definition}

\begin{lemma}[Total maintenance work]
\label{lem:total_work}
Use $p,r,Z_r$ from Definition~\ref{def:path_and_flow_parameters}. Consider a hierarchy rooted at size $s\le N$. At size $x>p$ start a new block after $\lceil x/p\rceil$ graph edits. Suppose a block with $e$ edits, including point changes, uses $(x+e)p^{O(1)}$ local work and has one child of size at most $Wx/p$ with at most $W(x/p+1+e)$ edits, where $W=Z_r^{O(1)}$. At $x\le p$ allow $x\ell^{O(1)}$ work to build the base and per edit. Then initialization and $v$ edits together take $(s+pv)p^{O(1)}$ work. Each query following a single chain with $\ell^{O(1)}$ work per nonbase level and $p\ell^{O(1)}$ at the base takes $p\ell^{O(1)}$ work.
\end{lemma}
\begin{proof}
Choose a common size factor $W$ for the whole hierarchy, allowing space for all vertex slots of a block and for its live edges. Since $W=Z_r^{O(1)}=p^{o(1)}\le\sqrt p$ for large $N$, after $r$ reductions the size is at most $N/p^{r/2}\le p$.

At size $x>p$, an instance with $v_x$ edits has at most $1+pv_x/x$ blocks since each completed block contains $\lceil x/p\rceil$ graph edits. Summing the child sizes and edits over these blocks gives at most
\begin{equation*}
    W\big((1+pv_x/x)(2x/p+1)+v_x\big)\le 4W(x/p+v_x),
\end{equation*}
where we use $2x/p+1\le 3x/p$ and count each edit in just one block. The local work is at most $(x+pv_x)p^{O(1)}$. For a base instance $x(1+v_x)\le x+pv_x$.

For a level $i$ let $S_i,V_i$ be its sums of initial sizes and edit counts. Then
\begin{equation*}
 S_{i+1}+pV_{i+1}\le C W(S_i+pV_i)
\end{equation*}
for an absolute constant $C$. Indeed the child size and edit bounds sum to at most $O(W)(x/p+v_x)$ per instance. Multiplying by $p$ and summing over the level gives the inequality. Thus the work over all levels is at most
\begin{equation*}
    p^{O(1)}\sum_{i=0}^r(S_i+pV_i)
    \le (s+pv)(1+r)(CW)^r p^{O(1)}
    =(s+pv)p^{O(1)},
\end{equation*}
where the first step follows by iterating the inequality and the last step follows from $(CW)^r=\ell^{O(r_0^2)}=p^{O(1)}$ in Definition~\ref{def:path_and_flow_parameters}. The factor $p^{O(1)}$ for constructing the covers is paid locally at each instance.
Counting the work at most once per level gives the query bound.
\end{proof}

\section{Dynamic circulation data structure}
\label{sec:dynamic_circulation}

\subsection{Main result}

\begin{theorem}[DynamicCirculation]
\label{thm:dynamic_circulation}
There is a deterministic data structure for circulation queries (\textnormal{\textsc{DynamicCirculation}} in Algorithm~\ref{alg:dynamic_circulation}) that uses $sp^{O(1)}$ space and maintains a graph $G=(V,E)$ of size $|V|+|E|\le s$ with edge lengths $l$, signed costs $g\in\R^E$ and a threshold $t>0$.
Each stored real number or index counts as one unit of space.
Here $N$ is sufficiently large, $\ell,p,r,Z_r$ are as in Definition~\ref{def:path_and_flow_parameters} and $\mathcal G_i:=[R_0,U_i]\cap R_0\mathbb Z$ is the length grid at depth $i$ in Lemma~\ref{lem:length_grid}.
There is a power of two $P_1=Z_r^{O(1)}$ common to this structure and the one in Theorem~\ref{thm:dynamic_routing}.
The data structure supports the following procedures.
\begin{enumerate}[label=(\alph*)]
    \item \textnormal{\textsc{Init}}$(G,l\in\mathcal G_i^E,g\in\R^E,N\in\mathbb N_{\ge2},s\in\{1,\ldots,N\},i\in\{0,\ldots,r\},t\in\R_{>0})$.
    This procedure takes as inputs a graph $G$, its lengths and costs, the parameters $N,s,i$ and the threshold $t$.
    It initializes the structure at depth $i$ and stores $t$.
    The initial call has $i=0$, and each recursive call increases the depth by one.
    \item \textnormal{\textsc{Update}}$(\Delta\colon\text{batch of edge insertions and deletions})$.
    This procedure applies $\Delta$ to $G$.
    Changing the length, cost or endpoints of an edge deletes the old edge and inserts its replacement.
    Initialization and $v$ edits take $(s+pv)p^{O(1)}$ work in total.
    \item \textnormal{\textsc{Query}}$()$.
    This procedure takes $p\ell^{O(1)}$ work.
    It certifies $|g^\top h|\le tL(h)$ for every circulation $h\in\R^E$ or returns a circulation $f\in\R^E$ and a bound $D>0$ satisfying
    \begin{equation*}
        L(f)\le D,\qquad g^\top f\le -tD/K,\qquad K:=P_1^{r+1}.
    \end{equation*}
\end{enumerate}
The procedure represents $f$ by a base vector and its sequence of linear lifts.
Section~\ref{sec:restriction_work} accounts separately for the work of applying $f$.
\end{theorem}
\begin{proof}
Lemmas~\ref{lem:circulation_init} and~\ref{lem:circulation_update} verify the construction and its work. Lemma~\ref{lem:circulation_query} proves the two possible answers.
At size $x>p$, the current block uses $xp^{O(1)}$ local space by Lemma~\ref{lem:circulation_update}. We reuse this space after flushing the old lifts. The base uses $x\ell^{O(1)}$ space by Lemma~\ref{lem:static_directions}. By the proof of Lemma~\ref{lem:circulation_update}, the single child has size at most $Wx/p$ with $W=Z_r^{O(1)}=o(p)$. Summing over the chain gives $sp^{O(1)}$ space.
\end{proof}

\begin{algorithm}[!ht]
\caption{\textsc{DynamicCirculation} data structure}
\label{alg:dynamic_circulation}
\algtext*{EndMembers}
\algtext*{EndFor}
\algtext*{EndProcedure}
\algtext*{EndIf}
\begin{algorithmic}[1]
\DataStructure{DynamicCirculation} \Comment{Theorem~\ref{thm:dynamic_circulation}}
    \Members
        \State $G=(V,E)$, $|V|+|E|\le s$, $N\in\mathbb N_{\ge2}$, $s\in\{1,\ldots,N\}$ \Comment{Graph and size bounds}
        \State $i\in\{0,\ldots,r\}$, $u\in\{0,\ldots,\lceil s/p\rceil\}$, $p,P_1\in\{2^j:j\in\mathbb Z_{>0}\}$ \Comment{Depth, edits and factors}
        \State $l\in([R_0,U_i]\cap R_0\mathbb Z)^E$, $g\in\R^E$, $t\in\R_{>0}$ \Comment{Lengths, costs and threshold}
        \State Suffix forest, classes and pairs $a$ with fixed costs $c_a\in\R$
        \State \textsc{DecrementalPaths} $\mathcal H_d$ for each initial bucket $B_d$ \Comment{Algorithm~\ref{alg:decremental_paths}}
        \State Differences $d_a\in\R$ ordered by $|d_a|$ and a correction walk per bucket
        \State $J=(V_J,E_J)$, $\mathcal L:\R^{E_J}\to\R^E$ and edits $\Delta_J$ if $s>p$
        \State \textsc{DynamicCirculation} $\mathcal C_1$ if $s>p$ \Comment{Algorithm~\ref{alg:dynamic_circulation}}
    \EndMembers
    \Procedure{Init}{$G,\,l\in([R_0,U_i]\cap R_0\mathbb Z)^E,\,g\in\R^E,\,N,\,s,\,i,\,t>0$} \Comment{Lemma~\ref{lem:circulation_init}}
        \State Store the inputs and set $u\gets0$. If $s\le p$, build the static map and \Return.
        \State Build the suffix forest and compute the route pairs, fixed costs and buckets.
        \For{each bucket $B_d$}
            \State $\mathcal H_d.\Call{Init}{B_d,N,s}$ \Comment{Algorithm~\ref{alg:decremental_paths}}
            \State \Call{Correct}{$d,E(B_d)$}
        \EndFor
        \State Build $J,l_J,g_J,\mathcal L$ from the retained pairs. Set the child budget $s_J\in\{1,\ldots,N\}$.
        \State $\mathcal C_1.\Call{Init}{J,l_J,g_J,N,s_J,i+1,t/P_1}$ \Comment{Algorithm~\ref{alg:dynamic_circulation}}
    \EndProcedure
    \Procedure{Update}{$\Delta\colon$ batch of edge insertions and deletions} \Comment{Lemma~\ref{lem:circulation_update}}
        \For{each subbatch ending at a block boundary or the end of $\Delta$}
            \State Apply the edits to $G,l,g$. Add their count to $u$.
            \If{$s\le p$ or $u=\lceil s/p\rceil$}
                \State Flush the old representation.
                \State \Call{Init}{$G,l,g,N,s,i,t$} \Comment{Algorithm~\ref{alg:dynamic_circulation}}
            \Else
                \State Close marks, cut the forest, list edits $\Delta_d$ and remove deleted pairs.
                \For{each affected bucket $B_d$}
                    \State $\mathcal H_d.\Call{Update}{\Delta_d}$ \Comment{Algorithm~\ref{alg:decremental_paths}}
                    \State \Call{Correct}{$d$, pairs with changed walks}
                \EndFor
                \State Update $J,l_J,g_J$ and $\mathcal L$. Include direct edges and lift changes in $\Delta_J$.
                \State $\mathcal C_1.\Call{Update}{\Delta_J}$ with all child edits. \Comment{Algorithm~\ref{alg:dynamic_circulation}}
            \EndIf
        \EndFor
    \EndProcedure
    \Procedure{Correct}{$d\in\{2^j:j\in\mathbb Z\},\,I\subseteq E(B_d)$} \Comment{Lemma~\ref{lem:bucket_cost_correction}}
        \For{each live $a\in I$}
            \State $P_a\gets\mathcal H_d.\Call{Query}{a}$ \Comment{Algorithm~\ref{alg:decremental_paths}}
            \State $d_a\gets c_a-c(P_a)$
        \EndFor
        \State Keep the selected pairs. If some $d_a\ne0$, keep a correction walk maximizing $|d_a|$.
    \EndProcedure
    \Procedure{Query}{}() \Comment{Lemma~\ref{lem:circulation_query}}
        \State If $s\le p$, \Return the cost test of Lemma~\ref{lem:static_directions} at $t$.
        \State $X\gets\mathcal C_1.\Call{Query}{}()$ \Comment{Algorithm~\ref{alg:dynamic_circulation}}
        \State If $X$ is a certificate, \Return the parent certificate.
        \State Write $X=(f_1,D_1)\in\R^{E_J}\times\R_{>0}$. \Return $(\mathcal L f_1,D_1)$.
    \EndProcedure
\EndDataStructure
\end{algorithmic}
\end{algorithm}

\subsection{Initialization}

\begin{lemma}
\label{lem:circulation_init}
At a nonbase instance, \textnormal{\textsc{Init}} constructs a child graph with the following properties. Every circulation $h$ projects to a child circulation $h_J$ with
\begin{equation*}
    g_J^\top h_J=g^\top h,\qquad L_J(h_J)\le P_1L(h).
\end{equation*}
Lifting a child circulation preserves cost and does not increase length.
\end{lemma}
\begin{proof}
Use the class construction of Section~\ref{sec:terminal_distances}. This instance needs no external terminals. Mark edited endpoints and affected destinations as in Definition~\ref{def:marks}. Keep inserted edges with their own costs and lengths as in Definition~\ref{def:projection_map}. Give each bucket its own instance of Algorithm~\ref{alg:decremental_paths}. By Theorem~\ref{thm:decremental_paths}, its connecting walks use at most $D_{\rm path}=4\ell Z_r$ edges. Use the correction of Lemma~\ref{lem:bucket_cost_correction} before identifying equal labels. For a pair of budget $b_a$ the connecting walk has length at most $2D_{\rm path}b_a$. The additional walk has length at most $2(1+D_{\rm path})b_a$ and is scaled by a coefficient of absolute value at most one.

Retain all selected pairs and all edges of the additional walks. In the compressed representation of Lemma~\ref{lem:compressed_forest}, assign each edge its signed lift cost. An active pair joins the two physical labels. A pair in one class gives a circulation, even in a component with no terminal. Applying Lemmas~\ref{lem:pair_traversals} and~\ref{lem:class_projection} gives the two displayed assertions with factor at most $F_*(4D_{\rm path}+2)\ell^{O(1)}$. Orient every segment consistently with its lift. Summing lifted divergences then proves the converse, including loops.

Fix $P_1$ by rounding up a common bound for this factor, the distance loss of Theorem~\ref{thm:dynamic_terminal_graph}, $F_*$, $F$ and two to the next power of two. The uniform bounds in Lemma~\ref{lem:pair_budgets_and_route_counts} give $P_1=Z_r^{O(1)}$.
\end{proof}

\subsection{Updates}

\begin{lemma}
\label{lem:circulation_update}
\textnormal{\textsc{Update}} preserves the guarantees of Lemma~\ref{lem:circulation_init}. Initialization and $v$ edits take $(s+pv)p^{O(1)}$ work.
\end{lemma}
\begin{proof}
After a split the suffix costs telescope along every connecting walk. Thus \textsc{Correct} need only recompute differences for the changed walks, remove deleted pairs and update the maximum, including when the former maximizer disappears. No surviving pair changes its fixed cost. An edge with a new cost enters as a direct insertion. The proof of Lemma~\ref{lem:circulation_init} now applies to the new graph.

For a block of size $s>p$, Lemma~\ref{lem:class_updates} bounds the number of splits by $(s/p)\ell^{O(1)}$. By Lemma~\ref{lem:pair_budgets_and_route_counts} each deleted edge removes at most $\ell^{O(1)}$ pairs, giving the same bound on pair deletions. Theorem~\ref{thm:decremental_paths} bounds the total selections and removals by $(s/p)Z_r^{O(1)}$. Recompute the retained correction walk only once per affected bucket after the subbatch. This changes $O(1+\ell Z_r)$ retained edges per bucket per graph edit, apart from changes to the selected set. The dictionary work is bounded by the total size of the reports times $\ell^{O(1)}$, including the initial lists. Maintain the union of retained edges by reference counts. Store a pair only once in the compressed forest regardless of the number of paths using it. Thus the occurrence bound in Lemma~\ref{lem:compressed_forest} remains $\ell^{O(1)}$.

By Lemma~\ref{lem:compressed_forest}, the initial size, vertex slots and graph edits of the child total at most $(s/p)Z_r^{O(1)}$. Choose its fixed budget $s_J$ by rounding up this bound, enlarging $W$ in Lemma~\ref{lem:total_work} to cover rounding. Report a deletion and an insertion also for a change of lift alone. Keep the old lift until its pending values have been passed. At a block boundary dispose of the old hierarchy and build on the new graph. The local work per block is $sp^{O(1)}$. At the base rebuild by Lemma~\ref{lem:linear_routing_map}. Lemma~\ref{lem:total_work} gives the total, with the separate accounting for passing updates in Section~\ref{sec:restriction_work}.
\end{proof}

\subsection{Queries}

\begin{lemma}
\label{lem:circulation_query}
At depth $i$, \textnormal{\textsc{Query}} satisfies Theorem~\ref{thm:dynamic_circulation}(c) for the local threshold with loss $P_1^{r-i+1}$.
\end{lemma}
\begin{proof}
At the base use the cost test of Lemma~\ref{lem:static_directions}, whose loss is $F_*\le P_1$. Otherwise query the child at threshold $t/P_1$. A certificate gives, for each parent circulation $h$,
\begin{equation*}
    |g^\top h|=|g_J^\top h_J|\le (t/P_1)L_J(h_J)\le tL(h)
\end{equation*}
by Lemma~\ref{lem:circulation_init}. A child direction with mass $D_1$ lifts with the same mass and cost at most $-(t/P_1)D_1/P_1^{r-i}$. Thus induction on the remaining depth gives the claimed loss. The query follows one chain, returning a reference to the lift at each nonbase instance. The work bound follows from Lemmas~\ref{lem:static_directions} and~\ref{lem:total_work}.
\end{proof}

\subsection{Fixed costs and the projection map}

To account for changes in stopping points, we first separate the fixed cost of a route pair from its suffix costs.

\begin{definition}[Fixed costs]
\label{def:fixed_costs}
For a surviving pair $a$ of $e=(v,w)$, let $T_v^{\rm full},T_w^{\rm full}$ be the original full route costs and set $c_a:=g_e-T_v^{\rm full}+T_w^{\rm full}$.
Let $S_P$ be the original suffix cost from the root of class $P$, zero at the artificial root.
Reverse traversals negate costs.
\end{definition}

We next show how to recover the current traversal cost of a pair from its fixed cost and two suffix costs.

\begin{lemma}[Pair traversals]
\label{lem:pair_traversals}
Each pair $a$ from $P$ to $Q$ in Definition~\ref{def:fixed_costs} has a traversal vector $T_a$ of length at most $b_a$ with $g^\top T_a=c_a+S_P-S_Q$. Its divergence is zero for a loop and otherwise equals the divergence of the edge between the two physical labels.
\end{lemma}
\begin{proof}
Let $a$ arise from $e=(v,w)$ with classes $P,Q$.
The suffix in Definition~\ref{def:fixed_costs} is unique by Lemma~\ref{lem:class_updates}, even if it now uses missing edges.
The artificial links have zero cost.
Take the first stopped prefix in reverse, $e$ forward and the second stopped prefix forward.
If the routes meet before either stops, cancel the common portion from that meeting to the stop.
Let $T_a$ be the signed traversal vector of the resulting list.
Canceling opposite traversals preserves cost.
We have
\begin{align*}
    g^\top T_a
    =-(T_v^{\rm full}-S_P)+g_e+(T_w^{\rm full}-S_Q)
    =c_a+S_P-S_Q,
\end{align*}
where the first step follows from subtracting each unused suffix cost from its full route cost. Reversing the prefix from $v$ negates its cost, while $e$ and the prefix from $w$ are traversed forward.
The second step follows from collecting $g_e-T_v^{\rm full}+T_w^{\rm full}=c_a$, leaving $S_P-S_Q$.
These are potentials on classes before identification. Classes with a common physical label need not have the same potential.

When the common portion is canceled, the remaining list is a closed walk based at the meeting vertex.
It can be far from the label of the class but has zero divergence, as required also for an inactive loop.
Otherwise both prefixes end by the first meeting by the marking argument of Lemma~\ref{lem:class_lift}. The two stopped prefixes and $e$ then give the divergence of the two physical labels.
In either case only surviving edges are used, and the sum of their lengths with multiplicity is at most $b_a$.
Ancestor tables in the suffix forest give signed cost and length sums for both prefixes.
Split each prefix into at most $O(\log N)$ ancestor segments of power-of-two edge counts.
We store the first meeting for each listed pair at initialization.
\end{proof}

\begin{definition}[Projection map]
\label{def:projection_map}
In Definition~\ref{def:class_graph}, identify equal physical labels, retaining all loops, including those at the artificial class.
Set $Z_{ae}:=\lambda_{ea}$ for each pair $a$ of $e$ in Lemma~\ref{lem:route_pairing}, with zero entries for other pairs.
Use the identity on inserted edges with their own costs and lengths.
Set $g_{{\rm act},a}:=g^\top T_a$ using Lemma~\ref{lem:pair_traversals}.
\end{definition}

We next bound the increase in length and show that the projection preserves circulations and their costs.

\begin{lemma}[Class projection]
\label{lem:class_projection}
For every circulation $f$, $Zf$ in Definition~\ref{def:projection_map} is a circulation with $g_{\rm act}^\top Zf=g^\top f$ and $\sum_a b_a|(Zf)_a|\le F_*L(f)$.
\end{lemma}
\begin{proof}
For each vertex $v$, form column $v$ of $M$ by adding $\mu_v(i)$ to the row of the stopped label of route $i$, treating the artificial class as one additional label. Define
\begin{equation*}
    \alpha_v:=\sum_i\mu_v(i)\,g^\top T_{vi},
\end{equation*}
where $T_{vi}$ is the stopped prefix of route $i$ from $v$ before any cancellation. Both $M_{\cdot v}$ and $\alpha_v$ depend only on the input and its stopped routes.
For an inserted edge use its own traversal vector. A cost change deletes the old edge and inserts the new one.
Let $B_{\rm lab}$ be the incidence matrix after physical identification.
For a direct edge the inputs are marked, so each endpoint keeps its full mass and its prefix cost is zero.
We have
\begin{align*}
    B_{\rm lab} Z=MB,
\end{align*}
where the equality follows by comparing the columns indexed by $e=(v,w)$. On the left, the row and column sums of Lemma~\ref{lem:route_pairing} give the two mass vectors $M_{\cdot v}$ and $M_{\cdot w}$, so the divergence is $M_{\cdot v}-M_{\cdot w}$.
On the right, the incidence convention gives the same difference, which vanishes for a loop.
In particular $B_{\rm lab}Zf=0$ for every circulation $f$.

We have
\begin{equation*}
    (g_{\rm act}^\top Z)_e=g_e-\alpha_v+\alpha_w=(g^\top-\alpha^\top B)_e,
\end{equation*}
where the first step follows from summing the prefix costs with weights $\lambda_{ea}$. By the row and column identities the two contributions are $-\alpha_v$ and $\alpha_w$, respectively, and the central edge contributes $g_e$.
The second step follows from $(\alpha^\top B)_e=\alpha_v-\alpha_w$ by the incidence convention in Section~\ref{sec:preliminaries}.
Multiplying by $f$ gives $g_{\rm act}^\top Zf=g^\top f$ since $Bf=0$.

Let $F_*$ be defined in Definition~\ref{def:routes}. Lemma~\ref{lem:route_pairing} bounds the weighted sum of the budget ratios by $F_*$.
We have
\begin{equation*}
    \sum_a b_a |(Zf)_a|
    \le \sum_e |f_e|\sum_a b_a Z_{ae}
    \le F_*\sum_e l_e|f_e|=F_* L(f),
\end{equation*}
where the first step follows from expanding $(Zf)_a$, applying the triangle inequality with $Z_{ae}\ge0$ and interchanging the sums.
The second step follows from $\sum_a b_aZ_{ae}\le F_*l_e$ for each $e$, by Lemma~\ref{lem:route_pairing} for an original edge and by $b_a=l_e$ and $F_*\ge1$ for a direct edge.
The last step follows from the definition of $L(f)$.
\end{proof}

\subsection{Preserving costs on a sparse graph}

\begin{lemma}[Preserving the costs in a bucket]
\label{lem:bucket_cost_correction}
In a bucket of Definition~\ref{def:class_graph}, before identifying physical labels, suppose each pair $a$ has a walk of at most $h$ selected edges joining its endpoints. At each completed batch one additional closed walk of at most $1+h$ edges suffices to represent each $a$ by a signed flow on the selected edges and the edges of this walk, with the same divergence and cost and length at most $(4h+2)b_a$.
\end{lemma}
\begin{proof}
Write $P_a$ for the oriented walk of $a$ and $c(P_a)$ for its signed sum of fixed costs from Definition~\ref{def:fixed_costs}. Define $d_a:=c_a-c(P_a)$.
All class offsets telescope, so $d_a$ is also the difference of the actual costs.
In a nonempty bucket choose $a_*$ maximizing $|d_a|$, breaking ties by identifier. If $d_{a_*}=0$, use $P_a$ for every pair. Otherwise use
\begin{equation*}
    P_a+\frac{d_a}{d_{a_*}}(a_*-P_{a_*}),
\end{equation*}
where each walk denotes its signed traversal vector.
The added vector is a circulation of cost $d_a$. Its coefficient has absolute value at most one, and any two budgets in the bucket differ by at most a factor of two. This proves the length and cost bounds, including for loops.
The coefficients are needed only for the proof.

Keep the absolute differences in an ordered dictionary. Only a deletion or a change of the oriented walk can change a stored difference. Reading the new lists and updating the dictionary takes $\ell^{O(1)}$ work per listed edge and per changed walk, regardless of changes of the offsets. Choose the additional walk only after completing the batch. Replacing it changes at most $2(1+h)$ retained edges per affected bucket. The walk for $a$ costs at most $2hb_a$ in length, and the correction adds at most $2(1+h)b_a$.
\end{proof}

\section{Dynamic routing data structure}
\label{sec:dynamic_routing}

\subsection{Main result}

\begin{theorem}[DynamicRouting]
\label{thm:dynamic_routing}
There is a deterministic data structure for routing queries (\textnormal{\textsc{DynamicRouting}} in Algorithm~\ref{alg:dynamic_routing}) that uses $sp^{O(1)}$ space and maintains a graph $G=(V,E)$ of size $|V|+|E|\le s$ with edge lengths $l$ and a demand vector $b\in\R^V$.
Each stored real number or index counts as one unit of space.
Here $N$ is sufficiently large, $\ell,p,r$ are as in Definition~\ref{def:path_and_flow_parameters} and $\mathcal G_i:=[R_0,U_i]\cap R_0\mathbb Z$ is the length grid at depth $i$ in Lemma~\ref{lem:length_grid}.
Let $P_1$ be the common power of two in Lemma~\ref{lem:circulation_init}.
The data structure supports the following procedures.
\begin{enumerate}[label=(\alph*)]
    \item \textnormal{\textsc{Init}}$(G,l\in\mathcal G_i^E,b\in\R^V,N\in\mathbb N_{\ge2},s\in\{1,\ldots,N\},i\in\{0,\ldots,r\})$.
    This procedure takes as inputs a graph $G$, its lengths $l$, the demands $b$ and the parameters $N,s,i$.
    It constructs the local transfers and initializes the terminal graph and child routing at each nonbase level.
    The initial call has $i=0$, and each recursive call increases the depth by one.
    \item \textnormal{\textsc{Update}}$(\Delta\colon\text{batch of edge edits and point changes to }b)$.
    Apply the edge edits and the changes to entries of $b$ in the order specified by $\Delta$.
    A replacement counts as a deletion and an insertion.
    Initialization and $v$ edits take $(s+pv)p^{O(1)}$ work in total.
    \item \textnormal{\textsc{Query}}$()$.
    This procedure takes $p\ell^{O(1)}$ work and returns a signed routing $f\in\R^E$ and a charge $D\in\R_{\ge0}$ satisfying
    \begin{equation*}
        Bf=b,\qquad L(f)\le D\le (A/8)\min_{Bx=b} L(x),
        \qquad A:=8(4P_1^2)^{r+1}.
    \end{equation*}
    For $b=0$ it returns $(0,0)$.
\end{enumerate}
The demands need only be balanced on each connected component at query time.
The procedure represents $f$ by the local partial routings, the base routing and the lifts between consecutive levels.
\end{theorem}
\begin{proof}
Lemmas~\ref{lem:routing_init}, \ref{lem:routing_update} and~\ref{lem:routing_query} establish Parts~(a), (b) and (c), respectively.
At size $x>p$, the terminal graph and local transfers use $xp^{O(1)}$ space by Theorem~\ref{thm:dynamic_terminal_graph} and Lemma~\ref{lem:credit_updates}. The base uses $x\ell^{O(1)}$ space by Lemma~\ref{lem:static_directions}. Point changes overwrite the stored amounts, and we keep only the last credit for each changed slot in a subbatch. Reusing storage at rebuilds and summing over the same decreasing child sizes as in Theorem~\ref{thm:dynamic_circulation} gives $sp^{O(1)}$ space.
\end{proof}

\begin{algorithm}[!ht]
\caption{\textsc{DynamicRouting} data structure}
\label{alg:dynamic_routing}
\algtext*{EndMembers}
\algtext*{EndFor}
\algtext*{EndProcedure}
\algtext*{EndIf}
\begin{algorithmic}[1]
\DataStructure{DynamicRouting} \Comment{Theorem~\ref{thm:dynamic_routing}}
    \Members
        \State $G=(V,E)$, $|V|+|E|\le s$, $N\in\mathbb N_{\ge2}$, $s\in\{1,\ldots,N\}$ \Comment{Graph and size bounds}
        \State $i\in\{0,\ldots,r\}$, $p=2^{\lceil\ell/r_0\rceil}$, $u\in\{0,\ldots,\lceil s/p\rceil\}$ \Comment{Depth, factor and graph edits}
        \State $l\in([R_0,U_i]\cap R_0\mathbb Z)^E$, $b,\widehat b\in\R^V$ \Comment{Lengths, demands and terminal credits}
        \State $q\in\R^E$, $D_0\in\R_{\ge0}$ \Comment{Partial routing and local charge}
        \State Transfer trees, marks, cuts and a list of changed credits
        \State $J=(V_J,E_J)$, $Q\subseteq V\cap V_J$, $\phi:V_J\to V$, $\phi|_Q=\mathrm{id}_Q$ if $s>p$
        \State \textsc{DynamicTerminalGraph} $\mathcal T$ if $s>p$ \Comment{Algorithm~\ref{alg:dynamic_terminal_graph}}
        \State \textsc{DynamicRouting} $\mathcal D_1$ if $s>p$ \Comment{Algorithm~\ref{alg:dynamic_routing}}
    \EndMembers
    \Procedure{Init}{$G,\,l\in([R_0,U_i]\cap R_0\mathbb Z)^E,\,b\in\R^V,\,N,\,s,\,i$} \Comment{Lemma~\ref{lem:routing_init}}
        \State Store the inputs. Set $u\gets0$, $Q\gets\emptyset$, $\widehat b\gets0$ and clear all marks and cuts.
        \State Build the transfer map. Compute its signed amounts and $D_0$ in layer order.
        \If{$s>p$}
            \State $(J,l_J,s_J,\phi)\gets\mathcal T.\Call{Init}{G,l,Q,N,s,i}$ \Comment{Algorithm~\ref{alg:dynamic_terminal_graph}}
            \State $\mathcal D_1.\Call{Init}{J,l_J,0\in\R^{V_J},N,s_J,i+1}$ \Comment{Algorithm~\ref{alg:dynamic_routing}}
        \EndIf
    \EndProcedure
    \Procedure{Update}{$\Delta\colon$ batch of edge edits and point demand changes} \Comment{Lemma~\ref{lem:routing_update}}
        \For{each subbatch ending at a graph edit boundary or the end of $\Delta$}
            \State Let $\Delta_{\rm graph}$ be the graph edits of this subbatch.
            \State Apply the subbatch to $G,l,b$ and increase $u$ by $|\Delta_{\rm graph}|$.
            \If{$s\le p$ or $u=\lceil s/p\rceil$}
                \State Flush the old representation.
                \State \Call{Init}{$G,l,b,N,s,i$} \Comment{Algorithm~\ref{alg:dynamic_routing}}
            \Else
                \State Propagate demand changes. Close the marks, activate credits and cut the trees.
                \State Update $q,D_0,\widehat b$ and collect new terminals $\Delta Q$.
                \State $\Delta_J\gets\emptyset$
                \If{$\Delta_{\rm graph}\ne\emptyset$}
                    \State $\Delta_J\gets\mathcal T.\Call{Update}{\Delta_{\rm graph},\Delta Q}$ \Comment{Algorithm~\ref{alg:dynamic_terminal_graph}}
                    \State $Q\gets Q\cup\Delta Q$
                \EndIf
                \State Form $\Delta_1$ from $\Delta_J$ and the final values of the changed terminal credits.
                \State $\mathcal D_1.\Call{Update}{\Delta_1}$ \Comment{Algorithm~\ref{alg:dynamic_routing}}
            \EndIf
        \EndFor
    \EndProcedure
    \Procedure{Query}{}() \Comment{Balanced $b$, Lemma~\ref{lem:routing_query}}
        \State If $b=0$, \Return $(0,0)$.
        \State If $s\le p$, compute the full transfer routing $f$ and \Return $(f,D_0)$.
        \State $(f_1,D_1)\gets\mathcal D_1.\Call{Query}{}()$ \Comment{Algorithm~\ref{alg:dynamic_routing}, $f_1\in\R^{E_J}$, $D_1\in\R_{\ge0}$}
        \State $\mathcal L(a)\gets\mathcal T.\Call{Query}{a}$ only when the lift of $a\in E_J$ is needed. \Comment{Algorithm~\ref{alg:dynamic_terminal_graph}}
        \State \Return the representation $(q+\mathcal L f_1,D_0+D_1)$.
    \EndProcedure
\EndDataStructure
\end{algorithmic}
\end{algorithm}

\subsection{Initialization}

\begin{lemma}
\label{lem:routing_init}
The initial transfer amounts and credits satisfy the identity of Lemma~\ref{lem:terminal_credits}. For a balanced demand the initial residual is zero.
\end{lemma}
\begin{proof}
Use the first map of Definition~\ref{def:child_updates} for the transfers and Algorithm~\ref{alg:dynamic_terminal_graph} for the second map. Initially no transfer is stopped. The amount at each final position is the demand sum of its component. These sums are zero for balanced $b$, and all terminal credits are zero even if a component is unbalanced. The initialization of the child therefore uses the zero vector on its reserved slots. The construction work follows from Lemma~\ref{lem:credit_updates} and Theorem~\ref{thm:dynamic_terminal_graph}.
\end{proof}

\subsection{Updates}

\begin{lemma}
\label{lem:routing_update}
\textnormal{\textsc{Update}} maintains the residual identity and the local charge. Initialization and $v$ edits take $(s+pv)p^{O(1)}$ work.
\end{lemma}
\begin{proof}
Use the two maps of Definition~\ref{def:child_updates} with the block size in Definition~\ref{def:path_and_flow_parameters}. Process changes to demands and graph edges in batch order, and use the marks, activations and cuts of Lemma~\ref{lem:credit_changes} for each graph edit. The child demand equals the credit on each terminal slot and is zero elsewhere. Send only the changed entries. Coalesce changes to the same entry within a subbatch, retaining the final value. A point change alone adds no terminal. Lemma~\ref{lem:terminal_credits} applies also between edits. Keep a count of nonzero demands so that the zero test takes constant time.

In a block of size $s>p$ with $e$ edits only graph edits affect the second map. They expose at most $(s/p)\ell^{O(1)}$ terminals by Lemma~\ref{lem:credit_changes}. By Theorem~\ref{thm:dynamic_terminal_graph}, a child budget $s_J\le Ws/p$ suffices for its fixed slots and edges with $W=Z_r^{O(1)}$. The graph edits and point changes sent to the child total at most $W(s/p+1+e)$ after increasing $W$ by a fixed factor or power. Lemma~\ref{lem:credit_updates} bounds the work on the first map by $(s+e)\ell^{O(1)}$. At a boundary, flush the old lifts and rebuild on the edited graph, including current demands. At a base instance rebuild after edits. Apply Lemma~\ref{lem:total_work}, counting the costs of passing pending values separately as in Section~\ref{sec:restriction_work}.
\end{proof}

\subsection{Queries}

\begin{lemma}
\label{lem:routing_query}
At depth $i$, for balanced $b$, \textnormal{\textsc{Query}} returns $Bf=b$ with $L(f)\le D\le(4P_1^2)^{r-i+1}U$, where $U=\min_{Bx=b}L(x)$.
\end{lemma}
\begin{proof}
At the base, Lemma~\ref{lem:static_directions} gives the full routing. Its charge $D_0$ satisfies $L(f)\le D_0\le FU$ by Lemma~\ref{lem:local_mass}. This charge counts full transfer budgets, including when two paths cancel on a physical edge.

Otherwise the credits are the residual by Lemma~\ref{lem:terminal_credits}. By the distance guarantee of Theorem~\ref{thm:dynamic_terminal_graph} and Lemma~\ref{lem:direction_level}, their zero extension is balanced in the child. The same lemma gives the parent factor $F+P_1(1+F)a\le4P_1^2a$ for a child factor $a\ge1$. This proves the bound by induction, since $P_1\ge\max\{F,2\}$. The return value references $q$ and the child result. No query enumerates the edges of a nonbase routing. Lemma~\ref{lem:total_work} bounds the query work.
\end{proof}

\subsection{Partial routing and terminal credits}

\begin{definition}[Routing invariant]
\label{def:routing_invariant}
Write $Q$ for the exposed terminals, $J$ for the child graph and $q$ for the sum of the enabled signed transfers along their surviving prefixes. Define $b':=b-Bq$.
For balanced $b$, let $U:=\min_{Bx=b}L(x)$.
We require the following invariant at every level when the root demand is balanced and all pending edits have been processed.
The routing charge satisfies $D=D_0+D_1$, where $D_0$ is the sum of the full budgets times the absolute enabled amounts and $D_1$ is the child charge, zero at the base.
At a nonbase state, $\widehat b=b'$ is supported on $Q$ and its zero extension to $J$ is the child demand, balanced on each component.
\end{definition}

\begin{definition}[Stopped transfers]
\label{def:stopped_transfers}
Let the marks and cuts be defined in Definition~\ref{def:child_updates}.
At the base both sets are empty.
Stop transfers at marks or just before the first missing tree edge.
Let $\widehat b$ collect the stopped amounts by vertex, each counted once.
Let $\mathcal R$ be the set of unmarked final positions, with total $z(a)$ at vertex $v(a)$ for $a\in\mathcal R$.
\end{definition}

We next show that the terminal credits account for all residual demand when the demands are balanced.

\begin{lemma}[Terminal credits]
\label{lem:terminal_credits}
At initialization and after each edit, $b-Bq=\widehat b+\sum_{a\in\mathcal R}z(a)\mathbf e_{v(a)}$.
For balanced $b$, the residual $b'$ equals $\widehat b$ and is supported on the terminals.
\end{lemma}
\begin{proof}
Let $q,b'$ be defined in Definition~\ref{def:routing_invariant} and let $\widehat b,\mathcal R,z,v$ be defined in Definition~\ref{def:stopped_transfers}.
A mark at a position disables its outgoing transfers.
By Definition~\ref{def:child_updates}, the marks include all reachable later positions.
Mark the two inputs of each inserted or deleted edge, counting a length change as a deletion and an insertion.
When an original tree edge disappears, cut it from every tree using it and mark each affected destination.
Expose the physical vertices of marked positions and both endpoints of each cut as terminals.
An enabled transfer goes to the intended root unless it encounters a missing edge, in which case it stops at the nearer endpoint.
The affected destination is already marked, so shortening the path changes no unmarked outgoing transfer.

By the incidence convention in Section~\ref{sec:preliminaries}, subtracting $Bq$ removes each signed amount at its starting vertex and adds it at its stopping vertex.
A zero-length transfer passes its amount at the same vertex and has zero divergence.
We have
\begin{equation*}
    b-Bq=\widehat b+\sum_{a\in\mathcal R}z(a)\mathbf e_{v(a)},
\end{equation*}
where the equality follows by cancellation at every unmarked nonfinal position, since its outgoing amounts sum to the amount received.
The first term counts the amounts stopped at marked inputs, marked destinations and cut endpoints.
The sum counts the remaining amounts at unmarked final positions.
The identity holds even within an unbalanced batch.

No graph edit has touched the original component of $a\in\mathcal R$ in this block, since an endpoint mark would reach $a$ by Lemma~\ref{lem:linear_routing_map}.
Thus $z(a)$ is the current demand sum on that component.
For balanced $b$ each such sum vanishes, so $b'=b-Bq=\widehat b$.
Every stopped amount is credited to a terminal.
\end{proof}

We now compare the local charge and the cost of routing the residual demand with the original optimum.

\begin{lemma}[Local mass]
\label{lem:local_mass}
For balanced $b$, the transfers of Definition~\ref{def:stopped_transfers} satisfy $L(q)\le D_0\le FU$ and $\min_{Bf=b'}L(f)\le (1+F)U$.
\end{lemma}
\begin{proof}
Let $F$ be defined in Lemma~\ref{lem:linear_routing_map} and let $q,b',U,D_0$ be defined in Definition~\ref{def:routing_invariant}.
For a fixed history of graph changes the construction is linear in $b$.
Every unmarked position has all predecessors unmarked. No transfer into
it could have been shortened. Induction therefore gives the original
static signed amounts at every unmarked position.
For a current edge $e$, let $c_e$ be the local charge for the unit pair $B_{\cdot e}$.
For an edge surviving from the start, the enabled transfers are a subset of the static transfers, possibly shortened, with their full budgets.
Thus $c_e\le Fl_e$ by Lemma~\ref{lem:linear_routing_map}.
For a new edge both inputs stop immediately, so $c_e=0$.

Let $x$ be an optimal signed routing of $b$, so $Bx=b$ and $L(x)=U$.
We have
\begin{equation*}
    D_0\le\sum_{e\in E}|x_e|c_e\le\sum_{e\in E}|x_e|Fl_e=F L(x)=FU,
\end{equation*}
where the first step follows from the triangle inequality for the transfer amounts in the linear decomposition $b=\sum_e x_eB_{\cdot e}$.
The second step follows from $c_e\le Fl_e$.
The third step follows from the definition of $L(x)$, and the last step follows from the optimality of $x$.

Each enabled path has length at most its full budget, so the triangle inequality gives $L(q)\le D_0$.
Since $B(x-q)=b-Bq=b'$, the flow $x-q$ routes the residual demand.
We have
\begin{equation*}
    \min_{Bf=b'}L(f)\le L(x-q)\le L(x)+L(q)\le L(x)+D_0=U+D_0\le U+FU=(1+F)U,
\end{equation*}
where the first step follows from feasibility of $x-q$ and the second step follows from the triangle inequality.
The third step follows from $L(q)\le D_0$ and the fourth step follows from $L(x)=U$.
The fifth step follows from $D_0\le FU$ and the last step follows from simple algebra.
\end{proof}

To bound the work passed to the child, we next count new terminals and changes to their credits.

\begin{lemma}[Credit changes]
\label{lem:credit_changes}
In a block of Algorithm~\ref{alg:dynamic_routing}, $e$ edits including $g$ graph edits cause at most $gL_1^{O(1)}$ terminal additions and $eL_1^{O(1)}$ credit changes.
\end{lemma}
\begin{proof}
Let $F$ be defined in Lemma~\ref{lem:linear_routing_map} and let the marks and cuts be defined in Definition~\ref{def:child_updates}.
A terminal exposed by the partial routing is a marked input in the distance construction.
Marks in the distance construction create no new inputs to the partial routing.
By Lemma~\ref{lem:linear_routing_map}, each edge occurs in at most $F$ trees, so a graph edit creates $O(1+F)$ initial marks and cuts.
Each initial mark reaches at most $F$ later positions, counting their outgoing transfers.
Exposing the marked vertices and cut endpoints therefore adds $O((1+F)^2)$ terminals per graph edit.
A point demand edit reaches at most $F$ transfers and adds no terminal.
Thus the number of terminal additions is $O((1+F)^2g)=gL_1^{O(1)}$ since $F=L_1^{O(1)}$.

For the stopped transfers of Definition~\ref{def:stopped_transfers}, a marked input at $v$ credits its current demand $b_v$.
For a marked destination, credit the sum of enabled incoming amounts in each component of its cut tree to the vertex nearest the original root.
For each edit first close the marks, including the destinations of all pending cuts.
Activate the credits of each newly marked destination before making the cuts.
Its tree is still uncut since every earlier cut would have marked it.
Disable the outgoing transfers of newly marked positions and then perform the cuts, updating the affected sums at each step.
Thus activation needs only one component sum per new destination even if several cuts are pending.
In particular, marking a final position activates its current credit even if the previous sum was nonzero.
Each cut replaces one component sum by two sums, and each changed or disabled transfer affects one sum.
Thus each edit changes at most $L_1^{O(1)}$ credits, giving at most $eL_1^{O(1)}$ credit changes in the block.
\end{proof}

We now show how to update the transfer amounts, terminal credits and transfer charges after each edit.

\begin{lemma}[Maintenance]
\label{lem:credit_updates}
For a fixed nonbase map, $q,\widehat b,D_0$ and the transfer charges take $sL_1^{O(1)}$ work to initialize and $L_1^{O(1)}$ work per edit.
\end{lemma}
\begin{proof}
Fix the map of Lemma~\ref{lem:linear_routing_map}.
Maintain the stopped transfers of Definition~\ref{def:stopped_transfers} in the first copy of Definition~\ref{def:child_updates}.
In each tree store the enabled incoming amounts as weights at their starting vertices.
For an unmarked nonfinal destination the tree is uncut and its sum is passed on.
At an unmarked final destination retain the sum locally as in Lemma~\ref{lem:terminal_credits}.
For a marked destination assign the component sums to terminals as in Lemma~\ref{lem:credit_changes}.

Store each rooted tree as a balanced sequence of opening and closing visits in depth-first order.
Give each opening occurrence its point weight and original depth.
A cut extracts the interval from the opening to the closing visit of the lower endpoint by two splits and one concatenation.
Storing sums and minimum depths in each subtree gives both aggregates in $O(\log N)$ work per operation.

Initialize the sums in layer order.
Store the charge of each enabled transfer in a sum tree with total $D_0$.
By Lemma~\ref{lem:linear_routing_map} the trees have total size $sL_1^{O(1)}$, so the pass and the construction of the sum tree take $sL_1^{O(1)}$ work.
At the base each edit rebuilds the map, so only initialization is needed.

In a nonbase block retain all static position sums under input changes, propagating each change only to reachable positions in layer order.
Activate credits, disable transfers and perform cuts in the order of Lemma~\ref{lem:credit_changes}.
For every changed or disabled transfer, update its weight in the sum tree, using zero for a disabled transfer.
Send point changes of the terminal totals after each edit.
No scan of the unmarked final positions is needed at a batch boundary.
By the count in the proof of Lemma~\ref{lem:credit_changes}, each edit affects at most $L_1^{O(1)}$ positions, transfers and credits.
Since each tree operation takes $O(\log N)$ work, the total work per edit is $L_1^{O(1)}$.
\end{proof}

\subsection{Computing directions}

\begin{lemma}[Directions on a fixed graph]
\label{lem:static_directions}
Let $F$ and $F_*$ be as in Lemma~\ref{lem:linear_routing_map} and Definition~\ref{def:routes}. On a fixed graph of size $s$ at any depth $0\le i\le\overline d$, with lengths as in Lemma~\ref{lem:length_grid}, the following computations take $s\log^{O(1)}N$ deterministic work.
For costs $g$ and $t>0$ we can certify $|g^\top h|\le tL(h)$ for all circulations $h$ or find a circulation $f$ with $D\ge L(f)$, $D>0$ and $g^\top f\le-tD/F_*$.
For balanced demands $b$, we can find a signed routing $f$ of $b$ and its charge $D_0$ with $L(f)\le D_0\le F\min_{Bx=b}L(x)$.
\end{lemma}
\begin{proof}
Use the deterministic routing map of Lemma~\ref{lem:linear_routing_map} without marks or cuts.
For a pair $a$ of Lemma~\ref{lem:route_pairing} traverse the first route backwards from its meeting with the second, the original edge forwards and the second route up to the meeting.
The traversal vector $T_a$ is a circulation with $L(T_a)\le b_a$ by Lemma~\ref{lem:pair_traversals}.
Compute all route costs by path sums in the trees and scan the listed pairs. If $|g^\top T_a|>tb_a/F_*$, take $D:=b_a$ and orient $T_a$ to have negative cost. Only this traversal needs to be expanded.
Otherwise Lemma~\ref{lem:class_projection} with all routes in the artificial class gives, for every circulation $h$,
\begin{equation*}
    |g^\top h|\le\sum_a |g^\top T_a||(Zh)_a|\le(t/F_*)\sum_a b_a|(Zh)_a|\le tL(h).
\end{equation*}
For routing, apply the same map to $b$. Sum the amounts from the leaves to the root of each transfer tree, giving the signed amount on every edge in time linear in the tree size. Return the resulting routing $f$ and the sum $D_0$ of the transfer charges. The triangle inequality gives $L(f)\le D_0$, and Lemma~\ref{lem:local_mass} gives $D_0\le F\min_{Bx=b}L(x)$.
The total tree size, transfer count and pair count are $s\log^{O(1)}N$ by Lemmas~\ref{lem:linear_routing_map} and~\ref{lem:route_pairing}.
These bounds hold uniformly in $i$. Indeed, $\log(NU_i/R_0)=O(L_1(1+\Lambda))$ by Lemma~\ref{lem:length_grid}, and the layer and route counts in Lemma~\ref{lem:pair_budgets_and_route_counts} are polynomial in $L_1$ throughout this range. At $i=\overline d$ the computation uses the pair budgets only for the tests and for $D$. It constructs no graph at depth $i+1$.
\end{proof}

\begin{definition}[Recursive direction queries]
\label{def:direction_queries}
For circulation use the cost-preserving graph of Lemma~\ref{lem:circulation_init}, and for routing use the terminal graph of Theorem~\ref{thm:dynamic_terminal_graph}. In each case denote the child by $J$ and write $\mathcal L$ for its linear lift to the current graph $G$. Let $P_1$ bound the increase in length under projection and the increase in terminal distances at this level. A pair $(f,D)$ represents the whole signed direction and an upper bound $D$ on its length. A lifted direction can be kept as a reference to the child direction and the current lift, with a local term $q$ for a routing query.
\end{definition}

\begin{lemma}[One level of direction queries]
\label{lem:direction_level}
Suppose the lifts in Definition~\ref{def:direction_queries} preserve divergence under the vertex map and do not increase length. For the cost-preserving graph with projection loss $P_1$, a child circulation loss $K_1$ gives a parent loss $P_1K_1$. For the terminal graph with distance loss $P_1$, every balanced parent demand gives a balanced child demand. A child routing charge at most $a$ times its optimum gives a parent charge at most $(F+P_1(1+F)a)U$.
\end{lemma}
\begin{proof}
Let $h_J$ be the projection of a parent circulation $h$. With a child certificate we have
\begin{equation*}
 |g^\top h|=|g_J^\top h_J|\le(t/P_1)L_J(h_J)\le tL(h).
\end{equation*}
Otherwise the lifted direction has length at most $D_1$ and cost at most $-tD_1/(P_1 K_1)$.

For routing, Lemmas~\ref{lem:terminal_credits} and~\ref{lem:local_mass} give a demand on the terminals routable in the parent at cost at most $(1+F)U$ in the length metric. Orient the edges by the signs of such a routing, remove cycles and decompose the remaining flow into paths between terminals. Replacing each path by a shortest child path increases its length by a factor at most $P_1$. In particular the child demand is balanced. Lifting the child's answer and adding $q$ gives divergence $b$ and length at most
\begin{equation*}
    D_0+D_1\le FU+aP_1(1+F)U.
\end{equation*}
\end{proof}

\section{Support recovery for transshipment}
\label{sec:recover_support}

\subsection{Main result}

\begin{theorem}[\textsc{RecoverSupport}]
\label{thm:recover_support}
Let $B$ be the incidence matrix of a directed graph $G'=(V',E')$. Define $N:=64+|V'|+|E'|$ and assume that $N$ is sufficiently large.
For $b\in\R^{V'}$ and $c\in\{-1,0,1\}^{E'}$, consider $\min\{c^\top x:Bx=b,\ x\ge0\}$ with a nonempty bounded feasible set.
Choose powers of two $A\ge8$ and $K\ge1$ with $AK=N^{o(1)}$ and $AK\to\infty$. Given the direction queries of Definition~\ref{def:direction_and_update}, Algorithm~\ref{alg:recover_support} returns exactly the arcs carrying positive flow in at least one optimum. It makes fewer than $J=\lceil16N\lceil\log N\rceil/(\eta\rho)\rceil$ full updates, where $\eta=\rho=1/(AK)$.
\end{theorem}
\begin{proof}
Feasibility gives zero total demand on each component, and Lemma~\ref{lem:contraction_work} preserves this property. At every query, Lemma~\ref{lem:length_bounds} applied to the last refreshed values gives lengths on the root grid. The adjusted costs are integral before subtracting the lengths, so the direction costs are on the same grid. Lemma~\ref{lem:deterministic_decrease} shows that all contractions stay in the optimal support and that the procedure reaches a certificate with zero aggregate demand within the stated bound. Lemma~\ref{lem:recover_certificate} then identifies every arc of the support.
\end{proof}

\begin{algorithm}[!ht]
\caption{\textsc{RecoverSupport} by circulation and routing queries}
\label{alg:recover_support}
\begin{algorithmic}[1]
\Procedure{RecoverSupport}{$G'=(V',E'),\,b\in\R^{V'},\,c\in\{-1,0,1\}^{E'},\,A\ge8,\,K\ge1$} \Comment{Theorem~\ref{thm:recover_support}}
    \State $N\gets64+|V'|+|E'|$ \Comment{$A,K$ are powers of two}
    \State Set the parameters of Definition~\ref{def:recovery_parameters} and $\epsilon\gets\rho/128$.
    \State $J\gets\lceil16N\lceil\log N\rceil/(\eta\rho)\rceil$, $H\gets G'$, $T\gets\emptyset$, $b'\gets b$, $c'\gets c$ \Comment{Forest $T\subseteq E'$}
    \State Keep the original endpoints and costs. Set $z_e\gets\delta$ and $\bar z_e\gets\delta$ for $e\in E'$.
    \State Initialize $l\in([R_0,U_0]\cap R_0\mathbb Z)^{E'}$ and $g\in(R_0\mathbb Z)^{E'}$ by Definition~\ref{def:rounded_lengths}.
    \State \textsc{DynamicCirculation} $\mathcal C$ \Comment{Algorithm~\ref{alg:dynamic_circulation}}
    \State \textsc{DynamicRouting} $\mathcal D$ \Comment{Algorithm~\ref{alg:dynamic_routing}}
    \State $\mathcal C.\Call{Init}{H,l,g,N,N,0,\tau}$ \Comment{Algorithm~\ref{alg:dynamic_circulation}}
    \State $\mathcal D.\Call{Init}{H,l,b',N,N,0}$ \Comment{Algorithm~\ref{alg:dynamic_routing}}
    \For{$j=1,\ldots,J$}
        \State $X\gets\mathcal C.\Call{Query}{}()$ \Comment{Algorithm~\ref{alg:dynamic_circulation}}
        \If{$X$ is a certificate}
            \State If $b'=0$, \Return the set of Lemma~\ref{lem:recover_certificate}.
            \State $X\gets\mathcal D.\Call{Query}{}()$ \Comment{Algorithm~\ref{alg:dynamic_routing}}
        \EndIf
        \State Write $X=(f,D)\in\R^{E(H)}\times\R_{>0}$. Apply the full update $z\gets z+\eta f/D$.
        \State Fix $I\subseteq E(H)$ by Definition~\ref{def:direction_and_update}. Let $\Delta^-$ delete $I$ from both structures.
        \State $\mathcal C.\Call{Update}{\Delta^-}$ \Comment{Algorithm~\ref{alg:dynamic_circulation}}
        \State $\mathcal D.\Call{Update}{\Delta^-}$ \Comment{Algorithm~\ref{alg:dynamic_routing}}
        \State Read the exact $z_e$ for $e\in I$.
        \For{each $e\in I$ still in $H$, in input order}
            \If{$z_e\ge M$}
                \State Add $e$ to $T$. Merge its endpoints and update $H,b',c'$ by Lemma~\ref{lem:contraction_work}.
            \Else
                \State $\bar z_e\gets z_e$. Round $w(\bar z_e)$ to obtain $l_e$.
            \EndIf
        \EndFor
        \State Recompute $g_e=c'_e-l_e$ on changed arcs.
        \State Form batches $\Delta_C,\Delta_D$ restoring $H$ with the new costs, lengths and demands.
        \State $\mathcal C.\Call{Update}{\Delta_C}$ \Comment{Algorithm~\ref{alg:dynamic_circulation}}
        \State $\mathcal D.\Call{Update}{\Delta_D}$ \Comment{Algorithm~\ref{alg:dynamic_routing}}
    \EndFor
\EndProcedure
\end{algorithmic}
\end{algorithm}

\subsection{Reduced costs and contractions}

To analyze which arcs can be contracted, we first define the positive support and the reduced costs.

\begin{definition}[Support and reduced costs]
\label{def:support_and_reduced_costs}
For the problem in Theorem~\ref{thm:recover_support}, define $S$ to be the set of arcs carrying positive flow in at least one optimum.
For vertex potentials $y\in\R^{V'}$, define $r:=c-B^\top y$.
\end{definition}

We first choose a single optimum that is positive on every arc of $S$.

\begin{lemma}[Positive support]
\label{lem:support_point}
There is an optimum $x^*$ with $S=\{e\in E':x_e^*>0\}$.
\end{lemma}
\begin{proof}
The feasible set is nonempty, closed and bounded, so an optimum exists.
If $S=\emptyset$, take any optimum. Otherwise, for each $e\in S$ choose an optimum positive on $e$ and let $x^*$ be their average.
Linearity gives feasibility and optimality. Nonnegativity gives $x_e^*>0$ for every $e\in S$, and every summand vanishes outside $S$.
\end{proof}

We now choose vertex potentials so that the reduced costs vanish precisely on $S$.

\begin{lemma}[Reduced costs]
\label{lem:reduced_costs}
Some $y$ in Definition~\ref{def:support_and_reduced_costs} gives $r_e=0$ on $S$ and $1/N\le r_e\le 2N+3$ off $S$.
\end{lemma}
\begin{proof}
Let $x^*$ be as in Lemma~\ref{lem:support_point}. Include every forward arc with cost $c_e$ and the reverse of each arc in $S$ with cost $-c_e$.
All residual cycles have nonnegative cost by optimality.
A simple cycle using an arc outside $S$ has strictly positive cost. Otherwise sending a sufficiently small positive amount around the cycle gives an optimum positive on that arc, contrary to the definition of $S$.
The costs are integral, so each such cycle costs at least one.
Subtract $1/N$ on each forward arc outside $S$.
A simple cycle uses at most $N$ arcs and loses at most one in cost.
Thus there is no negative cycle.

Add a source with a zero-cost arc to every vertex and let $y_v$ be the negative of the shortest path distance to $v$.
For $e=(v,w)\in S$, the forward and reverse shortest path inequalities give $y_v-y_w\le c_e$ and $y_v-y_w\ge c_e$, respectively.
Thus $r_e=0$ by Definition~\ref{def:support_and_reduced_costs}.
For $e\notin S$, the forward inequality gives $y_v-y_w\le c_e-1/N$, so $r_e\ge1/N$.
A simple shortest path uses at most $N$ arcs of absolute cost at most $\|c\|_\infty+1/N$.
Hence $|y_v|\le N\|c\|_\infty+1$ at every vertex.
We have
\begin{equation*}
    r_e\le \|c\|_\infty+|y_v|+|y_w|
    \le (2N+1)\|c\|_\infty+2\le 2N+3,
\end{equation*}
where the first step follows from the triangle inequality applied to $c_e-y_v+y_w$.
The second step follows from the bounds on the two potentials.
The last step follows from $\|c\|_\infty\le1$ in Theorem~\ref{thm:recover_support}.
\end{proof}

We next specify how to adjust demands and arc costs when contracting a forest.

\begin{definition}[Contraction]
\label{def:contraction}
Contract a forest $T$ by summing demands at each component's representative $a$ and deleting loops.
Set $h_a:=0$ and $h_v-h_w=c_e$ on $e=(v,w)\in T$.
On each surviving arc $e=(v,w)$ define $c'_e:=c_e-h_v+h_w$.
\end{definition}

We now verify that contracting arcs in the positive support preserves the reduced costs on all surviving arcs.

\begin{lemma}[Preservation under contraction]
\label{lem:contraction_invariant}
For a forest $T\subseteq S$, the projection of $x^*$ from Lemma~\ref{lem:support_point} is feasible and surviving arcs retain the reduced costs of Lemma~\ref{lem:reduced_costs}.
\end{lemma}
\begin{proof}
Since $T$ is a forest, the offsets in Definition~\ref{def:contraction} are uniquely determined.
Let $a(v)$ denote the representative of $v$ and let $y'$ be the restriction of $y$ to the representatives.
On each contracted arc $e=(v,w)$ we have $y_v-y_w=c_e$ by Lemma~\ref{lem:reduced_costs}.
Summing along the forest path to $a(v)$ gives $y_v=h_v+y_{a(v)}$.
Let $B'$ be the incidence matrix after contraction.
For each surviving arc $e=(v,w)$ we have
\begin{equation*}
    c'_e-({B'}^\top y')_e
    =c'_e-y_{a(v)}+y_{a(w)}
    =c_e-(h_v+y_{a(v)})+(h_w+y_{a(w)})
    =c_e-y_v+y_w=r_e,
\end{equation*}
where the first step follows from the incidence convention in Section~\ref{sec:preliminaries}.
The second step follows from Definition~\ref{def:contraction}.
The third step substitutes the two endpoint potentials, and the last step follows from Definition~\ref{def:support_and_reduced_costs}.

Summing the balance equations over each component of $T$ cancels every internal arc.
Thus the restriction of $x^*$ to the surviving arcs is nonnegative and satisfies the aggregate demands.
For an original arc $e=(v,w)$ with $a(v)=a(w)$, we have $r_e=c_e-h_v+h_w$, including when $e$ was deleted as a loop.
\end{proof}

We next show how to recover $S$ from the contracted forest when the aggregate demand vanishes and the circulation query returns a certificate.

\begin{lemma}[Recovery from a certificate]
\label{lem:recover_certificate}
Suppose the forest $T$ is contained in $S$, $b'=0$ and $|g^\top f|\le\tau L(f)$ for every circulation $f$ on the contracted graph, where $\tau<1$ and $g=c'-l$ with $l>0$.
Then
\begin{equation*}
    S=\{e=(v,w)\in E':a(v)=a(w),\ c_e=h_v-h_w\}.
\end{equation*}
This set can be computed in $O(N)$ work.
\end{lemma}
\begin{proof}
Let $x$ be the projection of $x^*$ in Lemma~\ref{lem:support_point}.
By Lemma~\ref{lem:contraction_invariant}, $B'x=b'=0$, $x\ge0$ and $c'-r={B'}^\top y'$ on the surviving arcs.
Since $r$ vanishes on $S$ by Lemma~\ref{lem:reduced_costs}, we have
\begin{equation*}
    g^\top x=r^\top x+{y'}^\top B'x-l^\top x=-L(x).
\end{equation*}
The certificate gives $L(x)\le\tau L(x)$, so $x=0$. Thus no arc of $S$ survives between distinct components.
On an internal arc, Lemma~\ref{lem:contraction_invariant} gives $r_e=c_e-h_v+h_w$, which vanishes exactly on $S$ by Lemma~\ref{lem:reduced_costs}.
Traverse $T$ to compute the representatives and offsets and scan the original arc list once.
\end{proof}

We give the reconstruction procedure for the case in which the remaining arc set is a forest.

\begin{lemma}[Recovery by leaf elimination]
\label{lem:leaf_recovery}
For any undirected forest $T\subseteq E'$, there is at most one solution to $Bx=b$ supported on $T$.
One can find this solution or report inconsistency in $O(N)$ work.
\end{lemma}
\begin{proof}
Define $x_e:=0$ outside $T$.
At each leaf, its demand and the orientation determine the unique value on its incident arc.
Remove the leaf and subtract the contribution of this arc from the neighboring demand.
The remaining equations are equivalent to the original ones after substitution. At an isolated vertex check that its remaining demand is zero.
Maintaining the degrees and a list of leaves processes each vertex and arc a constant number of times, giving $O(N)$ work.
\end{proof}

To complete the contraction analysis, we bound the costs of surviving arcs and count the edits over all contractions.

\begin{lemma}[Contraction work, {\cite[Lemma~7.9]{sy26_random}}]
\label{lem:contraction_work}
Merging distinct components preserves demand sums and keeps costs integral and at most $2N+1$ in absolute value, with $O(N\log N)$ total edits and work.
\end{lemma}
\begin{proof}
Each contraction joins two distinct components, so the recorded arcs form a forest even if some lie outside $S$.
The offsets in Definition~\ref{def:contraction} are integral signed sums of costs on simple forest paths.
Thus $|h_v|\le N\|c\|_\infty$.
For a surviving arc $e=(v,w)$ we have
\begin{equation*}
    |c'_e|\le |c_e|+|h_v|+|h_w|\le (2N+1)\|c\|_\infty\le 2N+1,
\end{equation*}
where the first step follows from the triangle inequality.
The second step uses the offset bounds and the last uses $\|c\|_\infty\le1$ in Theorem~\ref{thm:recover_support}.
Summing demands at each merge and deleting loops preserves the demand sum of each connected component.
Unused vertices are isolated with demand zero.

Give each component weight equal to its number of original vertices and incidences, including incidences of discarded arcs.
Keep the representative of the heavier component and shift all offsets on the other side by the same integer.
For a joining arc $e=(v,w)$, add $c_e-h_v+h_w$ if $v$ is on the lighter side and its negative otherwise.
This enforces $h_v-h_w=c_e$ and preserves every earlier offset difference within either component.
Retarget the moved incidences, recompute surviving costs from the original endpoints and discard loops.
Delete each old copy before inserting its replacement and complete the merge before the next query.

Each move at least doubles the weight of the component containing the moved vertex or incidence.
The total weight is at most $2N$, so each vertex and incidence moves at most $\lceil\log(2N)\rceil$ times.
Scanning the lighter side and changing the two demands therefore take $O(N\log N)$ total edits and work.
\end{proof}

\subsection{Step size, potential and lengths}

\begin{definition}[Recovery parameters]
\label{def:recovery_parameters}
Use $N,A,K$ from Theorem~\ref{thm:recover_support} and $\widehat N$ from Lemma~\ref{lem:length_grid}.
Define $L_{\mathrm{stop}}:=2^{L_2+3}$, $\delta:=\widehat N^{-3}$, $M:=\widehat N^2 L_{\mathrm{stop}}$, $z_{\min}:=\delta/(\widehat N L_{\mathrm{stop}})$, $\tau:=2/A$, $\rho:=\tau/(2K)$ and $\eta:=\rho$.
\end{definition}

\begin{lemma}[Parameter bounds]
\label{lem:recovery_parameter_bounds}
In Definition~\ref{def:recovery_parameters}, $8L_1\le L_{\mathrm{stop}}<16L_1$ and $\eta=\rho=1/(AK)=o(1)$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:scale_parameters}, $2^{L_2}$ is the least power of two at least $L_1$.
Hence $L_{\mathrm{stop}}$ is the least power of two at least $8L_1=16\lceil\log N\rceil$, giving $8L_1\le L_{\mathrm{stop}}<16L_1$.
By Theorem~\ref{thm:recover_support}, $AK\to\infty$, so $\eta=\rho=\tau/(2K)=1/(AK)=o(1)$.
\end{proof}

\begin{definition}[Coordinate penalty]
\label{def:penalty}
Let $\delta$ be defined in Definition~\ref{def:recovery_parameters}. For $0<z<\delta$, define $\psi(z):=\delta/z-1$ and $w(z):=\delta/z^2$.
For $z\ge\delta$, define $\psi(z):=-\ln(z/\delta)$ and $w(z):=1/z$, where $\ln$ is the natural logarithm.
\end{definition}

We next combine the coordinate penalties with the reduced costs to define a potential that measures progress toward support recovery.

\begin{definition}[Potential]
\label{def:potential}
Let $r$ be the restriction of the reduced cost vector of Lemma~\ref{lem:reduced_costs} to the surviving arcs. For $z_e>0$ on these arcs, define
\begin{equation}
    \label{eq:potential}
    P(z):=\sum_e(r_ez_e+\psi(z_e)+\ln(2M/\delta)).
\end{equation}
\end{definition}

We now differentiate the penalty and check when each summand of the potential is nonnegative.

\begin{lemma}[Potential derivative, {\cite[Lemma~7.14]{sy26_random}}]
\label{lem:potential_derivative}
For $z>0$, $\psi'(z)=-w(z)$, including at $\delta$. For $0<z\le2M$ and $r\ge0$, we have $rz+\psi(z)+\ln(2M/\delta)\ge0$.
\end{lemma}
\begin{proof}
Differentiating the two branches in Definition~\ref{def:penalty} gives $-\delta/z^2$ below $\delta$ and $-1/z$ above $\delta$.
Both branches have value zero and derivative $-1/\delta$ at $\delta$.
Thus $\psi'=-w$ throughout $(0,\infty)$ and the partial derivative of $P$ in Eq.~\eqref{eq:potential} with respect to $z_e$ is $r_e-w(z_e)$.
Since $w$ is positive, $\psi$ is decreasing.
Finally, $\psi(z)\ge\psi(2M)=-\ln(2M/\delta)$ for $0<z\le2M$, where the first step follows from the monotonicity of $\psi$ and the second from the logarithmic branch at $2M\ge\delta$. Adding $rz\ge0$ proves nonnegativity.
\end{proof}

\begin{definition}[Rounded lengths and costs]
\label{def:rounded_lengths}
Let $R_0$ be defined in Lemma~\ref{lem:length_grid} and let $c'$ be defined in Definition~\ref{def:contraction}.
For each surviving arc $e$, round $w(z_e)$ to the nearest $l_e\in R_0\mathbb Z$, breaking ties downward.
Define $g_e:=c'_e-l_e$ and $\xi:=L_{\mathrm{stop}}/(2\widehat N)$.
\end{definition}

We now bound the relative rounding error and verify that the resulting lengths lie in the required range.

\begin{lemma}[Length bounds]
\label{lem:length_bounds}
For $z_{\min}<z_e<M$, we have $w(z_e),l_e\in[1/M,\widehat N^5L_{\mathrm{stop}}^2]\subseteq[R_0,U_0]$ and $|l_e-w(z_e)|/l_e\le\xi=o(\rho)$.
\end{lemma}
\begin{proof}
Let $M,z_{\min},\delta$ be defined in Definition~\ref{def:recovery_parameters} and let $R_0,U_0$ be defined in Lemma~\ref{lem:length_grid}.
Since $w$ is decreasing, for $z_{\min}<z_e<M$ we have
\begin{align*}
    R_0\le\frac{1}{M}\le w(z_e)\le\frac{\delta}{z_{\min}^2}=\widehat N^5L_{\mathrm{stop}}^2\le U_0,
\end{align*}
where the first step follows from $R_0=\widehat N^{-3}$, $M=\widehat N^2 L_{\mathrm{stop}}$ and $L_{\mathrm{stop}}\le\widehat N$.
The second step follows from $z_e<M$ and $w(M)=1/M$, and the third step follows from $z_e>z_{\min}$ and $w(z_{\min})=\delta/z_{\min}^2$, using monotonicity in both steps.
The fourth step follows from substituting $z_{\min}=\delta/(\widehat N L_{\mathrm{stop}})$ and $\delta=\widehat N^{-3}$.
The last step follows from $U_0=\widehat N^6$ and $L_{\mathrm{stop}}^2\le\widehat N$, which holds for sufficiently large $N$ since $L_{\mathrm{stop}}<16L_1=O(\log N)$ by Lemma~\ref{lem:recovery_parameter_bounds}.

Both $\widehat N$ and $L_{\mathrm{stop}}$ are powers of two, so $(1/M)/R_0=\widehat N/L_{\mathrm{stop}}$ is an integer. The upper endpoint $\widehat N^5 L_{\mathrm{stop}}^2$ is also an integer. Since both endpoints lie on the grid $R_0\mathbb Z$, rounding preserves the interval.
We have
\begin{equation*}
    \frac{|l_e-w(z_e)|}{l_e}\le\frac{R_0}{2l_e}\le\frac{MR_0}{2}
    =\frac{L_{\mathrm{stop}}}{2\widehat N}=\xi=o(\rho),
\end{equation*}
where the first step follows from rounding to the nearest grid point.
The second step follows from $l_e\ge1/M$.
The third step substitutes $M=\widehat N^2L_{\mathrm{stop}}$ and $R_0=\widehat N^{-3}$.
The fourth step follows from Definition~\ref{def:rounded_lengths}.
The last step uses $1/\rho=AK=N^{o(1)}$ and $L_{\mathrm{stop}}=O(\log N)$.
\end{proof}

\subsection{Deterministic updates along a direction}

\begin{definition}[Direction and update]
\label{def:direction_and_update}
Use the parameters of Definition~\ref{def:recovery_parameters}. The two query procedures in Algorithm~\ref{alg:recover_support} may use any implementation giving the two guarantees below with the specified $A,K$. For Theorem~\ref{thm:maximum_flow} we use Theorems~\ref{thm:dynamic_circulation} and~\ref{thm:dynamic_routing} with the parameters in Lemma~\ref{lem:deterministic_restriction}.
Keep $J$ as in Algorithm~\ref{alg:recover_support} and define $\epsilon:=\rho/128$.
At initialization and whenever an arc is refreshed, store $\bar z_e:=z_e$ and round $w(\bar z_e)$ as in Definition~\ref{def:rounded_lengths} to obtain $l_e$. Use $g_e:=c'_e-l_e$.
Before each query require $z_{\min}<\bar z_e<M$ and $l_e|z_e-\bar z_e|\le\epsilon$ on every surviving arc.

A query gives one of the following two answers on the contracted graph.
\begin{enumerate}[label=(\alph*)]
    \item A circulation $f$ and $D>0$ such that $L(f)\le D$ and $g^\top f\le-\tau D/K$.
    \item A certificate that $|g^\top h|\le\tau L(h)$ for every circulation $h$. If $b'\ne0$, also give $f,D$ with $B'f=b'$ and $L(f)\le D\le(A/8)\min_{B'p=b'}L(p)$.
\end{enumerate}
In case (b) with $b'=0$, return the set of Lemma~\ref{lem:recover_certificate}.
Otherwise apply the entire update $z^+:=z+\eta f/D$ without rounding $z^+$.
The direction and the update may be represented implicitly.
Refresh enough arcs to restore the displacement bound before the next query. A refresh reads the exact coordinate and contracts the arc if $z_e\ge M$. Lemma~\ref{lem:deterministic_decrease} shows that $z_e>z_{\min}$ throughout.
Fix the list $I$ before changing either structure. The temporary deletions leave $H$ unchanged. Pass pending increments through the old lifts in both structures before reading the listed coordinates. Process simultaneous contractions in input order, skipping arcs already removed as loops. Recompute $g$ on all changed arcs.

Relative to the state after the temporary deletions, delete obsolete copies, insert the surviving listed arcs and all other replacements once, and send the changes of $b'$ to the routing structure. A moved arc outside $I$ keeps its coordinate, last refreshed value and length. Make no query between the two batches. The proof of Lemma~\ref{lem:implicit_updates} specifies how to choose $I$.
\end{definition}

\begin{lemma}
\label{lem:direction_descent}
Before any contraction outside $S$, each iteration of Algorithm~\ref{alg:recover_support} that performs an update uses $(f,D)$ with
\begin{equation}
    \label{eq:descent_bound}
    D>0,\qquad (r-l)^\top f\le-2\rho D.
\end{equation}
\end{lemma}
\begin{proof}
Let $f$ be the selected direction and $D$ its length bound. Let $B'$ and $b'$ be the current incidence matrix and aggregate demand.
Let $y'$ be the restriction of the potentials of Lemma~\ref{lem:reduced_costs} to the representatives.
By Lemma~\ref{lem:contraction_invariant} and Definition~\ref{def:rounded_lengths}, $g-(r-l)={B'}^\top y'$.
For any circulation $h$ we have $(r-l)^\top h=g^\top h$ since $B'h=0$.

In case (a) of Definition~\ref{def:direction_and_update} we have $D>0$ and $g^\top f\le-\tau D/K$.
Since $\tau/K=2\rho$ by Definition~\ref{def:recovery_parameters}, this proves Eq.~\eqref{eq:descent_bound}.

Otherwise we have a certificate. The algorithm returns if $b'=0$. For $b'\ne0$, let $p$ be the routing direction and $x$ the projection of $x^*$ from Lemma~\ref{lem:support_point}.
By Lemma~\ref{lem:contraction_invariant}, $B'x=b'$ and $x\ge0$.
Since $B'p=b'\ne0$, we have $L(p)>0$ and $p-x$ is a circulation.
Case (b) of Definition~\ref{def:direction_and_update} gives $L(p)\le D\le(A/8)L(x)$ since $x$ is feasible.
By Lemma~\ref{lem:reduced_costs}, $r^\top x=0$.
Thus $(r-l)^\top x=-L(x)$.
We have
\begin{equation*}
    (r-l)^\top p=-L(x)+g^\top(p-x)
    \le -L(x)+\tau L(p-x)
    \le -L(x)+\tau(L(p)+L(x)),
\end{equation*}
where the first step applies the circulation identity to $p-x$.
The second step follows from the certificate in Definition~\ref{def:direction_and_update}.
The last step follows from the triangle inequality.

Since $\tau=2/A$ and $L(p)\le(A/8)L(x)$, we have $\tau L(p)\le L(x)/4$.
We have
\begin{equation*}
    (r-l)^\top p\le-(\frac34-\frac2A)L(x)\le-\frac12 L(x)\le-\frac{4D}{A}\le-2\rho D,
\end{equation*}
where the first step follows by substituting the bound on $\tau L(p)$.
The second step uses $A\ge8$ from Theorem~\ref{thm:recover_support}.
The third step follows from $D\le(A/8)L(x)$.
The last step uses $\rho=1/(AK)$ and $K\ge1$.
This gives Eq.~\eqref{eq:descent_bound} for $f=p$.
\end{proof}

To turn the descent bound into a decrease in the potential, we first bound the error in linearizing a single penalty.

\begin{lemma}[Scalar remainder, {\cite[Lemma~7.18]{sy26_random}}]
\label{lem:scalar_remainder}
Let $\psi,w$ be defined in Definition~\ref{def:penalty}. If $z>0$ and $s:=w(z)|u|<1$, then
$0\le\psi(z+u)-\psi(z)+w(z)u\le s^2/(1-s)$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:penalty}, $w(z)=\max\{1/z,\delta/z^2\}$ is decreasing and convex, and $zw(z)\ge1$.
For $0\le t\le|u|$, the bound $t/z\le w(z)t\le s<1$ gives $z-t>0$.
Replacing $z$ by $z-t$ multiplies the two terms of the maximum by $(1-t/z)^{-1}$ and $(1-t/z)^{-2}$, respectively.
Thus $w(z-t)\le w(z)(1-t/z)^{-2}$. Since $t/z\le w(z)t<1$, this gives $w(z-t)\le w(z)(1-w(z)t)^{-2}$.
We have
\begin{equation*}
    0\le w(z)-w(z+t)\le w(z-t)-w(z)
    \le w(z)((1-w(z)t)^{-2}-1),
\end{equation*}
where the first step follows from monotonicity and the second step follows from the midpoint inequality for $w$.
The last step follows from the bound on $w(z-t)$.

By Lemma~\ref{lem:potential_derivative}, $\psi'=-w$ is continuous even at $\delta$.
The remainder is the integral over $0\le t\le |u|$ of $w(z)-w(z+t)$ for $u\ge0$ and of $w(z-t)-w(z)$ for $u<0$.
We have
\begin{equation*}
    0\le\psi(z+u)-\psi(z)+w(z)u
    \le\int_0^s((1-v)^{-2}-1)\,dv
    =\frac{1}{1-s}-1-s=\frac{s^2}{1-s},
\end{equation*}
where the first step follows from the nonnegativity of both integrands.
The second step follows by integrating their common upper bound with $v=w(z)t$.
The third step follows by evaluating the antiderivative $(1-v)^{-1}-v$ at $s$ and $0$.
The last step follows from simple algebra.
\end{proof}

\subsection{Termination and total movement}

\begin{lemma}[Potential bounds]
\label{lem:boundary_potential}
At $z_e=\delta$ on every arc, the initial potential is at most $(5\ln 2+o(1))N\log N$.
Suppose $0<z_e^+<2M$ on all surviving arcs. If some $z_e^+\le z_{\min}$, or if $z_e^+\ge M$ for some $e\notin S$, then $P(z^+)\ge\widehat N L_{\mathrm{stop}}-1$.
\end{lemma}
\begin{proof}
Let $P^{(0)}$ be the initial value of $P$ in Definition~\ref{def:potential}.
Lemma~\ref{lem:reduced_costs} gives $r_e\delta=O(N^{-2})$ since $\delta=\widehat N^{-3}$, and Definition~\ref{def:penalty} gives $\psi(\delta)=0$.
We have
\begin{equation*}
    P^{(0)}\le N(O(N^{-2})+\ln(2M/\delta))
    =N(O(N^{-2})+\ln(2\widehat N^5 L_{\mathrm{stop}}))
    =(5\ln 2+o(1))N\log N,
\end{equation*}
where the first step follows by summing over at most $N$ arcs.
The second step follows from Definition~\ref{def:recovery_parameters}.
The last step follows by expanding the logarithm, since $\ln\widehat N=(\ln 2)\lceil\log N\rceil$ and $\ln L_{\mathrm{stop}}=o(\log N)$.

Each summand is nonnegative by Lemma~\ref{lem:potential_derivative}.
If $z_e^+\le z_{\min}$, then
\begin{equation*}
    \psi(z_e^+)=\delta/z_e^+-1\ge\delta/z_{\min}-1=\widehat N L_{\mathrm{stop}}-1,
\end{equation*}
where the first step follows from the lower branch in Definition~\ref{def:penalty}.
The second step follows from $0<z_e^+\le z_{\min}$ and the last step follows from Definition~\ref{def:recovery_parameters}.
Both $r_ez_e^+$ and $\ln(2M/\delta)$ are nonnegative.

If $z_e^+\ge M$ and $e\notin S$, then
\begin{equation*}
    r_ez_e^+\ge z_e^+/N\ge M/N\ge\widehat N L_{\mathrm{stop}},
\end{equation*}
where the first step follows from Lemma~\ref{lem:reduced_costs}, the second step follows from $z_e^+\ge M$, and the last step follows from $M=\widehat N^2L_{\mathrm{stop}}$ and $\widehat N\ge N$.
Lemma~\ref{lem:potential_derivative} with $r=0$ gives $\psi(z_e^+)+\ln(2M/\delta)\ge0$.
Thus $P(z^+)\ge\widehat N L_{\mathrm{stop}}-1$ at either boundary.
\end{proof}

\begin{lemma}[Deterministic decrease]
\label{lem:deterministic_decrease}
For sufficiently large $N$, the procedure of Definition~\ref{def:direction_and_update} returns $S$ in fewer than $J$ updates.
The sum of $l_e|z_e^+-z_e|$ over all arcs and all updates is at most $J\eta$.
\end{lemma}
\begin{proof}
Use $x^*$ from Lemma~\ref{lem:support_point} and $r$ from Lemma~\ref{lem:reduced_costs} only in the analysis.
Until the first incorrect contraction, Lemma~\ref{lem:direction_descent} gives $(r-l)^\top f\le-2\rho D$ for either answer that requires an update.
This inequality uses the certificate and the bounds on the direction with the current $l$.

By Lemma~\ref{lem:length_bounds}, $|w(\bar z_e)/l_e-1|\le\xi=o(\rho)$.
Since $\bar z_e w(\bar z_e)\ge1$, we have $|z_e/\bar z_e-1|\le 2\epsilon$.
For $w(z)=\max\{1/z,\delta/z^2\}$ the ratio $w(z_e)/w(\bar z_e)$ lies between $(1+2\epsilon)^{-2}$ and $(1-2\epsilon)^{-2}$, even across $\delta$.
Thus $|w(z_e)/l_e-1|\le\rho/16$ for sufficiently large $N$.

Define $u:=\eta f/D$, $s_e:=w(z_e)|u_e|$ and $s:=\sum_e s_e$.
Then $L(u)\le\eta$, $s\le(1+\rho/16)\eta$ and $|u_e|\le s_e z_e$.
In particular $0<z_e+u_e<2M$, since $z_e\le(1+2\epsilon)\bar z_e$ and $\bar z_e<M$.
By Lemma~\ref{lem:scalar_remainder}, before any contraction we have
\begin{align*}
    P(z+u)-P(z)
    &\le (r-l)^\top u+(l-w)^\top u+\sum_e s_e^2/(1-s_e)\\
    &\le -2\eta\rho+\eta\rho/16+s^2/(1-s)\le-3\eta\rho/4,
\end{align*}
where $w_e:=w(z_e)$. The second step uses $\sum_e s_e^2\le s^2$ and the last uses $\eta=\rho=o(1)$.

All summands are nonnegative by Lemma~\ref{lem:potential_derivative}.
Even before a refresh, a coordinate at or below $z_{\min}$ or a coordinate outside $S$ at or above $M$ would give potential at least $\widehat N L_{\mathrm{stop}}-1$ by the boundary calculation of Lemma~\ref{lem:boundary_potential}.
This exceeds the initial bound $(5\ln 2+o(1))N\log N$.
Thus every contraction is valid. Lemma~\ref{lem:contraction_invariant} preserves the reduced costs of the surviving arcs, and Lemma~\ref{lem:potential_derivative} gives nonnegativity of the discarded terms. Hence the contraction cannot increase the potential.
Since $3J\eta\rho/4\ge12N\lceil\log N\rceil$, nonnegativity rules out $J$ updates. Lemma~\ref{lem:recover_certificate} gives the return value.
Summing $L(u)\le\eta$ proves the variation bound.
\end{proof}

\section{Strongly polynomial maximum flow}
\label{sec:maximum_flow}

Section~\ref{sec:maximum_flow_result} states our deterministic bound and gives Algorithm~\ref{alg:maximum_flow} for computing a maximum flow and a minimum cut.
In Section~\ref{sec:transshipment_reduction} we reduce maximum flow to a transshipment problem in which the capacities enter only through the demand vector.
In Section~\ref{sec:cost_refinement} we first restrict the graph to arcs carrying positive flow in some optimum. We then choose binary costs to obtain a forest while preserving optimality for the original costs. We recover the flow by leaf elimination and the cut by a residual search.
Section~\ref{sec:restriction_work} shows how to apply a direction without listing its coordinates and bounds the work of each restriction.

\subsection{Main result}
\label{sec:maximum_flow_result}

We now state the running time and encoding guarantees for computing an exact maximum flow and a minimum cut.

\begin{theorem}[Formal version of Theorem~\ref{thm:informal_maximum_flow}]
\label{thm:maximum_flow}
Let $G=(V,E)$ be a directed graph with $n$ vertices and $m\ge 1$ arcs.
Let $s,t\in V$ be distinct and let $u\in\R_{\ge 0}^E$ be the arc capacities.
There is a deterministic algorithm (procedure \textnormal{\textsc{MaxFlow}} in Algorithm~\ref{alg:maximum_flow}) that computes an exact maximum $s$-$t$ flow and a minimum $s$-$t$ cut using
\begin{equation*}
    O(n)+m2^{O((\log(m+2))^{2/3}(\log\log(m+4))^{1/3})}=O(n)+m^{1+o(1)}
\end{equation*}
arithmetic operations and comparisons in the worst case.
For arc-list input the $O(n)$ term can be omitted.
The algorithm is strongly polynomial. The bound is independent of the magnitudes of the capacities.
For rational inputs, all intermediate numbers have encoding length polynomial in the input length.
\end{theorem}
\begin{proof}
Lemma~\ref{lem:preprocess} gives the reduction, the indexing cost and the bounded-size case. For sufficiently large $N$, start with all the arcs of the transshipment graph. At each restriction use Lemma~\ref{lem:deterministic_restriction} once to compute the set $S(U,c)$ of Definition~\ref{def:optimal_arcs}. Keep one isolated vertex of demand zero for each omitted arc so that $N$ stays fixed.

By Lemma~\ref{lem:deterministic_refinement}, after $O(\log^4 N)$ restrictions the remaining arcs form a forest supporting a unique feasible solution. It minimizes the original cost. Lemma~\ref{lem:leaf_recovery} recovers this solution, which decodes to a maximum flow by Lemma~\ref{lem:transshipment_encoding}. The residual search of Lemma~\ref{lem:cut_verification} gives a minimum cut.

Use the same $\ell,r_0,r,p$ of Definition~\ref{def:path_and_flow_parameters} at every restriction. Lemma~\ref{lem:deterministic_restriction} bounds the work of one restriction by $Np^{O(1)}$ for every sequence of edits made by Algorithm~\ref{alg:recover_support}. Since $r_0=\Theta((\ell/\log\ell)^{1/3})$, we have
\begin{equation*}
    \log p=\lceil\ell/r_0\rceil=O(\ell^{2/3}(\log\ell)^{1/3}),\qquad
    \log\ell=o(\log p).
\end{equation*}
Thus the $O(\log^4 N)$ restrictions together take $Np^{O(1)}=N2^{O(\ell^{2/3}(\log\ell)^{1/3})}$ work. Since $N=O(m+1)$, the second term in the theorem bounds this work and the $O(m\log(m+1))$ indexing cost. Only an explicit vertex list requires the additional $O(n)$ scan. The costs in Lemma~\ref{lem:deterministic_refinement} have polynomial encoding length. Each restriction uses the original demands. Leaf elimination, decoding and verification use only signed sums and comparisons, so the encoding bound follows from Lemma~\ref{lem:deterministic_restriction}.
\end{proof}

\begin{algorithm}[!ht]
    \caption{\textsc{MaxFlow} by successive restrictions of the optimal support}
    \label{alg:maximum_flow}
    \begin{algorithmic}[1]
        \Procedure{MaxFlow}{$G=(V,E),\,u\in\R_{\ge0}^E,\,s,t\in V,\,s\ne t$} \Comment{Theorem~\ref{thm:maximum_flow}}
        \State Assign zero flow to self-loops and delete them. Keep only incident vertices and $s,t$.
        \State If no arcs remain, \Return $(0,(\{s\},V\setminus\{s\}))$.
        \State Construct $G'=(V',E')$, $B$, $b\in\R^{V'}$ and $c_0\in\{-1,0\}^{E'}$ by Lemma~\ref{lem:transshipment_encoding}.
        \State $N\gets64+|V'|+|E'|$.
        \If{$N$ is below the threshold of Lemma~\ref{lem:deterministic_restriction}}
            \State Find a minimizer $x\in\R_{\ge0}^{E'}$ by forest enumeration as in Lemma~\ref{lem:preprocess}.
        \Else
            \State $U\gets E'$ \Comment{Retained arcs $U\subseteq E'$}
            \For{$c=c_0$ followed by the binary costs generated phase by phase in Lemma~\ref{lem:deterministic_refinement}}
                \State Form $H$ by adding $|E'\setminus U|$ isolated vertices to $(V',U)$.
                \State $b_H\gets(b,0)\in\R^{V(H)}$. Choose $A,K$ as in Lemma~\ref{lem:deterministic_restriction}.
                \State $U\gets\Call{RecoverSupport}{H,b_H,c|_U,A,K}$ \Comment{Algorithm~\ref{alg:recover_support}}
            \EndFor
            \State $x_e\gets0$ for $e\notin U$. Solve $Bx=b$ on $U$ by Lemma~\ref{lem:leaf_recovery}.
        \EndIf
        \State Decode $f$ by Lemma~\ref{lem:transshipment_encoding}. Reject if $f$ is infeasible.
        \State $S\gets$ the vertices reachable from $s$ in the residual graph of $f$. Reject if $t\in S$.
        \State \Return $(f,(S,V\setminus S))$.
        \EndProcedure
    \end{algorithmic}
\end{algorithm}

\subsection{Reduction to transshipment}
\label{sec:transshipment_reduction}

To apply support recovery, we first encode the capacities as demands in a transshipment instance.

\begin{lemma}[{\cite[Lemma~8.2]{sy26_random}}]
\label{lem:transshipment_encoding}
Let $G$ and $u$ be defined in Theorem~\ref{thm:maximum_flow}.
After indexing the incident vertices, maximum flow reduces in $O(m)$ time to
\begin{align*}
    \min_{x\ge 0} c_0^\top x \quad\text{subject to } Bx=b.
\end{align*}
The feasible set is nonempty and bounded. The vector $c_0$ has one entry equal to $-1$ and all other entries equal to zero.
\end{lemma}
\begin{proof}
Discard self-loops. For each remaining arc $a=(v,w)$ create a new vertex $q_a$ and define
$b_{q_a}:=-u_a$. Add $v\to q_a$ and $w\to q_a$. Define
$b_v:=\sum_{a\text{ out of }v}u_a$ on original vertices.
Add the arc $s\to t$ of cost $-1$ and call its flow $F$.
The two flows into $q_a$ sum to $u_a$ by the balance equation at $q_a$. Writing them as $u_a-f_a,f_a$, respectively, we obtain $0\le f_a\le u_a$ by nonnegativity.

At each original vertex $v$ we have
\begin{align*}
 \sum_{a\text{ out of }v} f_a-\sum_{a\text{ into }v}f_a
 =F({\mathbf{1}}_{v=s}-{\mathbf{1}}_{v=t}),
\end{align*}
where the equality follows by substituting the two flows into the balance equation at $v$. Each original outgoing arc contributes $u_a-f_a$ to the new net outflow, and each original incoming arc contributes $f_a$. The added arc contributes $F$ at $s$ and $-F$ at $t$.
The capacity terms sum to $b_v$ and cancel the right-hand side of the balance equation. Moving the remaining terms involving $f_a$ to the other side gives the displayed signs.

Thus $f$ is feasible with value $F$. Conversely, every feasible flow of nonnegative value lifts by assigning these same flows to the new arcs. In particular, zero flow lifts, and all variables are bounded by the sum of capacities. Since $c_0^\top x=-F$, minimizing the transshipment cost maximizes the flow value.
\end{proof}

We next bound the cost of indexing the vertices and handle reduced graphs of bounded size.

\begin{lemma}[{\cite[Lemma~8.3]{sy26_random}}]
\label{lem:preprocess}
For the input of Theorem~\ref{thm:maximum_flow}, the reduction to Lemma~\ref{lem:transshipment_encoding} takes $O(m\log(m+1))$ time on an arc list and an additional $O(n)$ time for an explicit vertex list.
For the resulting transshipment graph $G'=(V',E')$, define $N:=64+|V'|+|E'|$.
Then $N=O(m+1)$ and for bounded $N$ the reduced problem can be solved exactly in constant time.
\end{lemma}
\begin{proof}
We give zero flow to self-loops and omit isolated vertices other than $s,t$.
Index the incident vertices together with $s,t$ by sorting the endpoints in $O(m\log(m+1))$ time.
An explicit vertex list takes an additional $O(n)$ time to scan.
If there are no remaining arcs, the zero flow and the cut $\{s\}$ suffice.
By Lemma~\ref{lem:transshipment_encoding}, it suffices to solve a bounded transshipment problem with $O(m)$ vertices and arcs. Indeed, there are at most $2m+2$ retained original vertices, at most $m$ new vertices and at most $2m+1$ new arcs, so $N=O(m+1)$.

Choose the threshold in Algorithm~\ref{alg:maximum_flow} large enough that $L_1=2\lceil\log N\rceil\ge128$ whenever we use the recursive data structures.
For the bounded exceptional sizes, enumerate the forests of the transshipment graph, solve on each by leaf elimination, check feasibility and keep a solution of minimum original cost.
An optimum with minimum support has no undirected cycle, since either one sign of a small cycle change improves the cost or one can eliminate a positive variable without increasing the cost.
Thus this finite procedure suffices.
The number of forests and the work for each are bounded by constants when $N$ is bounded.
\end{proof}

\subsection{Deterministic choice of costs and verification}
\label{sec:cost_refinement}

We first show how to restrict the arc set to a forest using only the original costs and costs in $\{0,1\}$.

\begin{definition}[Restriction to optimal arcs]
\label{def:optimal_arcs}
For $U\subseteq E'$, define $P(U):=\{x\ge0:Bx=b,\ x_e=0\text{ for }e\notin U\}$.
If $P(U)$ is nonempty, let $S(U,c)$ be the set of arcs positive in some minimizer of $c^\top x$ on $P(U)$.
A restriction replaces $U$ by $S(U,c)$ and keeps the original demands.
Define $r(U):=|U|-|V'|+\kappa(U)$, where $\kappa(U)$ counts the connected components of the underlying undirected multigraph on $V'$, including isolated vertices.
\end{definition}

\begin{lemma}[Deterministic refinement]
\label{lem:deterministic_refinement}
Starting with $U=E'$ in Lemma~\ref{lem:transshipment_encoding}, first restrict with $c_0$.
There is a deterministic choice of $O(\log^4 N)$ further restrictions with binary costs after which $U$ is a forest and $P(U)$ consists of a single minimizer of $c_0^\top x$ on $P(E')$.
Apart from computing the sets $S(U,c)$, the work is $N\log^{O(1)}N$.
\end{lemma}
\begin{proof}
Every restriction preserves feasibility, and $P(S(U,c))$ is exactly the set of minimizers on $P(U)$.
Indeed, every minimizer belongs to $P(S(U,c))$ by definition. For the converse, average minimizers to obtain a minimizer $x^*$ positive on every arc of $S(U,c)$ as in Lemma~\ref{lem:support_point}. For any $x\in P(S(U,c))$ and sufficiently small $\alpha>0$, both $x^*+\alpha(x-x^*)$ and $x^*-\alpha(x-x^*)$ belong to $P(U)$. Optimality gives $c^\top(x-x^*)=0$.
In particular, all subsequent restrictions preserve optimality for $c_0$.

Define $d:=\lceil\log N\rceil$ and $a:=32d$.
If $r:=r(U)>0$, form an auxiliary multigraph $H$ as follows. Repeatedly discard vertices of degree at most one and then suppress the internal vertices of every maximal chain of degree-two vertices.
In a component consisting of a cycle, keep one vertex and represent the cycle by a loop.
Use the input order to resolve all choices. These operations apply only to $H$. In particular, demands and arcs on trees are retained in the optimization problem.
Each edge of $H$ represents a distinct chain, and the chains are edge disjoint.
The cycle rank is still $r$ since pruning and suppression preserve it.
In a component with $v$ vertices and $h$ edges of minimum degree at least three, $3v\le2h$ gives $h\le3(h-v+1)$. The same bound holds for a single loop. Thus $|E(H)|\le3r$.

Number the chains from $1$ to $|E(H)|$ and mark one original arc on each chain.
At the start of each phase use the current $U$ to form the chains. Keep the numbering and the marked arcs fixed throughout that phase.
For $p=0,\ldots,a-1$ and $j=0,\ldots,ad$, in this order, restrict with the following costs. The marked arc of chain $i$, if present, has cost equal to bit $j$ of $i^p$, starting with bit zero. Every other arc has cost zero.
Since $i\le N$, these bits include all of $i^p$.

Retain in $H$ only the chains all of whose arcs remain after the phase. Suppose the resulting graph contains a simple cycle with $t\le a$ edges, allowing loops and parallel edges.
Expand it to a cycle on the original arcs and let $h$ be its signed traversal vector.
The expanded cycle survives every restriction of the phase. At each restriction the averaging argument above gives a minimizer positive on the entire cycle. Both signs of a sufficiently small change along $h$ are feasible, so $c^\top h=0$ for that restriction.
Let $I$ be the indices on the cycle and $\sigma_i\in\{-1,1\}$ the sign on the marked arc of chain $i$.
Summing the bit equalities with weights $2^j$ gives
\begin{equation*}
    \sum_{i\in I}\sigma_i i^p=0\qquad(0\le p<t).
\end{equation*}
The Vandermonde matrix on the distinct indices in $I$ has nonzero determinant $\prod_{i<i',\ i,i'\in I}(i'-i)$, a contradiction.

We claim that the remaining cycle rank is at most $r/2$.
Every cycle uses only intact chains, since at each internal vertex it must continue along the chain. Conversely, expanding an intact chain preserves the cycle rank. Thus it suffices to bound the rank in the remaining subgraph of $H$.
Prune vertices of degree at most one. Whenever a maximal chain has more than eight edges, delete the whole chain and prune again, treating an isolated cycle as one chain.
Each deletion lowers the rank by at most one, since after removing one edge the rest of the chain lies on no cycle.
There are at most $3r/9$ such deletions. If the rank had exceeded $r/2$, a cycle would remain.
A cycle component now has at most eight edges. Otherwise suppress the remaining chains to obtain a multigraph of minimum degree at least three on at most $N$ vertices.
It has a cycle of length at most $2d+1$. Indeed, in the absence of such a cycle a breadth first search to depth $d$ gives at least $1+3(2^d-1)>N$ distinct vertices.
Expanding its edges gives a cycle in $H$ of length at most $8(2d+1)\le a$, again a contradiction.

Repeat with the current $U$. Each phase at least halves the rank, so at most $d+1$ phases suffice. Each uses $O(d^3)$ restrictions.
Scanning the graph and computing successive powers by multiplication and their bits by comparison and subtraction of powers of two takes $N\log^{O(1)}N$ work in total. The powers have $O(d^2)$ bits.
At rank zero, Lemma~\ref{lem:leaf_recovery} gives uniqueness on the final forest.
\end{proof}

We next show how to verify a candidate flow and recover a minimum cut by searching the residual graph.

\begin{lemma}[{\cite[Lemma~8.5]{sy26_random}}]
\label{lem:cut_verification}
The verification in Algorithm~\ref{alg:maximum_flow} takes $O(N)$ time on the retained graph.
It accepts every maximum flow and any accepted flow and cut are optimal.
\end{lemma}
\begin{proof}
The omitted self-loops are fixed at zero once during preprocessing.
They satisfy their capacity constraints and affect neither balance nor reachability.
On the retained graph we check capacity constraints and flow conservation and search the residual graph from $s$.
If the flow is infeasible or $t$ is reachable, the verification rejects the candidate.
Otherwise, let $S$ be the set of reachable vertices.
Every arc leaving $S$ is saturated, since otherwise its forward residual arc would leave~$S$. Every arc entering $S$ carries zero flow, since otherwise its reverse residual arc would leave~$S$.
Summing the balance equations over $S$ cancels the internal arcs. The net flow out of $S$ therefore equals the capacity of the cut $(S,V\setminus S)$. Since every feasible flow value is at most the capacity of every such cut, equality proves optimality of both.
We can assign all omitted isolated vertices to the complement of $S$.
A residual path from $s$ to $t$ would allow a positive augmentation, so a maximum flow passes the test.
Use one scan of the indexed arcs and vertices and one graph search.
Membership of an omitted vertex is determined by the same convention without another scan of the input list.
\end{proof}

\subsection{Work of the recursive implementation}
\label{sec:restriction_work}

\begin{lemma}[Applying both kinds of direction]
\label{lem:implicit_updates}
Let $\ell,r$ be as in Definition~\ref{def:path_and_flow_parameters}. In each restriction of Lemma~\ref{lem:deterministic_refinement}, Algorithm~\ref{alg:recover_support} maintains the displacement bound of Definition~\ref{def:direction_and_update} deterministically. There is a power of two $P_2=\ell^{O(1)}$ such that, for $\theta:=\epsilon/(4P_2)^{r+2}$, the total number of listed arcs is at most $512J$ and the total number of threshold reports is $O((1+r)J\eta/\theta)$. The work is $\ell^{O(1)}$ per report, changed record, cut or explicit base entry, in addition to scans at initializations and rebuilds and the work of the queries.
\end{lemma}
\begin{proof}
Use Algorithms~\ref{alg:dynamic_circulation} and~\ref{alg:dynamic_routing}. By Lemmas~\ref{lem:circulation_update} and~\ref{lem:routing_update}, at size $x>p$ each child has size at most $Wx/p$ for a common $W=Z_r^{O(1)}$. As in Lemma~\ref{lem:total_work}, $W^2\le p$ for sufficiently large $N$. Thus the size at depth $r$ is at most $N/p^{r/2}\le1$ by Definition~\ref{def:path_and_flow_parameters}, so both structures have depth at most $r$. The lifts in both structures are those of Lemma~\ref{lem:compressed_forest}.

Use a single recorded value for each root coordinate, initially $\delta$. A direction advances only the structure returning it.
For a routing update multiply every partial routing and the base direction by the same $\lambda:=\eta/D$, using the total mass at the root. A circulation update multiplies just the base direction by this factor.

We describe how to accumulate the implicit lifts. In each instance keep separate signed counters for the occurrences of its edges in the local transfer trees and in the lifts of its child edges. Include individual counters for direct edges and for the explicit base direction.
For each edge count its local counters, including the interval counters below, and its occurrences in the lifts of child edges. At the root count occurrences in both structures together. There are only $\ell^{O(1)}$ occurrences by Lemmas~\ref{lem:linear_routing_map} and~\ref{lem:compressed_forest}, including the $O(\ell)$ interval ancestors per tree occurrence. A selected pair has a single lift regardless of the number of walks using it. Before initialization choose a power of two $P_2\ge2$ bounding both counts for every edge throughout the call. The uniform bounds above give $P_2=\ell^{O(1)}$.
When $d_e|a|\ge\theta$ for a counter $a$ of edge $e$, where $d_e$ is the least power of two at least $l_e$, pass its entire signed value to the parent along the lift of $e$ and reset it to zero. At the root add it to the recorded coordinate. Use the sign of each occurrence relative to the orientation toward the root of its tree. For a direct lift update the corresponding counter individually. An empty lift needs no update.

In each static forest choose at each nonleaf a child of largest subtree size. The chosen edges form paths. Treat each remaining edge as a path by itself. An ancestor path meets $O(\log N)$ paths, since moving to a child other than the chosen one at least halves the subtree size. Order the edges of each path away from the root. For the occurrence counters keep a separate subsequence for each value of $d_e$, omitting zero links. By Lemma~\ref{lem:length_grid} there are $\ell^{O(1)}$ values. Binary search finds the interval of each subsequence used by an ancestor path.

For each subsequence keep a balanced binary tree storing the minimum and maximum counter and a pending addition at each node. A signed interval addition takes $O(\log N)$ work. Since $d_e$ is constant on the subsequence, the two extrema detect a threshold violation. Descend to a violating leaf, pass and reset its counter and repeat until no violation remains. A point query, reset or removal also takes $O(\log N)$ work. Keep pointers from an edge to all its occurrences.

Before removing an edge or changing its lift, pass all its pending contributions using the old lift. To do so, process deletions in its child representation first and retain the old paths until these values have been passed.
Every child lift using a deleted edge must disappear or change. Count a changed lift as deletion and insertion even if its length and cost agree. Lemma~\ref{lem:compressed_forest} counts these changes. At a rebuild pass the counters from the deepest discarded instance upwards. Retain the old paths until all affected counters have been passed. No other occurrence needs to be cleared.

For clarity, compare the recorded root coordinates to the exact iterates of Definition~\ref{def:direction_and_update} using the same directions. The difference is precisely the sum of the pending signed contributions under their current lifts. This holds initially and passing a counter only moves its contribution one level. The deletion rule preserves the identity even when the representation changes.
After all threshold tests, define $E_i$ as the largest absolute pending discrepancy on an edge at depth $i$, multiplied by its length and including all descendants and combining the two structures at the root. With $E_{r+1}=0$ we have
\begin{equation*}
    E_i\le P_2\theta+P_2 E_{i+1},\qquad E_0\le\theta\sum_{j=1}^{r+1}P_2^j\le\epsilon/4.
\end{equation*}
The local counters contribute at most $P_2\theta$. Each child occurrence contributes at most $E_{i+1}$ because the edge length in the child dominates the length of every occurrence of its lift.

After processing the threshold reports of a direction, take $I$ to consist of the root edges for which the recorded coordinate differs from $\bar z_e$ by at least $\epsilon/(2l_e)$. Maintain this set on arrivals and refreshes and order it by input index. Freeze $I$ for the two batches of Algorithm~\ref{alg:recover_support}. After both deletions of a listed edge every pending increment to it has reached its recorded coordinate. Thus its contraction test and any refresh use the exact value. The second batch also passes the old counters of moved or discarded edges before changing their lifts.

Unlisted edges have true weighted displacement at most $3\epsilon/4$. Passing more counters during a batch leaves the true coordinates unchanged. Each listed edge has true weighted displacement at least $\epsilon/4$ since its last refresh. The length stays fixed between refreshes, even when an endpoint moves. Thus each update restores the displacement bound before the next query. Lemma~\ref{lem:deterministic_decrease} now gives fewer than $J$ updates and $\sum L(z^+-z)\le J\eta$. Charging each listing to the variation since the last refresh gives at most $4J\eta/\epsilon=512J$ listings. An arc discarded during the batch is charged at most once for its last displacement.

We detail how to update the local partial routings in polylogarithmic work per change and per report. On each path of the decomposition above build a second balanced binary tree on the full ordered list of edges, without separating length groups. The maximal tree intervals contained in a range partition it into $O(\log N)$ intervals.
An enabled transfer entering the path at edge $j$ uses $[l,j]$, where $l$ is the first edge of the uncut piece containing $j$. Store the signed sum of amounts entering at each $j$. An entry cut off from the root in a lower path contributes nothing to higher paths.
For each tree interval $I$ keep the total signed rate of transfers using $I$ in this partition. Denote it by $v_I$ and define $w_I$ to be the sum of the lengths in $I$. Initialize the rates by decomposing the path of each enabled transfer into $O(\log^2 N)$ such intervals and adding its amount once to each of them. This takes $s\ell^{O(1)}$ work at size $s$ by Lemma~\ref{lem:linear_routing_map}.

A change at one entry changes only the intervals of its range. At a cut at edge $p$ of a piece starting at $l$, entries with $j>p$ in that piece change from $[l,j]$ to $[p+1,j]$, and the entry at $p$ ceases to cross $p$.
Only $O(\log N)$ distinct intervals change, even over all these entries. Indeed, a formerly maximal interval that disappears meets $[l,p]$. If its parent was contained in $[l,p]$ it could not have been maximal. Thus it is the root or a child of an ancestor of $l$ or $p$. A newly maximal interval has a parent crossing the new left boundary, since the right endpoint of that entry did not change.
Recompute each affected rate by range sums. For $I=[a,b]$ within one current piece $[l,r]$, sum the entries $j\in[b,r]$ and subtract those whose $[l,j]$ contains the parent of $I$. These latter entries form a suffix or the empty set. A node meeting a cut edge has rate zero.
Before cutting $p$, read the former signed amount through it by summing the rates of its interval ancestors, including its leaf. Precisely the transfers crossing $p$ lose the common suffix up to the former stopping point. Subtract this amount from the single corresponding entry on each higher path of that suffix.
Thus the work per changed transfer or cut is $\log^{O(1)}N$.

Use as a clock the sum of the routing multipliers since block initialization. An interval counter increases at rate $v_I$ per unit of this clock.
Keep in a heap the first future clock value at which the absolute counter reaches $\theta/w_I$, using infinity for zero rate. Before a rate change bring the counter to the current time and update its heap entry using the new rate. On a clock advance process every expired entry at the new time, sending the entire signed value by one range addition to the counters of its tree occurrences, resetting the interval counter and updating its heap entry. Before cutting an edge empty all interval counters containing it by the same rule.
These additional pending values contribute at most $\theta$ each in the weighted discrepancy of any one edge since $l_e\le w_I$ on $I$. These ancestors are included in $P_2$.
A rate change outside a deleted edge need not reset the pending value. Use the same fixed interval coordinates for old paths when processing deletions.

At each update the sum of weighted absolute increments introduced by the base and the local routings is at most $\eta$. Indeed, the masses add to $D$ and the interval partition charges each transfer at most its budget. Passing a signed value does not increase this sum over its image, by the lift length bound and the triangle inequality.
Consequently at any one depth the sum of weighted absolute values passed, over the entire call, is at most $J\eta$ for the interval counters and at most $J\eta$ for the occurrence counters, including the values passed at deletions.

A threshold report accounts for at least $\theta/2$ of this variation since $d_e<2l_e$. Summing over the two structures at depths zero through $r$ gives the claimed count.
Forced emptying at a path change uses only the counters containing the changed edge and the corresponding path records, or a full scan at a rebuild. Each such value is passed by interval additions to the parent. Further passes occur only at a threshold or when the corresponding records are discarded.
There are $\ell^{O(1)}$ counters to empty at one changed edge, and additional threshold reports are charged separately. A scan at a rebuild processes each discarded record once, with at most $\ell^{O(1)}$ work to forward it. Empty edit lists require no traversal of the structures.
\end{proof}

\begin{lemma}[Work of one deterministic restriction]
\label{lem:deterministic_restriction}
Let $N$ be sufficiently large and let $p$ be defined in Definition~\ref{def:path_and_flow_parameters}. For each restriction in Lemma~\ref{lem:deterministic_refinement}, the set $S(U,c)$ can be computed deterministically using $Np^{O(1)}$ arithmetic operations and comparisons. For rational inputs the intermediate numbers have polynomial encoding length.
\end{lemma}
\begin{proof}
Run Algorithm~\ref{alg:recover_support} on the padded graph of Algorithm~\ref{alg:maximum_flow}. For the circulation query use Theorem~\ref{thm:dynamic_circulation}, and for the routing query use Theorem~\ref{thm:dynamic_routing}. Both use Theorem~\ref{thm:decremental_paths} with the bound $4\ell Z_r$ from Lemma~\ref{lem:path_repair_work}. Each answer of Algorithm~\ref{alg:decremental_paths} is a fixed list of signed edge identifiers. A change of representatives in Lemma~\ref{lem:representative_paths} leaves this list valid until the next reported change. The child keeps a single copy of each retained pair, independently of the number of lists using it. Thus the signed differences of Lemma~\ref{lem:bucket_cost_correction} and the pending amounts of Lemma~\ref{lem:implicit_updates} always refer to the explicit lifts of Lemma~\ref{lem:compressed_forest}.

Take the common power of two $P_1$ of Lemma~\ref{lem:circulation_init} and set
\begin{equation*}
 K:=P_1^{r+1},\qquad A:=8(4P_1^2)^{r+1}.
\end{equation*}
By Lemma~\ref{lem:direction_level}, one reduction multiplies the circulation loss by at most $P_1$. For routing, a child factor $a\ge1$ gives a parent factor at most $F+P_1(1+F)a\le4P_1^2a$. Both base losses are at most $P_1$. Hence after at most $r$ reductions the two answers have the guarantees of Definition~\ref{def:direction_and_update} with the above $K$ and $A$. We have
\begin{equation*}
    AK=8(4P_1^3)^{r+1}\le Z_r^{O(r)}
    =\ell^{O(r_0^2)}=p^{O(1)}=N^{o(1)},
\end{equation*}
where the first step follows from the definitions of $A$ and $K$ and the second follows from $P_1=Z_r^{O(1)}$. The third step uses $Z_r=\ell^{cr}$ and $r=2r_0$. The fourth uses $r_0^2\log\ell\le\ell/r_0$ and the last uses $r_0\to\infty$. Also $AK\to\infty$, so Lemma~\ref{lem:length_bounds} gives $\xi=o(\rho)$ as required in the proof of Lemma~\ref{lem:deterministic_decrease}. The restricted problem is feasible and bounded by Lemmas~\ref{lem:transshipment_encoding} and~\ref{lem:deterministic_refinement}, and each cost has absolute value at most one. Thus Theorem~\ref{thm:recover_support} gives $S(U,c)$ in fewer than $J$ full updates.

Use the list $I$ in the proof of Lemma~\ref{lem:implicit_updates}. Maintain the number of nonzero entries of $b'$ to test $b'=0$ in constant time. A contraction changes at most two entries. Take $P_2$ and $\theta$ from Lemma~\ref{lem:implicit_updates}. Since $\eta=\rho=1/(AK)$ and $\epsilon=\rho/128$ by Definitions~\ref{def:recovery_parameters} and~\ref{def:direction_and_update}, we have
\begin{equation*}
    J=\lceil16N\ell(AK)^2\rceil=Np^{O(1)},\qquad
    \frac{\eta}{\theta}=128(4P_2)^{r+2}=\ell^{O(r)}=p^{O(1)}.
\end{equation*}
Thus the total number of threshold reports is $O((1+r)J\eta/\theta)=Np^{O(1)}$. By Lemmas~\ref{lem:implicit_updates} and~\ref{lem:contraction_work}, the two structures receive $O(J+N\log N)$ root edits in total. Each listed arc accounts for a deletion and at most one reinsertion. The remaining edits change incidences, costs and demands at contractions.

By Lemma~\ref{lem:total_work} the two structures take $(N+p(J+N\log N))p^{O(1)}$ work for initialization and maintenance. This includes scanning the old records and forwarding their counters at rebuilds, up to a factor $\ell^{O(1)}$. Charge the additional threshold reports separately. Each full update uses at most two queries, and the final certificate uses one. A query and the application of its explicit base vector cost $p\ell^{O(1)}$ apart from reports. Adding the maintenance work, the queries and the work on reports gives
\begin{equation*}
    (N+p(J+N\log N))p^{O(1)}
    +(1+J)p\ell^{O(1)}
    +(1+r)J(\eta/\theta)\ell^{O(1)}
    =Np^{O(1)}.
\end{equation*}

The flow structures use the grid of Lemma~\ref{lem:length_grid} since $r\le\overline d$. The path searches in Section~\ref{sec:decremental_paths} use unweighted graphs. The cuts, matchings and paths are found by graph searches and integer comparisons, with ties resolved by Definition~\ref{def:path_and_flow_parameters}. The entropy in Lemma~\ref{lem:matching_rounds} is used only to bound the number of rounds. The work bounds hold for every input and every resulting sequence of edits. The counts and indices are polynomially bounded in $N$ and word operations can be simulated in $\ell^{O(1)}$ arithmetic operations and comparisons. Powers of two for the block sizes can be found by integer comparisons.
For rational input, fix the graph, grid lengths, adjusted integral costs and discrete choices of one query. The demands are sums of original demands. By Lemmas~\ref{lem:linear_routing_map} and~\ref{lem:pair_budgets_and_route_counts} the transfer fractions and budgets have polynomial encoding length. After fixing the signs, the computation of the amounts and $D$ uses additions and multiplications by these fixed coefficients. In particular, it does not use earlier unrounded iterates as input. A common denominator is the product of the input denominators and the coefficient denominators, counting each multiplication in the computation. The magnitude grows by at most a polynomial number of bits, since there are polynomially many operations and each adds at most a polynomial number of bits to the logarithm of the maximum of one and the absolute values computed so far.

Thus each fresh $\eta/D$ and each signed amount has polynomial encoding length. The exact coordinates, clocks and counters sum polynomially many products of these quantities. The product of the denominators of the summands gives a common denominator of polynomial encoding length. Compute heap times afresh from the clock, counter and rate and use them only for comparisons. At a refresh evaluate $w$ at the exact coordinate and round by grid comparisons as in Definition~\ref{def:rounded_lengths}. This preserves the encoding bound.
\end{proof}

\bibliographystyle{alpha}
\bibliography{ref}

\appendix

\section*{AI Usage Disclosure}

The authors began working on this problem with AI assistance in August 2026. After the first author improved the running times for linear programming \cite{s26a,s26b} and semidefinite programming \cite{sz26_sdp_1,sz26_sdp_2} in October, the authors gained some insights from general convex optimization (LP and SDP) that the main result (Theorem~\ref{thm:informal_maximum_flow}) in this paper can be obtained. The randomized paper was completed on November 14, 2026. This paper was completed on November 15, 2026. The AI tools used in this paper were GPT 5.6/6.0 Astra and Claude 5.1. The major ideas came from the AI tools. Part of the ideas from linear programming \cite{s26a,s26b} and semidefinite programming papers \cite{sz26_sdp_1,sz26_sdp_2}. To improve further dependence inside $m^{o(1)}$, the ideas are from the KLS proof \cite{sz26_kls}. The title, abstract, and Section 1 of this paper were written by the authors without using AI. The authors also used AI tools to improve the presentation of the paper, including its language and grammar. All of the proofs in this paper have been carefully rewritten by humans. All of the proofs have been carefully verified by humans and different AI models. The authors take full responsibility for the correctness of the entire paper.

\end{document}